\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,
  citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\cB}{\mathcal B}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Sw}{Sw}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\supp}{supp}
\newcommand{\one}{\mathbf 1}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\A}{\mathbb A^1}
\newcommand{\PP}{\mathbb P^1}
\newcommand{\G}{{\mathbb G_m}}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}
\newcommand{\cG}{\mathcal G}
\newcommand{\cO}{\mathcal O}
\newcommand{\cV}{\mathcal V}
\newcommand{\cX}{\mathcal X}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\dint}{\,\mathrm d}
\newcommand{\wh}[1]{\widehat{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Qell}{\overline{\mathbb Q}_\ell}
\newcommand{\cS}{\mathcal S}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cU}{\mathcal U}
\newcommand{\zint}{\frac{1}{2\pi\ii}\int}
\newcommand{\ov}{\overline}
\newcommand{\av}{\E_\nu}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Bilinear forms with Kloosterman sums at ratios},
 pdfauthor={Huixi Li}}

\title{Bilinear forms with Kloosterman sums at ratios}
\author{
Huixi Li%
\thanks{School of Mathematical Sciences and LPMC,
Nankai University, Tianjin, China.
\\ E-mail\quad lihuixi@nankai.edu.cn.}
}
\date{}

\begin{document}

\maketitle

\begin{abstract}
Let $S_q(z)$ be the classical Kloosterman sum with arguments
$1$ and $z$. We prove a power saving in the operator norm of
the matrix $q^{-1}S_q(am/n)$ restricted to two intervals of
length at most $q^{1-\eta}$, for every fixed $0<\eta<1$ and
every modulus $q$ coprime to $a$. The denominators are units
modulo $q$. This range is best possible in the exponents.

We apply the estimate to products of three variables in a
residue class and to the central values of Dirichlet $L$-functions.
For every sufficiently large $q\not\equiv2\pmod4$, more than
$50.01\%$ of the primitive characters of each parity have
nonzero central value.
\end{abstract}

\begingroup\small
\par
\endgroup

\section{Introduction}

For an integer $q\ge2$ write $\cU_q=(\Z/q\Z)^\times$,
$e(x)=\exp(2\pi\ii x)$ and $e_q(x)=e(x/q)$. We consider the
classical sum of Kloosterman~\cite{Klo}
\begin{equation*}
 S_q(z)=\sum_{x\in\cU_q}e_q(x+z/x).
\end{equation*}
Fractions in $S_q$ and $e_q$ are taken modulo $q$.
For $a\in\cU_q$ we ask how large two intervals $I,J$ can be
if the bilinear form with entries $S_q(am/n)$ is to admit
a power saving over its bound on all residues.

For a prime $p$ we have $S_p(0)=-1$, and Weil~\cite{V} proved
$|S_p(z)|\le2\sqrt p$ for $p\nmid z$. After division of the matrix by $p$,
this gives an operator norm of at most $2\sqrt{|I||J|/p}$.
When both lengths exceed $\sqrt p$, one does better by completing
the two intervals. In fact the matrix with entries $S_q(am/n)/q$
on all residues, with zero columns at nonunits, is a contraction
for every $q$. This follows from Fourier inversion as in
Pouly~\cite[(1.2)]{Pouly}. The difficulty is to save a power
of $q$ over this last bound when both lengths are close to $q$.

For squarefree $q$, Pouly~\cite[Theorem~1.1]{Pouly} originally
obtained lengths up to $q^{3/5-\eps}$ and up to $q^{2/3-\eps}$
if $q$ has a divisor $d$ with
$|\log d/\log q-1/3|\le\eps/2$. In the second version
Pouly~\cite[Theorems~1.1 and~12.1]{Pouly} obtained $q^{5/8-\eps}$
for all $q$, with further results for unequal lengths.
The range $q^{2/3-\eps}$ holds there if the product of the
$p^e\parallel q$ with $e\ge3$ is at least $q^{1/7}$, or
if $q$ is cubefree and either satisfies the preceding divisor
condition or is divisible by $d^2$ for some $q^{1/12}\le d\le q^{1/3}$.

In further work Pouly~\cite[Theorem~2.1]{PoulyThree} reached
$q^{2/3-\eps}$ when the product of the $p^e\parallel q$ with
$e\ge2$ is at most $q^{1/3-\eps}$. For squarefree $q$ with
a divisor of size $q^{5/17+o(1)}$ the length there is
$q^{12/17-\eps}$.

We can take both lengths up to $q^{1-\eta}$ for any fixed
$\eta>0$. The two progressions can have different initial
terms and steps.

\begin{theorem}\label{thm:ratio}
For every $0<\eta<1$ there is a $\delta_\eta>0$ with the following
property. Let $I,J$ be two arithmetic progressions modulo $q\ge2$
with invertible steps and lengths at most $q^{1-\eta}$.
For $(a,q)=1$ and arbitrary complex coefficients we have
\begin{equation*}
 \left|\sum_{m\in I}\sum_{\substack{n\in J\\(n,q)=1}}
         \alpha_m\beta_n\frac{S_q(am/n)}q\right|
 \ll_\eta q^{-\delta_\eta}\norm{\alpha}_2\norm{\beta}_2 .
\end{equation*}
The norms use counting measure and no unit condition is imposed on $m$.
For cubefree $q$ we may take $\delta_\eta=\eta^2/12$.
\end{theorem}

The restriction on each length is necessary for a uniform
power saving. Write $K$ for the full matrix, including its
zero columns. For each unit $n$, orthogonality in $m$ gives
\begin{equation*}
 \sum_{m\bmod q}\left|\frac{S_q(am/n)}q\right|^2
 =\frac{\varphi(q)}q .
\end{equation*}
For integers $1\le M,N\le q$, average the sum of the squared moduli of
the entries of the submatrix $K_{I,J}$ over all translates of
intervals of lengths $M,N$. The mean is $MN\varphi(q)^2/q^3$.
Since there are at most $\min(M,N)$ nonzero singular values,
some pair of translates satisfies
\begin{equation*}
 \norm{K_{I,J}}\ge\frac{\varphi(q)}q
              \sqrt{\frac{\max(M,N)}q}.
\end{equation*}
Thus no fixed power saving is possible when either length is
$q^{1-o(1)}$, even if the other is one.

At length $q^{1/2}$ Pouly~\cite[\S19]{Pouly} obtained a saving
of $q^{-1/64+o(1)}$ for squarefree $q$. The proof in
Section~\ref{sec:bilinear} with $k=5$ gives $q^{-1/40+o(1)}$ for
cubefree $q$. For intervals in $[-\sqrt q,\sqrt q]$ we obtain
$q^{-1/32+o(1)}$ for cubefree $q$ by taking $k=4$ and averaging
only one centre.

For prime moduli one can also take the inverses of the denominators
as an arbitrary set in a product estimate. This is possible in
the ranges of Kowalski, Michel and Sawin~\cite[Theorem~4.1]{KMS}
and Xi~\cite[Theorem~1.2]{Xi}. Fouvry, Kowalski, Michel and
Sawin~\cite[Theorem~1.3(2)]{FKMS} treat powers $mn^c$ including
$c=-1$, with one arbitrary set against a dyadic interval.
These estimates are useful near the square root. Inverting
an interval generally loses the interval structure used on
both sides of a product by Kowalski, Michel and Sawin~\cite{KMS2017}
and Blomer and Pascadi~\cite{BP}.

Ratios also arise in the study of central values of Dirichlet
$L$-functions.
Khan and Ngo~\cite[Lemma~3.2]{KN} estimated a trilinear form in
$S_p(n/(ab))$. They used the correlation estimates of Fouvry,
Ganguly, Kowalski and Michel~\cite[Proposition~3.2]{FGKM}.
The argument $kn_2/(m_1m_2)$ occurs
in Khan, Mili\'cevi\'c and Ngo~\cite[Lemma~4.2]{KMN}.
For composite moduli see Leung~\cite[\S3]{L} and Qin and
Wu~\cite[(3.5)]{QW}. Durkan and Pearce-Crump~\cite[Proposition~9.1]{DPC}
proved a bilinear estimate for $S_q(au/v)$ with a free divisor
of $q$ in the bound, by adapting the differencing arguments of
Blomer and Mili\'cevi\'c~\cite{BlM} and Mili\'cevi\'c, Qin and Wu~\cite{MQW}.

\subsection{Products in arithmetic progressions}

We now consider products in a fixed reduced residue class.
For the ternary divisor function, Friedlander and
Iwaniec~\cite{FI}, with an appendix by Birch and
Bombieri~\cite{BB},
and Heath-Brown~\cite{HB86} obtained exponents of distribution
greater than $1/2$. At prime moduli Fouvry, Kowalski and
Michel~\cite[Theorem~1.1]{FKMd} obtained $1/2+1/46$.

We take two free variables and a third variable with
arbitrary coefficients. Write $X=ABY$ for the product of the
three lengths. Pouly~\cite[Theorem~1.3 and Corollary~1.6]{Pouly}
obtained a power saving for each modulus up to $X^{1/2+\delta}$
for some $\delta>0$ if $Y\le X^{5/16-\eps}$. For two smooth
weights Pouly~\cite[Theorem~1.1 and Corollary~1.3]{PoulyThree} obtained
a saving on summing the maximal discrepancies over all
$q\le X^{1/2+\delta}$ if $AB\ge X^{2/3+2\delta+\eps}$ and
$0\le\delta\le0.00012$. In the same range he obtains a saving
for each $q$ with $q_*\le q^{0.249}$, where
$q_*=\prod_{p^j\parallel q,\,j\ge2}p^j$.
With a divisor condition he also treats three equal lengths.
For instance, for each $\eps>0$ there are $\delta,\beta,\kappa>0$
such that his individual estimate holds for $AB\ge X^{11/17+\eps}$
and $q\le X^{1/2+\delta}$ if $q_*\le X^\beta$ and $q$ has a
divisor $d$ with $|\log d/\log q-5/17|\le\kappa$.
His corollary allows sharp cutoffs chosen separately for each $y$.
We retain
this freedom and reach $Y\le X^{1/2-\eps}$ for each modulus
without any divisor condition.

Let $I,J$ be intervals of lengths $A,B\ge1$ and let $\mathcal Y$
be an arithmetic progression of at most $Y$ integers, $Y\ge1$,
with step coprime to $q$. For $(a,q)=1$ put
\begin{equation*}
 E_y=\max_{\mathcal D}
 \left|\sum_{(m,n)\in\mathcal D}
 \left(\one_{ymn\equiv a\bmod q}
       -\frac{\one_{(ymn,q)=1}}{\varphi(q)}\right)\right|.
\end{equation*}
Here $\one$ denotes an indicator and $\mathcal D$ runs over
the lattice points in subrectangles
of $I\times J$ with sides parallel to the axes. We also allow
the additional condition $n\le f(m)$ for any monotone function
$f$. For instance we can impose an upper bound on $ymn$ when
the variables are positive. The choice can depend on $y$.

\begin{corollary}\label{cor:progressions}
For $0<\eps<1/2$ there are $c,\delta>0$ such that for
$Y\le X^{1/2-\eps}$ and $q\le X^{1/2+\delta}$ we have
\begin{equation*}
 \left(\frac1Y\sum_{y\in\mathcal Y} E_y^2\right)^{1/2}
     \ll_\eps \frac{AB}{q}X^{-c}.
\end{equation*}
\end{corollary}

In particular a sum of the discrepancies with any coefficients
of Euclidean norm at most $\sqrt Y$ is $O_\eps(X^{1-c}/q)$.
The exponent $1/2$ in the condition on $Y$ is best possible.
Take $q$ prime, $Y=q$, $A=B=\sqrt q$, $\mathcal Y=[1,q]\cap\Z$,
and $I=J=[0,\sqrt q]$. Choose the rectangle $1\le m,n\le\sqrt q/2$.
For each $y<q$ the expected count tends to $1/4$, whereas
the actual count is an integer.

We prove Corollary~\ref{cor:progressions} at the end of
Section~\ref{sec:bilinear}. We include the details since the
length $Y$ can exceed the modulus of a Kloosterman sum
arising in the completion.

\subsection{Nonvanishing at a prescribed conductor}

Chowla~\cite[Chapter~VIII, Problem~3]{Chowla} conjectured that
$L(1/2,\chi)\ne0$ for every primitive quadratic character $\chi$.
One expects the same for all primitive Dirichlet characters,
as discussed by Bui and Milinovich~\cite[\S1]{BMM}.
For $\nu=0,1$ let $\cX_\nu(q)$ consist of the primitive characters
modulo $q$ with $\chi(-1)=(-1)^\nu$. Write
\begin{equation*}
 \kappa_\nu(q)=\frac{\#\{\chi\in\cX_\nu(q)\mid L(1/2,\chi)\ne0\}}
                         {|\cX_\nu(q)|}.
\end{equation*}
We call $q$ admissible if $q\not\equiv2\pmod4$. Both sets are
nonempty for all sufficiently large admissible $q$. Limits in
this problem are over such $q$, and $\av$ denotes the uniform
average on $\cX_\nu(q)$.

For prime $q$, the first and second moments of
Paley~\cite{Pal} give $\gg q/\log q$ nonzero central values.
See Khan and Ngo~\cite[p.~2082]{KN} for the two asymptotics.
Balasubramanian and V.~Kumar Murty~\cite[p.~568 and \S12]{BaMu}
proved a positive proportion for prime $q$, giving $4\%$.
In 1999 Iwaniec and Sarnak~\cite{IS} obtained $1/3$ with a
mollifier of length nearly $q^{1/2}$. Michel and VanderKam~\cite{MV}
recovered $1/3$ in 2000 with two pieces of length nearly $q^{1/4}$,
one involving the root number. A related construction for the zeta
function goes back to Soundararajan~\cite{S95}.
In 2012 Bui~\cite[Theorem~1.1]{Bui} raised the proportion to $0.3411$
by using a different second piece.

For prime $q$, Khan and Ngo~\cite[Theorem~1.1]{KN} obtained $3/8$
in 2016 by lengthening both pieces to nearly $q^{3/10}$.
Khan, Mili\'cevi\'c and Ngo~\cite[Theorem~1.1]{KMN} obtained
$5/13$ in 2022 by taking unequal lengths, nearly $q^{3/8}$
and $q^{1/4}$. Here and below proportions refer to lower limits.
Leung~\cite[Theorem~1.1]{L} proved $0.359$ for sufficiently smooth
squarefree conductors, and Qin and Wu~\cite[Theorem~1.1]{QW}
obtained $7/19$ for general conductors.

Durkan and Pearce-Crump~\cite[Theorems~1, 3 and~4]{DPC} obtained
$3/8$ in each parity class for general conductors. They obtained
$5/13$ when the product of the $p^j\parallel q$ with $j\ge2$
is at most $q^{1/2}$. Their proof of Theorem~3 gives this
bound for each parity as well. For the two classes together
they obtained $2/5-\eps$ for every $\eps>0$ and all large $q=mp^2$ with
$p$ an odd prime, $m$ odd and squarefree, $p\nmid m$ and
$p^{4-\eta}\le m\le p^{4+\eta}$ for some $\eta=\eta(\eps)>0$.

An important point of comparison is the lower bound $1/2$ under
the generalized Riemann hypothesis (GRH). M.~Ram Murty~\cite[Theorem~3]{Murty}
obtained this proportion for the characters modulo $q$ taken
together by using the explicit formula. See also Sica~\cite{Sica}
and Omar~\cite{Omar} on orders of vanishing and Hughes and Rudnick~\cite[Theorem~3.1]{HR}
on low lying zeros for prime conductors.

There is a distinction between exceeding one half for each large
$q$ and obtaining a lower limit greater than one half.
Under GRH, Zhao~\cite[Theorem~4]{Zpos} proved that for the
nonprincipal characters modulo $q$,
\begin{equation*}
 \frac{1}{\varphi(q)-1}
 \sum_{\substack{\chi\bmod q\\\chi\ne\chi_0}}
     \operatorname{ord}_{z=1/2}L(z,\chi)
 \le \frac12-\frac{\log\log q}{2\log q}
             +O\left(\frac{\log\log\log q}{\log q}\right),
\end{equation*}
where $\chi_0$ is the principal character. This gives a proportion
strictly greater than one half for every sufficiently large $q$,
with a gain tending to zero.
For the primitive characters of either parity the explicit formula
gives, under GRH,
\begin{equation*}
 \liminf_{q\to\infty}\kappa_\nu(q)\ge\frac12 .
\end{equation*}
We give the short proof in Section~\ref{sec:averages}.

\begin{theorem}\label{thm:main}
For each $\nu=0,1$ we have unconditionally
\begin{equation*}
 \liminf_{q\to\infty}\kappa_\nu(q)>0.5001.
\end{equation*}
\end{theorem}

\begin{remark}
For every sufficiently large admissible $q$, more than $50.01\%$
of the primitive characters of each parity have nonzero central
value. The gain over the bound $1/2$ from the explicit formula
under GRH is uniform in the conductor and the parity.
\end{remark}

Carneiro, Chirre and Milinovich~\cite[Theorem~1 and pp.~3--4]{Carn}
considered the points $1/2+2\pi\ii t/\log q$ for a fixed $t>0$.
For prime $q$ they obtained under GRH a lower bound which tends to
$3/4$ as $t$ tends to zero, whereas the same method gives $1/2$
at the centre.
On averaging over conductors in $[Q/2,Q]$, Drappeau, Pratt
and Radziwi\l\l~\cite[Corollary~2]{DPR} obtained a proportion
exceeding $0.51118$ under GRH. For unconditional results on
average see \v Cech and Matom\"aki~\cite{CM}.
Pratt~\cite{Pr} has pointed out a missing factor in Lemma~3.4
of his paper which affects the claimed proportion $0.50073$.

\subsection{The bilinear estimate}

The matrix $K$ satisfies
\begin{equation*}
 K(lm,ln)=K(m,n)\qquad(l\in\cU_q).
\end{equation*}
This allows us to replace the two intervals by many simultaneous
dilates. Each dilate fits into a pair of slightly longer intervals.
We average over their centres and recover a bound for the
original pair from the small overlap of the dilated supports
on the denominator side. This is where we use that $n$ is a
unit. For a fixed residue in a dilated support, a rational
approximation to the initial point of the interval reduces
the number of possible dilations to a divisor bound.

To estimate the average, Pouly~\cite{Pouly} used a weighted
fourth moment of the singular values. We take the moment of
order $2k$, with $k$ large in terms of $\eta$. If $D_x$ and
$D_y$ are the two diagonal weights, the moment is
\begin{equation*}
 \Tr\big((D_x K D_y K^*)^k\big).
\end{equation*}
Fourier expansion of the weights gives cyclic products of $k$
pairs of matrices. Averaging in $x$ and $y$ forces the row
frequencies and the column frequencies each to sum to zero.
For intervals centred at zero it is enough to average in $x$.

Over a prime field we first remove zero frequencies, merging
neighbouring factors. A single remaining pair is treated by
orthogonality. If $r\ge2$ pairs remain, we form the successive
partial sums of the row frequencies. If one value occurs just once,
Proposition~\ref{prop:trace} gives a bounded trace. Otherwise,
among $r$ partial sums there are at most $r/2$ distinct values.
The equalities impose at least $r/2$ independent conditions.
These allow us to absorb the square root bound for the trace
even when each frequency ranges over a short interval. Taking
$k$ large is essential here. The saving from each independent
condition decreases as the two original intervals get longer.

To see the role of a value occurring only once, open one sum
in the trace. The other factors act by pairs of Fourier transforms
in projective coordinates whose poles are determined by the
partial sums. We track the ranks and the inertia invariants under
successive changes of coordinate. This gives the square root
bound. For the stronger estimate we open the sum at the unique
occurrence. The pole of this coordinate is then absent from the
remaining ones. The calculation of nearby cycles in
Section~\ref{sec:inertia} shows that the resulting family is tamely ramified at zero. The last summation
introduces a wild character there, giving the additional
cancellation.

For prime powers the stationary equations in the cyclic trace
are equivalent to the return of a point under a composition of
two rational maps of the plane. Modulo a prime square a partial
sum occurring just once rules out a curve of fixed points.
At higher powers the number of lifts of a single point can be
large. We show that the mean number of fixed points is $q^{o(1)}$
when the parameters of the maps vary independently over intervals
of length $q^\alpha$, for any fixed $\alpha>0$. Here the counts
must be multiplied over the prime powers before taking the mean.
All components use the same short intervals of integers.

The two maps are flows with Hamiltonians $y$ and $x^{-2}y^{-1}$.
Iterated brackets of their vector fields give all Taylor
polynomials of a variation to any fixed order, subject to the
divergence equation. For high powers of a prime we detect the
return by additive characters and expand the final point in the
parameters after fixing a few digits. The brackets allow us to
construct a mixed derivative with many independent terms. Weyl
differencing gives cancellation at high frequencies. At low
frequencies we keep the congruence condition and vary the
derivative along with the image point. This gives a little
more than a first moment for the number of fixed points.

The remaining powers require a different argument, since a
parameter may run over an interval much shorter than $p$. We
increase the precision one digit at a time. The lifts of a
point are a plane over $\F_p$, and a path acts on these planes
by affine transformations with linear parts of determinant one.
It suffices to obtain cancellation in representations of products
of these affine groups. Following Bourgain and Gamburd~\cite{BG}
and Varj\'u~\cite{Var}, we reduce this to bounding the probability
that a prescribed direction or lift has a prescribed image.
We use also the passage from linear to affine groups of
Salehi Golsefidy and Varj\'u~\cite{SV} and Lindenstrauss and
Varj\'u~\cite{LV}.

The two prescribed elements may depend on both endpoints of the
path. We first separate the endpoints by Cauchy's inequality.
Comparing two paths with the same endpoints then gives a closed
path at the preceding precision. Except at primes where the
derivative has a repeated eigenvalue, there are at most two
common directions and at most one common lift at the starting
point. In our induction we keep an extra saving when repeated
eigenvalues are prescribed. To use the small number of choices
at the other primes, we average over changes of scale in both
coordinates. They conjugate a short translation to a translation
which still fits inside the original interval of parameters.
The divisor bound then shows that a lift cannot occur too often
under these changes of scale. For directions the same argument
leaves a short list, which we treat by varying the derivative.

For cubefree $q$ we take $k=1+\lceil2/\eta\rceil$. The two
relations on the frequencies then save exactly the factor
needed to pay for averaging the centres. The $q^{\eta/2+o(1)}$
choices of dilation give a bound $q^{-\eta/(4k)+o(1)}$
for the norm. For general $q$ we reserve some of the
frequencies for the average at higher powers. We may then
discard both relations in this average, at the cost of taking
shorter frequency intervals and a larger value of $k$.

\subsection{The application to central values}

The proof of Theorem~\ref{thm:main} uses the full range of
lengths in Theorem~\ref{thm:ratio}. Write $L_\chi=L(1/2,\chi)$
and, for $u\ge0$, let
\begin{equation*}
 P_u(\chi)=\sum_{d\le q^u}
   \frac{\mu(d)\chi(d)}{\sqrt d}\left(u-\frac{\log d}{\log q}\right),
 \qquad W_u=L_\chi P_u(\chi).
\end{equation*}
Following Khan, Mili\'cevi\'c and Ngo~\cite{KMN}, we consider
$Y=W_s+\ov{W_t}$ with $0<t<s$ and write $S=s+t$.
We shall show for $1/2<s<51/101$ and $S<1$ that
\begin{equation*}
 \av Y=S+o(1),\qquad \av|Y|^2=S^2+S+o(1).
\end{equation*}
Cauchy's inequality gives the lower bound $S/(1+S)+o(1)$.
Thus to reach $1/2$ we need to let $S$ approach one.

Consider first a prime conductor. The mixed term in the second
moment involves $L_\chi^2 P_s P_t$. In the approximate functional
equation for $L_\chi^2$ we choose lengths of orders $q^{1+\lambda}$
and $q^{1-\lambda}$ with $0<\lambda<1-S$. On the first side the
total length is less than $q^2$ by a fixed power, which suffices
by character orthogonality. On the second side the square of
the root number produces $S_q(\pm m/n)/q$ with lengths essentially
$q^{1-\lambda}$ and $q^S$. Both exponents tend to one. A power
saving in Theorem~\ref{thm:ratio} suffices since both coefficient
norms are $q^{o(1)}$. For composite $q$ the character average
involves the same bilinear forms at divisors of $q$. The small
divisors have small weights and the large ones can be treated
by the same estimate. Thus $S$ may approach one for every
admissible conductor.

Even with this mixed moment, $S<1$ would give only $1/2$ in the
limit. To obtain a strict inequality we use $\Re Y$.
When $s=t$ the variable $Y$ is real, so nothing is gained.
We take $t<1/2<s$ and show that $\Im Y=\Im(W_s-W_t)$ has
mean square bounded away from zero as $t$ tends to $1-s$.
It would be difficult to evaluate this square directly, since
it involves $L_\chi^2P_s^2$ with $2s>1$. Instead we project onto
the imaginary part of a Dirichlet polynomial. We take its
coefficients from the difference of the two products of Dirichlet
series up to $q^b$, where $b=125/202$. This leaves only a first
moment of $L_\chi$ twisted by two polynomials. A fourth moment
of exponential sums with reciprocal phases suffices to recover
the diagonal.
Graham~\cite{Graham} then gives a reduction of at least
\begin{equation*}
 \frac{s-t}{2}\left(b-\frac{s+t}{2}\right)+o(1)
\end{equation*}
in the second moment. When $s+t$ tends to one, both factors
in the main term remain positive. Since the real parts of
$W_s-W_t$ and $W_t$ have covariance $o(1)$, we may also adjust
the coefficient of $\Re W_t$ after making this projection.

It is useful to compare this argument with the work of
\v Cech and Matom\"aki~\cite[Theorem~1.3 and \S10]{CM}.
For a weighted average over conductors they proved optimality
of the balanced Michel and VanderKam mollifier in a class of
mollifiers of Bui type with length exponent below $1/2$.
They also observed that in the unbalanced case the expected
moments leave room for improvement by a further piece.
Here one length exponent exceeds $1/2$. We use the auxiliary
polynomial only to bound the part of the second moment lost on
taking real parts.

For the absolute square of $W_s$ we need $s>1/2$.
Bui, Pratt, Robles and Zaharescu~\cite[Theorem~1.1]{BPRZ}
obtained a twisted second moment for prime conductors with
$s<51/101$. We prove the central point formula in this range for
all admissible conductors. In the primitive character sum each
divisor of $q$ introduces a congruence. The zero frequencies
in the longer variable cancel on summing over these divisors.
For each nonzero shift we compare the integral along the
corresponding line with its average as the shift varies over
a unit interval. The differences are summable and combine with
the diagonal by the functional equation of the Riemann zeta
function. This gives $\av |W_s|^2=s^2+s+o(1)$ even for $s>1/2$.

Section~\ref{sec:bilinear} reduces Theorem~\ref{thm:ratio} to
estimates for complete traces and proves
Corollary~\ref{cor:progressions}. We treat finite fields in
Sections~\ref{sec:fourier}--\ref{sec:close}, prime squares in
Section~\ref{sec:square} and higher powers in
Sections~\ref{sec:powers}--\ref{sec:combine}.
In Section~\ref{sec:main} we deduce Theorem~\ref{thm:main}
from moment formulas and the estimate for the projection.
We prove these in Sections~\ref{sec:averages}--\ref{sec:second}.

\section{Reduction to complete traces}\label{sec:bilinear}

We first reduce Theorem~\ref{thm:ratio} to estimates over
finite fields and prime power rings. In upper bounds $q^{o(1)}$
denotes a quantity which is $O_\eps(q^\eps)$ for every fixed
$\eps>0$. For any modulus $q$ define the matrix
\begin{equation*}
 K_{q,c}(m,n)=
 \begin{cases}
  S_q(cm/n)/q&\text{if }n\in\cU_q,\\
  0&\text{otherwise}
 \end{cases}
 \qquad (c\in\cU_q).
\end{equation*}
On all residues write $F$ for the unitary Fourier matrix with
entries $q^{-1/2}e_q(xy)$, $P_c v(x)=v(cx)$ and
$J_0 v(x)=v(1/x)$ for units $x$, zero otherwise. We have
\begin{equation}\label{eq:factor}
 K_{q,c}=P_c FJ_0 FJ_0,\qquad \norm{K_{q,c}}\le1 ,
\end{equation}
where the norm is the operator norm on $\ell^2$. For $n$ a unit
the phase in the product is $cmy+1/(ny)$, so the substitution
$x=1/(ny)$ gives the assertion. We take $e_1=S_1=1$ and $K_{1,c}=(1)$.

If $q=dD$ with $(d,D)=1$, let $\ov D$ and $\ov d$ denote the
inverses modulo $d$ and $D$, respectively. The Chinese remainder
theorem gives
\begin{equation}\label{eq:tensor}
 K_{q,c}=K_{d,c\ov D^2}\otimes K_{D,c\ov d^2}
\end{equation}
after rescaling the variable in each Kloosterman sum.

\subsection{Complete traces}

For $(M_u v)(x)=e_q(ux)v(x)$ and $K=K_{q,c}$ put
\begin{equation}\label{eq:word}
 T_q(\boldsymbol\lambda,\boldsymbol\mu)
 =\Tr\prod_{i=1}^k(M_{\lambda_i}K M_{\mu_i}K^*) .
\end{equation}
We suppress $c$. For Kloosterman sums at products, Blomer and
Pascadi~\cite[(1.5) and \S1.5]{BP} used a fourth moment of
eigenvalues. Bian~\cite[\S6]{Bian} used a fourth trace moment
of centred permutations of the projective line. For ratios,
the case $k=2$ is the sum considered by
Pouly~\cite[(2.3)--(2.5) and Lemma~3.1]{Pouly}, who obtained
a bounded trace for nonzero frequencies over fields of
characteristic greater than $15$. We shall take $k$ large
and average the centres of the intervals before estimating
the complete sums. For general intervals we use both relations
\begin{equation}\label{eq:totals}
 \sum_{i=1}^k\lambda_i=0,\qquad\sum_{i=1}^k\mu_i=0 .
\end{equation}
For intervals centred at zero we shall also use just the first.
Under \eqref{eq:tensor} the trace factors as well.
Reducing a frequency modulo $d$ multiplies it by $\ov D$ in
the first factor, which preserves \eqref{eq:totals}.

We first state the estimate needed over a prime field, in a form
which allows extension of the field. Let $E$ be a finite field of
characteristic $p>3$, $Q=|E|$, $\psi=e_p\circ\Tr_{E/\F_p}$ and
\begin{equation*}
 (Fv)(x)=Q^{-1/2}\sum_{y\in E}\psi(xy)v(y),\qquad
 (Jv)(x)=v(x^{-1}),\qquad (M_a v)(x)=\psi(ax)v(x),
\end{equation*}
where $J$ fixes the coordinate at zero. Put $U=FJ$ and $A=U^2$.
These operators are unitary. For $\mathbf a,\mathbf b\in E^r$ put
\begin{equation}\label{eq:trace}
 T(\mathbf a,\mathbf b)=\Tr\prod_{i=1}^r (M_{a_i} A M_{b_i} A^*).
\end{equation}

\begin{proposition}\label{prop:trace}
Let $r\ge2$, $a_i,b_i\in E^\times$ and $\sum_i a_i=0$.
Write $\sigma_i=a_1+\cdots+a_i$. Then $T(\mathbf a,\mathbf b)\ll_r\sqrt Q$.
If some value occurs just once among $\sigma_1,\ldots,\sigma_r$,
then $T(\mathbf a,\mathbf b)\ll_r1$.
The constants are independent of the field and the frequencies.
\end{proposition}

We prove Proposition~\ref{prop:trace} in
Sections~\ref{sec:fourier}--\ref{sec:close}. By cyclicity, the
condition for the second estimate is equivalent to being able
to start the product at a pair for which
\begin{equation}\label{eq:sep}
 \sigma_i\ne0\quad(1\le i<r),\qquad \sigma_r=0.
\end{equation}
It always holds for $r=2$. It fails, for example, for the four
increments $a,-a,a,-a$. For alternating increments of length
four or six, the corresponding cycles of Kloosterman sums
also occur in Pouly~\cite[(3.2), Proposition~3.1 and (11.2)]{PoulyThree}.
We need a bound uniform in all nonzero frequencies at each
fixed length.

For $q=p$ we have $\rank(K_{p,c}-P_c A)\le2$ by \eqref{eq:factor}.
Replacing a contraction in a product of contractions by another
one differing from it by rank $m$ changes the trace by at most $2m$,
by the rank and norm of the difference. Since
$P_c^* M_\lambda P_c=M_{\lambda/c}$, it follows that
\begin{equation*}
 T_p(\boldsymbol\lambda,\boldsymbol\mu)
  =T(\boldsymbol\lambda/c,\boldsymbol\mu)+O(k).
\end{equation*}

\subsection{The congruences on the frequencies}

For $s=1,2$ impose the first $s$ relations in \eqref{eq:totals}.
We identify the resulting space modulo $p$ with $\F_p^{2k-s}$
by omitting the last frequency in each prescribed sum.
Averaging just one centre will give a better estimate when
the intervals are centred at zero.

\begin{lemma}\label{lem:rank}
Let $p>3$, $e=1,2$, $k\ge3$ and $s=1,2$. There are $O_k(1)$
linear subspaces $V$ of $\F_p^{2k-s}$ such that for all frequency
vectors subject to the first $s$ relations in \eqref{eq:totals}
modulo $p^e$,
\begin{equation*}
 |T_{p^e}(\boldsymbol\lambda,\boldsymbol\mu)|
 \ll_k \sum_V (p^e)^{j(V)/(k+1-s)}
    \one_{(\boldsymbol\lambda,\boldsymbol\mu)\bmod p\ \in V},
 \qquad j(V)=2k-s-\dim V .
\end{equation*}
Every proper subspace used has codimension at least $k/2$.
\end{lemma}

\begin{proof}[Proof for $e=1$]
In \eqref{eq:trace} the $M_a$ form an additive group, as do
the $A M_b A^*$. If a frequency is zero, remove its factor
and combine the two neighbours, using cyclicity at the ends.
Continue until no frequency is zero or only one pair remains.
Each removal imposes one new equation. In fact the surviving
frequencies are sums over disjoint nonempty blocks of the original
frequencies. With at least two pairs, either frequency to be removed
is free subject to the prescribed totals. After setting it to zero we
can still prescribe all the new block sums subject to the totals,
by splitting the sum of the two neighbours arbitrarily.

Suppose $r$ pairs remain. The $k-r$ equations already imposed are
independent. If $r=1$ the remaining $a$ is zero. The trace of
$A M_b A^*$ is zero unless $b=0$, when it is $p$.
For $s=1$ the last vanishing supplies one more equation.
Thus $j=k+1-s$ in the latter case. For $r\ge2$ all frequencies
are nonzero. If a partial
sum occurs just once we use the bound $O_k(1)$ of
Proposition~\ref{prop:trace}. Otherwise there are $m\le r/2$
distinct partial sums. Specifying the partition by equal values
imposes $r-m$ further independent equations, since
$\sigma_1,\ldots,\sigma_{r-1}$ are free and $\sigma_r=0$.
The combined rank is $k-m\ge k/2$, so the bound $O_k(\sqrt p)$
also suffices. There are $O_k(1)$ possible choices of the removals
and partitions. Retaining just their equations gives the required
subspaces, including the full space for the bounded contribution.
\end{proof}

For $e=2$ the same removals are made modulo $p$, but no unitary
replacement is available. We prove this case in
Section~\ref{sec:square} by counting stationary points.

\subsection{An average at higher powers}

We need an estimate for a product over the primes with
$p^3\mid q$. The frequencies at different primes come from the
same short intervals of integers. We shall use the following
proposition without any condition on the two sums of frequencies.

\begin{proposition}\label{prop:powers}
Let $0<\alpha<1$. There exists $k_0=k_0(\alpha)$ with the following
property for every fixed $k\ge k_0$. Take $k$ pairs of integers.
Choose the entries of the first $k_0$ pairs independently and
uniformly from arbitrary intervals of at least $q^\alpha$ integers
each and fix the others arbitrarily. For each $p^e\parallel q$
with $e\ge3$, reduce all the integers modulo $p^e$, multiplying
each by an arbitrary fixed unit. Denote the resulting two sequences
by $\boldsymbol\lambda_p,\boldsymbol\mu_p$. Then
\begin{equation*}
 \E\prod_{\substack{p^e\parallel q\\e\ge3}}
   |T_{p^e}(\boldsymbol\lambda_p,\boldsymbol\mu_p)|
 \ll_{\alpha,k} q^{o(1)}
\end{equation*}
uniformly in the fixed parameters, including the units $c$ of
the kernels.
\end{proposition}

The proof will occupy Sections~\ref{sec:powers}--\ref{sec:combine}.
We first give the deduction of Theorem~\ref{thm:ratio}.

\subsection{Averaging the centres}

Let $0<\eta<1$. For cubefree $q$ take
$k=1+\lceil2/\eta\rceil$ and $H=\lfloor q^{\eta/2}\rfloor$.
Otherwise take $\alpha=\eta/20$, $k_0$ as in
Proposition~\ref{prop:powers},
$k\ge\max(8k_0,1+20/\eta)$ fixed and $H=\lfloor q^{\eta/10}\rfloor$.
Write $x_+=\max(x,0)$ and put
\begin{equation*}
 w(h)=\frac{(H-|h|)_+}{H^2}\qquad(h\in\Z).
\end{equation*}
For $x\bmod q$ let $D_x$ be the diagonal matrix with entries
\begin{equation*}
 D_x(z)=\left|\frac1H\sum_{j=1}^H e_q(j(z-x))\right|^2
        =\sum_h w(h)e_q(h(z-x)).
\end{equation*}
In particular $D_x(z)\gg1$ if the circular distance from $z$ to
$x$ is at most $q/(10H)$. We claim that
\begin{equation}\label{eq:moment}
 \frac1{q^2}\sum_{x,y\bmod q}\Tr((D_x K D_y K^*)^k)
 \ll_{\eta,k} q^{o(1)}
 \begin{cases}
 H^{-2}&\text{for cubefree }q,\\
 1&\text{otherwise}.
 \end{cases}
\end{equation}
Each trace is nonnegative, since by cyclicity it is a moment
of the squared singular values of $D_x^{1/2}K D_y^{1/2}$.

The $w(h)$ are nonnegative and sum to one. Expanding the trace
and averaging over $x,y$ imposes \eqref{eq:totals} modulo $q$.
For large $q$ both totals are zero as integers since $kH<q$.
Take absolute values of the resulting complete traces and use
their factorization. We first deal with the primes of exponent
one and two.

For these primes apply Lemma~\ref{lem:rank} with $s=2$, using the trivial
bound at $2,3$. In the cubefree case retain the resulting
majorants in all $2k-2$ free frequencies, eliminating the last
pair. Otherwise project their subspaces onto the coordinates
of pairs $k_0+1$ to $k-1$. Each nonconstant term has initial
codimension $j\ge k/2$ by the proof of the lemma. The codimension
after projection is at least $j-2k_0\ge j/2$.

For clarity, suppose that at each prime of a set of prime divisors
of $q$ we impose conditions modulo $p$ on independent integers
in a fixed order. A pivot is a coordinate with $O_k(1)$ possible
residues given all the later coordinates. Linear equations of
rank $j$ give $j$ pivots by row reduction. If there are $j_p$
pivots at $p$ and the intervals have lengths at least $H$, the
probability of all the conditions is
\begin{equation}\label{eq:pivot}
 \ll_k q^{o(1)}\prod_p P_p^{-j_p},\qquad
 1\le P_p\le p,\quad \prod_p P_p\le 2H .
\end{equation}
In fact if a coordinate is a pivot at the primes in $\mathcal P$,
then given the later coordinates its probability is at most
\begin{equation*}
 C_k^{|\mathcal P|}\left(\frac1H+
                    \prod_{p\in\mathcal P}\frac1p\right)
 \le 3 C_k^{|\mathcal P|}\prod_{p\in\mathcal P}P_p^{-1}
\end{equation*}
by the Chinese remainder theorem. Sum out the coordinates in order.
A fixed factor per prime costs $q^{o(1)}$ by the divisor bound.
The same argument applies to the distribution $w$, by comparison
with the uniform distribution on $[-H,H]$.

Take $P_p=p^{e/(k-1)}$ in the cubefree case and
$P_p=p^{2e/(k-1)}$ otherwise. Their product is at most $2H$ by
the choice of $k$. On expanding the product of the majorants,
\eqref{eq:pivot} absorbs the factor $p^{ej/(k-1)}$ in every
term. Thus the mean of this product is $O_k(q^{o(1)})$.
For cubefree $q$ it remains to bound the two weights of the
determined frequencies by $H^{-2}$, giving \eqref{eq:moment}.

Otherwise, after projection the majorants no longer use the
first $k_0$ pairs or the last pair. We may now remove both
total conditions by positivity. For fixed values of all but
the first $k_0$ pairs, Proposition~\ref{prop:powers} bounds the
mean of the remaining product by $O_{\eta,k}(q^{o(1)})$.
Here again the distribution $w$ is dominated by a constant
times the uniform distribution on $[-H,H]$. This proves
\eqref{eq:moment}.

We record also what we get on averaging just the first centre.
For cubefree $q$, any fixed $k\ge3$ and $H=\lfloor q^{1/k}\rfloor$,
\begin{equation}\label{eq:onecentre}
 \frac1q\sum_{x\bmod q}\Tr((D_x K D_0 K^*)^k)\ll_k H^{-1}q^{o(1)}.
\end{equation}
Here the only determined frequency is $\lambda_k$, whose
weight is at most $H^{-1}$. In the remaining $2k-1$ frequencies
we use Lemma~\ref{lem:rank} with $s=1$ and \eqref{eq:pivot}
with $P_p=p^{e/k}$. This accounts for the change from $k-1$
to $k$ in the choice of $H$.

\subsection{Simultaneous dilations}

\begin{proof}[Proof of Theorem~\ref{thm:ratio}]
Dividing each progression by its step changes only $c$, so we
take intervals $I,J$. Let $u,v$ be unit vectors supported in
$I,J\cap\cU_q$, respectively. For
\begin{equation*}
 R=\lfloor q^{\eta/2}/100\rfloor,\qquad
 \cL=\{1\le l\le R\mid (l,q)=1\}
\end{equation*}
we have $|\cL|=R\varphi(q)/q+O(q^{o(1)})=q^{\eta/2+o(1)}$ by
inclusion and exclusion. Define $u_l(lm)=u(m)$ and $v_l(ln)=v(n)$.
Then $\langle u,Kv\rangle=\langle u_l,Kv_l\rangle$ for each $l\in\cL$.
Here the inner product is conjugate linear in the first variable.
Both dilated intervals are contained in arcs of length
$Rq^{1-\eta}\le q/(100H)$. Consequently for each $l$ there
are $\gg(q/H)^2$ pairs of centres $x,y$ for which $D_x,D_y$
are bounded below by an absolute positive constant on the
respective supports. Call these pairs admissible for $l$.

Fix $x,y$ and consider only the $l$ for which they are admissible.
Put $P=D_x^{1/2}K D_y^{1/2}$ and $w_l=D_y^{-1/2}v_l$,
inverting the diagonal matrices only on the relevant supports.
By Cauchy's inequality and convexity,
\begin{align*}
 |\langle u,Kv\rangle|^{2k}
 &=|\langle D_x^{-1/2}u_l,P w_l\rangle|^{2k}
 \ll_k\langle w_l,P^*P w_l\rangle^k\\
 &\le \norm{w_l}_2^{2k-2}\langle w_l,(P^*P)^k w_l\rangle .
\end{align*}
We need a bound for the overlap only on the denominator side.

Write $J=\{b+j\bmod q\mid 1\le j\le |J|\}$. By Dirichlet
approximation take $1\le d\le R$ and $a\equiv bd\pmod q$ with
$|a|\le q/R$. If $z\in\supp v_l$, then for some $j$,
\begin{equation*}
 l(a+dj)\equiv dz\pmod q,\qquad
 |l(a+dj)|\le q+R^2 q^{1-\eta}\le2q.
\end{equation*}
Since $z$ is a unit and $0<d<q$, the product is nonzero even
if $d$ is not a unit. It takes $O(1)$ integer values. The divisor
bound gives at most $q^{o(1)}$ choices for $l$ at each $z$.
Thus for every vector $v'$,
\begin{equation*}
 \sum_l|\langle w_l,v'\rangle|^2
 \ll\sum_l\sum_{z\in\supp v_l}|v'(z)|^2
 \ll q^{o(1)}\norm{v'}_2^2 .
\end{equation*}
Apply this to an orthonormal eigenbasis of $P^*P$ and sum over
all $x,y$. By \eqref{eq:moment} we obtain
\begin{equation*}
 |\cL|(q/H)^2\,|\langle u,Kv\rangle|^{2k}
 \ll q^{o(1)}\sum_{x,y}\Tr((D_x K D_y K^*)^k)
 \ll (q/H)^2 q^{o(1)}
 \begin{cases}
 1&\text{for cubefree }q,\\
 q^{\eta/5}&\text{otherwise}.
 \end{cases}
\end{equation*}
Hence the norm is at most $q^{-3\eta/(20k)+o(1)}$. For cubefree
$q$ we get $q^{-\eta/(4k)+o(1)}$. If $\eta<3/5$ then $k<3/\eta$,
using $k<2+2/\eta$ for $\eta\le1/2$ and $k=5$ otherwise.
For $\eta\ge3/5$ use $|S_q(z)|\le q^{1/2+o(1)}$ and the
Hilbert--Schmidt norm to get $q^{1/2-\eta+o(1)}$.
Here we used Weil~\cite{V} at primes. At $p^2$ summation in
the last digit forces $x^2\equiv z\bmod p$ and gives a bound
$2p$. The Chinese remainder theorem now suffices.
\end{proof}

For cubefree $q$ and $I,J\subset[-\sqrt q,\sqrt q]$ take $k=4$,
$H=\lfloor q^{1/4}\rfloor$ and $R=\lfloor q^{1/4}/100\rfloor$.
Every dilate lies within $q/(100H)$ of zero. We can therefore
keep the second centre at zero and sum over $\gg q/H$ choices
of the first centre. The same overlap bound holds, since
$z=ln$ as integers on taking the least absolute representative
of $z$ and $0<|n|\le\sqrt q$. Thus \eqref{eq:onecentre} gives
\begin{equation*}
 R(q/H)|\langle u,Kv\rangle|^8\ll q^{o(1)}q/H,
\end{equation*}
which gives the asserted saving $q^{-1/32+o(1)}$.

\subsection{Two variables in a residue class}

\begin{proof}[Proof of Corollary~\ref{cor:progressions}]
We follow Pouly~\cite[\S\S17--18]{Pouly}. In each term of the
completion let $r$ denote the modulus of the Kloosterman sum
after removing a common divisor. We shall use the contraction
on all residues when $r$ is small and Theorem~\ref{thm:ratio}
when $r$ is large.

Write $\eta=\eps/2$ and choose
\begin{equation*}
 0<\delta<\min(\eps/40,\delta_\eta/25),\qquad W=X^{\delta/4},
\end{equation*}
where $\delta_\eta$ is from Theorem~\ref{thm:ratio}.
Suppose first that in place of the domain we have weights
$f(m)g(n)$ supported on intervals of lengths $O(A),O(B)$ with
\begin{equation*}
 A^j\|f^{(j)}\|_\infty+B^j\|g^{(j)}\|_\infty\ll_j W^j
 \qquad(j\ge0).
\end{equation*}
For any coefficients $\gamma_y$ of Euclidean norm at most
$\sqrt Y$ we show that the sum of the weighted discrepancies
against $\gamma_y$ is $O_\eps(X^{1-3\delta}/q)$.

Restrict to $(y,q)=1$ and write
$\wh f(t)=\int_{\R} f(u)e(-tu)\dint u$.
By Poisson summation in $m,n$, before
subtracting the mean over $a\in\cU_q$ we obtain
\begin{equation*}
 \frac1{q^2}\sum_y\gamma_y\sum_{h,k\in\Z}
 \wh f(h/q)\wh g(k/q)
 \sum_{v\in\cU_q}e_q(hv+ak/(yv)).
\end{equation*}
Terms with $hk=0$ are independent of $a$. It suffices to bound
the remaining sum uniformly in $a$. Integration by parts permits
restriction to $0<|h|\le X^\delta q/A$ and
$0<|k|\le X^\delta q/B$ with error $O(X^{-10})$, since the
Fourier transforms divided by $A,B$ are bounded by fixed
multiples of $(1+|h|A/(qW))^{-j}$ and $(1+|k|B/(qW))^{-j}$ for
any $j$. Translations of the supports have no effect on these
bounds.

By Selberg's identity, in the form of Harcos and
K\'arolyi~\cite[(2)]{HK} or Xi~\cite[(1.1)]{SelXi}, the inner sum is
\begin{equation*}
 \sum_{d\mid(h,k,q)}d S_{q/d}\left(\frac{a(h/d)(k/d)}{y}\right).
\end{equation*}
Fix $d$ and write $r=q/d$. Group the pairs by $x=(h/d)(k/d)$.
After division by $AB$ their coefficients have modulus at most
$X^{o(1)}$ by the divisor bound, and
\begin{equation*}
 0<|x|\le M=\frac{X^{2\delta}r^2}{AB}\le r X^{3\delta-\eps}.
\end{equation*}
Thus we may assume $M\ge1$ and $r\ge2$. The two coefficient
norms modulo $r$ are at most $X^{o(1)}\sqrt M$ and
$\sqrt{Y(1+Y/r)}$, the latter by Cauchy's inequality on each
residue class. Let $G$ be the norm of $K_{r,a}$ restricted to
the images of these two ranges. After division by $X/q$, the
contribution is at most
\begin{equation*}
 \frac{AB}{X} X^{o(1)}\sqrt{MY(1+Y/r)}\,G
 =X^{\delta+o(1)}\frac r{\sqrt X}\sqrt{1+Y/r}\,G .
\end{equation*}
If $r<X^{1/2-\eps/4}$ use $G\le1$ and
$r/\sqrt X+\sqrt{rY/X}\le2X^{-\eps/4}$. Otherwise the lengths
$2M+1,Y$ are at most $r^{1-\eta}$ for large $X$. Now
$G\ll_\eps r^{-\delta_\eta}$ by Theorem~\ref{thm:ratio}.
As $r\ge X^{3/8}$ in this case, both bounds give the assertion
on summing over $d\mid q$.

For the sharp domains use nonnegative smooth partitions of
unity on the two intervals. For $A\ge W$ take translates of
a bump of width $2A/W$ at spacing $A/W$, normalized by their sum.
Use only the translates meeting $I$. If $A<W$, isolate each
integer of $I$ by a bump of radius $1/3$ equal to one there.
Make the same choices for $J$. The resulting $O(W^2)$ products
satisfy the derivative bounds above.

For each $y$ fix a maximizing domain and let $\lambda_y\ge0$
with $\sum_y\lambda_y^2\le Y$. A product supported entirely
in the domain on the lattice contributes at most
$O_\eps(X^{1-3\delta}/q)$ to the sum of absolute discrepancies
against $\lambda_y$, by taking the appropriate signs and the
indicator of this choice in $\gamma_y$. For a product meeting
both the domain and its complement on the lattice, the absolute
discrepancy on the part inside is at most the full absolute
discrepancy plus twice the expected count on the full product.
The first bound therefore still applies to the discrepancies.

For each $y$ the expected counts on the boundary products total
$O(X^{o(1)}AB/(qW))$. In fact when $A,B\ge W$, the rectangle
and the monotone graph, including the segments at jumps, meet
$O(W)$ grid cells along their boundaries. Each product meets a
bounded number of adjacent cells and has $O(AB/W^2)$ lattice
points. When $A<W$, each fixed integer $m$ gives an interval
in $n$, so there are only $O(1)$ boundary products for each $m$
if $B\ge W$. The case $B<W\le A$ follows from the interval
property of the horizontal sections. There are no boundary
products if both lengths are smaller than $W$. Consequently
\begin{equation*}
 \sum_y\lambda_y E_y\ll_\eps
    (W^2 X^{-3\delta}+X^{o(1)}/W)X/q
\end{equation*}
since $\sum_y\lambda_y\le Y$. Taking the supremum over these
$\lambda_y$ proves the corollary, for example with $c=\delta/8$.
\end{proof}

\section{A Fourier transform estimate over extensions}\label{sec:fourier}

We begin the proof of Proposition~\ref{prop:trace}. The two
estimates in the proposition require different arguments. We
first open one Kloosterman sum and fix its summation variable.
Two Fourier transforms then allow us to pass from one factor
of the trace to the next. For the stronger estimate we shall
also need cancellation in the last variable.

\subsection{Opening the last sum}

We keep $E,\mathbf a,\mathbf b$ as in Proposition~\ref{prop:trace}.
Over a finite extension $E'$ we use the character
$\psi\circ\Tr_{E'/E}$. We use the same notation for the matrices
over each field, changing the normalizing constants with the field.
Conjugating \eqref{eq:trace} by $U$ gives pairs of factors
\begin{equation*}
 U^*M_aU=JF^*M_aFJ,\qquad UM_bU^*=FJM_bJF^*.
\end{equation*}
Extend them by zero at $\infty$. On $\PP(E)$ write
\begin{equation*}
 R_a v(z)=v\left(\frac{z}{1-az}\right),\qquad
 C_b(x,y)=\frac1Q\sum_{u\in E^\times}\psi\big(b/u+u(x-y)\big)
 \quad(x,y\in E).
\end{equation*}
Set $C_b(x,y)=0$ when either argument is infinite. Since
$F^*M_aFv(z)=v(z-a)$, the first conjugate agrees with $R_a$
except possibly in the rows $0,\infty,1/a$. On the affine line
$C_b=F D_b F^*$, where $D_b$ has diagonal entries $\psi(b/u)$
for $u\ne0$ and zero for $u=0$. The second conjugate differs
from $C_b$ by the projection onto the constants on $E$.
All operators are contractions. Thus
\begin{equation}\label{eq:flat}
 T^\flat=\Tr\prod_{i=1}^r R_{a_i}C_{b_i},\qquad |T-T^\flat|\le 8r.
\end{equation}

For $\sigma_0=0$, $\sigma_i=a_1+\cdots+a_i$ put
$h_i(z)=z/(1-\sigma_i z)$ and $p_i=h_i^{-1}(\infty)$.
For any projective coordinate $h$ let
$C_b^{[h]}(z,z')=C_b(h(z),h(z'))$. Since $R_a R_{a'}=R_{a+a'}$
and $\sigma_r=0$, moving the permutations to the right gives
\begin{equation*}
 T^\flat=\Tr(B C_{b_r}),\qquad
 B=C_{b_1}^{[h_1]}\cdots C_{b_{r-1}}^{[h_{r-1}]} .
\end{equation*}
In particular $h_0=h_r$ is the identity and consecutive poles
are distinct. For $v_t(z)=\psi(tz)$ on $E$ with $v_t(\infty)=0$,
opening $C_{b_r}$ gives
\begin{equation}\label{eq:open}
 T^\flat=\sum_{t\in E^\times}\psi(b_r/t)g(t),\qquad
 g(t)=\frac1Q\langle v_t,Bv_t\rangle .
\end{equation}

We shall use bounds over extensions before making the constants
uniform. In particular we need no estimates for the growth of
the conductors of the successive transforms.

\begin{lemma}\label{lem:point}
Fix $t\in\ov E^\times$. For all finite extensions $E'$ of $E(t)$,
\begin{equation*}
 |g_{E'}(t)|\ll_{E,\mathbf a,\mathbf b,t}|E'|^{-1/2},
\end{equation*}
where $g_{E'}$ denotes the coefficient in \eqref{eq:open} over $E'$.
\end{lemma}

Up to an error of bounded Euclidean norm, $Bv_t$ will be the trace
function of a geometrically irreducible sheaf of rank at least two.
To verify the rank condition even when a pole occurs several times,
we keep track of the drops at the finite points of each new chart
and of part of the ramification at its pole.

\subsection{Ranks and stalks under the Fourier transform}

Fix $\ell=3$ and an isomorphism $\Qell\simeq\C$. We use geometric
Frobenius and view $\psi$ as an $\ell$-adic character via this
isomorphism. Write $\cL_{\psi(f)}$ for the Artin--Schreier sheaf
attached to a regular function $f$. Its trace at an $E$-point
is $\psi(f)$, with the analogous convention over extensions.
By a middle extension $\cF$ on $\PP$ we mean the ordinary direct
image of a lisse sheaf on a dense open. We denote its trace function
by $t_{\cF}$.
We take the unramified twist $(1/2)$ on which Frobenius over $E$
acts by $Q^{-1/2}$, an $\ell$-adic unit.

For the ramification and cohomology formulas used below we refer to
Katz~\cite[Chapters~1 and~2]{KatzG}. Let $\cF$ be a geometrically
irreducible middle extension of rank $f$ on $\PP$. At a geometric point $v$ put
\begin{equation*}
 d_v(\cF)=f-\dim\cF_{\bar v},\qquad
 \rho_v(\cF)=\sum_{\lambda\ge0}\min(1,\lambda)m_v(\lambda),
\end{equation*}
where $m_v(\lambda)$ is the multiplicity of the upper numbering
break $\lambda$ of the inertia representation. We write $\Sw_v$ for the Swan
conductor $\sum_\lambda\lambda m_v(\lambda)$. The stalk consists
of the inertia invariants. Since they lie in the part of break zero,
\begin{equation}\label{eq:drop}
 0\le\rho_v(\cF)\le d_v(\cF)\le f,\qquad
 \rho_v(\cF)\le\Sw_v(\cF).
\end{equation}
These quantities are preserved by a change of projective
coordinate.

In a coordinate $x$ with pole $c$ denote by $T_\pm$ the
Fourier--Deligne transforms with kernels $\cL_{\psi(\pm xu)}$,
shift $[1]$ and twist $(1/2)$. They are inverse to each other.
Suppose that on the affine chart $\cF$ is geometrically distinct
from every $\cL_{\psi(ax)}$ with $a\in\ov E$, including $a=0$.
Then $\cH=T_\pm\cF$ is a single geometrically irreducible middle
extension, with the same exclusion of linear phases. We extend it
over infinity by middle extension. For preservation of simple
perverse sheaves see Brylinski~\cite[Corollaire~9.11]{Bryl}.
We use Fourier inversion and the classification on the affine
line of Laumon~\cite[Th\'eor\`emes 1.2.2.1 and 1.4.2.1]{Lau}
and Katz~\cite[Theorem~2(3),(4)]{KatzFT}. In this classification
$\cF[1]$ has type $\mathrm T_3$, which is preserved by the
transform. At a finite point $u$
the stalk of $\cH$ is
\begin{equation*}
 H_c^1(\A_{\ov E},\cF\otimes\cL_{\psi(\pm ux)})(1/2).
\end{equation*}
The group in degree zero vanishes since there are no punctual
sections. A nonzero group in degree two would give geometric
coinvariants after twisting, contrary to irreducibility and
the exclusion of linear phases. On the affine chart the trace
function is therefore $-Ft_{\cF}$ or $-F^*t_{\cF}$, respectively.
If $\cF$ is mixed of weights at most zero, so is $\cH$.
Compact direct image in degree one raises the bound by one,
the twist lowers it by one, and the bound persists under middle
extension by Deligne~\cite[1.8.9, 1.8.13 and 3.3.1]{Del}.
In particular the absolute value of each trace is at most the rank.

We record the formulas which will allow us to change the pole at
each step. Applying the Grothendieck--Ogg--Shafarevich formula
on the lisse open and adding the finite stalks gives the dimension
\begin{equation}\label{eq:stalk}
 \sum_{v\ne c}(d_v(\cF)+\Sw_v(\cF))
       +\Sw_c(\cF\otimes\cL_{\psi(\pm ux)})-f .
\end{equation}
At the finite points of the chart the twisting sheaf is unramified.
At $c$ the last Swan conductor is generically
$W_c=\sum_\lambda\max(1,\lambda)m_c(\lambda)$.
A nonzero linear phase has break one. Twisting raises
smaller breaks to one and preserves larger breaks. On the summand of break
one a decrease requires a nonzero invariant of the twisted summand
under the upper numbering group $I_c^1$. Hence the original
summand must contain the inverse of the twisting character on
$I_c^1$. Distinct values of $u$ give distinct characters there,
since their quotient has break one. Only finitely many can occur,
since the wild inertia image of an $\ell$-adic representation is finite.

Taking the generic value in \eqref{eq:stalk} and comparing with
the stalks at finite points gives
\begin{align}
 \rank\cH&=\sum_{v\ne c}(d_v(\cF)+\Sw_v(\cF))
              +\sum_{\lambda>1}(\lambda-1)m_c(\lambda),\label{eq:rank}\\
 d_u(\cH)&=W_c-\Sw_c(\cF\otimes\cL_{\psi(\pm ux)}),\label{eq:finite}\\
 d_0(\cH)&=f-\rho_c(\cF).\label{eq:zero}
\end{align}
In particular all finite drops of the transform are determined
by the inertia representation at the pole.

\subsection{Changing the pole}

The operator $C_b^{[h]}$ uses two Fourier transforms with a twist
between them. The twist is unramified at infinity, so the drops
away from the pole of $h$ are unchanged after the two transforms. At that
pole we shall compare the two Swan conductors at the origin of
the Fourier variable. This is where the truncated sum $\rho_v$
is useful.

\begin{lemma}\label{lem:step}
Let $\cF$ be a geometrically irreducible middle extension on $\PP$
of weights at most zero. Let $h\in\operatorname{PGL}_2(E)$ have
pole $c$ and let $w\ne c$ be a geometric point of $\PP$. Suppose that
\begin{equation}\label{eq:dominance}
 \rho_w(\cF)\ge1,\qquad \rho_w(\cF)\ge d_v(\cF)\quad(v\ne w).
\end{equation}
For $b\in E^\times$ there is a geometrically irreducible middle
extension $\cF'$ of weights at most zero such that
\begin{align*}
 d_v(\cF')&=d_v(\cF)\quad(v\ne c),\\
 \rho_c(\cF')&\ge d_w(\cF)+\rho_w(\cF)-\rho_c(\cF)\ge d_w(\cF).
\end{align*}
Moreover $\norm{C_b^{[h]}t_{\cF}-t_{\cF'}}_2$ is bounded independently
of the finite extension over which the functions are evaluated.
\end{lemma}

\begin{proof}
Use $x=h(z)$ as coordinate. The sheaf $\cF$ is wildly ramified at
the finite point $w$, so the Fourier transform formulas apply.
Put $\cH=T_-\cF$. Twist $\cH$ on $\G$ by $\cL_{\psi(b/u)}$ and
take middle extension to obtain $\cH'$. By \eqref{eq:rank},
\begin{equation}\label{eq:lower}
 R=\rank\cH=\rank\cH'\ge d_w(\cF)+\Sw_w(\cF)
                    \ge d_w(\cF)+\rho_w(\cF)\ge2.
\end{equation}
The twist preserves geometric irreducibility. Since both ranks are
at least two, we may apply $T_+$ to $\cH$ and $\cH'$, obtaining
$\cF$ and a sheaf $\cF'$ in the $x$-coordinate. Extend back over
$c$. The two sheaves in the $u$-coordinate have the same inertia
representation at infinity, where $b/u$ is regular.
Thus \eqref{eq:finite} gives equality of the drops away from $c$.

Apply \eqref{eq:zero} to $\cF$ and \eqref{eq:rank} to $\cH$.
Since $T_+\cH=\cF$, the contribution at zero to the latter rank
is $d_0(\cH)+\Sw_0(\cH)$. Thus
\begin{equation*}
 \rho_c(\cF)=\rank\cF-d_0(\cH)\ge\Sw_0(\cH).
\end{equation*}
Fourier inversion gives the same inequality for $\cF',\cH'$.
On the part of $\cH$ with breaks at least one, the Swan conductor
is at least the dimension of that part. The complementary part
has break one after the twist. Hence
\begin{equation*}
 \rho_c(\cF)+\rho_c(\cF')\ge\Sw_0(\cH)+\Sw_0(\cH')\ge R .
\end{equation*}
This and \eqref{eq:lower} prove the lower bound at $c$, as
$\rho_c(\cF)\le d_c(\cF)\le\rho_w(\cF)$.

Write $v(x)=t_{\cF}(h^{-1}(x))$ and define $v'$ in the same way.
For $u\ne0$ the twist is lisse and commutes with taking inertia
invariants. With $\delta_0$ the unit vector at zero, we obtain
\begin{equation*}
 t_{\cH'}=-D_b F^*v+t_{\cH'}(0)\delta_0,\qquad
 v'=C_b v-t_{\cH'}(0)F\delta_0 .
\end{equation*}
The kernel vanishes at $c$. Unitarity of $F$ now gives
\begin{equation*}
 \norm{C_b^{[h]}t_{\cF}-t_{\cF'}}_2^2
     =|t_{\cH'}(0)|^2+|t_{\cF'}(c)|^2\le R^2+(\rank\cF')^2,
\end{equation*}
by the weight bounds. Both ranks are independent of the extension.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:point}]
Make the construction over $E(t)$, starting from the middle
extension of $\cL_{\psi(tz)}$. At $p_r=\infty$ both the drop
and $\rho_{p_r}$ are one and all other drops are zero.
Apply Lemma~\ref{lem:step} successively with
$h_{r-1},\ldots,h_1$. At the first step $\rho_{p_{r-1}}$
for the new sheaf is at least two, since the initial sheaf was
unramified there. At every step the new $\rho_c$ dominates
all other drops, which are unchanged, and is at least the
previous distinguished value. Thus \eqref{eq:dominance} holds
at the new pole. Consecutive poles are distinct, so the argument
continues even if a previous pole is visited again. The final
rank is at least two by \eqref{eq:drop}. The errors in Euclidean
norm remain bounded over all extensions since the subsequent
kernels are contractions.

Tensor the final sheaf on a common lisse open in the affine line
by $\cL_{\psi(-tz)}$. It is geometrically irreducible of rank at
least two. Hence it has no geometric coinvariants and $H_c^2=0$.
Also $H_c^0=0$, and $\dim H_c^1$ is fixed over all extensions.
The trace formula and Deligne~\cite[3.3.4]{Del} bound the sum
over this open by $O(|E'|^{1/2})$. The omitted points contribute
$O(1)$. Pairing the error with $v_t$ costs $O(|E'|^{1/2})$
by Cauchy's inequality. Division by $|E'|$ in \eqref{eq:open}
proves the lemma.
\end{proof}

\section{Wild inertia at zero}\label{sec:inertia}

We construct the family giving $g(t)$ for all the frequencies in
Proposition~\ref{prop:trace}. Under \eqref{eq:sep} every $h_i$
with $1\le i<r$ is regular at infinity. We shall show in this
case that the family is tamely ramified at zero in each cohomological
degree. This will allow us to use cancellation from $\psi(b_r/t)$
in \eqref{eq:open}.

\subsection{The family of matrix coefficients}

On $X=(\PP)^r_{\mathbf z}\times(\PP)^{r-1}_{\mathbf u}$ with
coordinates $z_0,\ldots,z_{r-1}$ and $u_1,\ldots,u_{r-1}$,
let $V$ be the open set where $z_0,z_{r-1}$ are finite and,
for $1\le i<r$, both $h_i(z_{i-1})$ and $h_i(z_i)$ are finite
and $u_i\in\G$. Put
\begin{equation*}
 f_i=h_i(z_{i-1})-h_i(z_i),\qquad
 \Phi=t(z_{r-1}-z_0)+\sum_{i=1}^{r-1}(b_i/u_i+u_if_i).
\end{equation*}
For the projection $\pi_t\colon V\times\A_t\to\A_t$ put
\begin{equation}\label{eq:family}
 \cG=R\pi_{t,!}\cL_{\psi(\Phi)}(r).
\end{equation}
We use the Artin--Schreier cover of degree $p$ with the
character $e_p$ of $\F_p$. Expanding the kernels in $B$ and
applying the trace formula shows that the trace of $\cG$ is
$g(t)$ over $E$ and over each finite extension. The Tate twist
accounts for $Q^{-1}$ and the $r-1$ kernel denominators over $E$.
In particular all the loci $f_i=0$ remain in $V$.

Let $S$ be the strict henselization of the $t$-line over $\ov E$
at zero, with special point $o$, generic point $\eta$ and geometric
generic point $\bar\eta$. Denote by $P_t$ the wild subgroup of
$I_t=\Gal(\bar\eta/\eta)$.

\begin{proposition}\label{prop:inertia}
Under \eqref{eq:sep}, $P_t$ acts trivially on every cohomology
group of $\cG_{\bar\eta}$.
\end{proposition}

Let $\cO$ be the ring of integers in a finite unramified extension
of $\mathbb Q_\ell$, $\ell=3$, containing the chosen $p$-th
roots of unity. We first work over its residue field $\Lambda$
with the reduction of our character.
The additive character remains nontrivial. We use the nearby cycles
functor $R\Psi$ over $S$, with its inertia action. For the stalk
formula, smooth pullback, proper pushforward and proper comparison
we refer to Illusie~\cite[(1.4)--(1.7) and p.~86]{Ill}, including the
finiteness statement following (1.8). The formulas for
$\F_\ell$-coefficients apply by forgetting scalars, by naturality
for the $\Lambda$-action. A lisse factor on the total space comes
out of $R\Psi$ with its restriction to the special fibre, since it
is constant on an \'etale neighbourhood of each geometric point.
It contributes no inertia at a special stalk.

\subsection{A linear phase}

At a point with $u_i=\infty$ the term $b_i/u_i$ is regular.
The difficulty is the phase $u_i f_i$ when $f_i$ tends to zero.
We need to distinguish restriction to $f_i=0$ after taking nearby
cycles from taking nearby cycles on $f_i=0$.

Let $Y$ be separated and of finite type over $S$, let $f$ be
regular on $Y$ and put $k\colon D=V(f)\hookrightarrow Y$. Denote by
$\pi\colon\PP_u\times Y\to Y$ the projection, by $j$ the affine chart
and by $i$ the section at infinity. For
$B\in D_c^b(Y_\eta,\Lambda)$ put
\begin{equation*}
 K=j_{\eta,!}\big(\cL_{\psi(uf)}\otimes(\pi j)_\eta^*B\big).
\end{equation*}

\begin{lemma}\label{lem:triangle}
On $Y_o$ we have a distinguished triangle compatible with inertia
\begin{equation}\label{eq:triangle}
 \begin{aligned}
 k_{o,*}k_o^*R\Psi_Y B\,(-1)[-2]&\longrightarrow
          k_{o,*}R\Psi_D(k_\eta^*B)\,(-1)[-2]\\
 &\longrightarrow i_o^*R\Psi_{\PP\times Y} K
             \xrightarrow{\ +1\ } .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
On either fibre $s=o,\eta$ we have
\begin{equation}\label{eq:affine}
 R(\pi j)_{s,!}\cL_{\psi(uf_s)}
       \simeq k_{s,*}\Lambda_{D_s}(-1)[-2].
\end{equation}
The compact cohomology of $\cL_{\psi(au)}$ on the
geometric affine line vanishes for $a\ne0$. The cover
$w^p-w=au$ is itself an affine line and its translations act
trivially on compact cohomology. The nontrivial character projector
exists since $p$ is invertible in $\Lambda$. Compact base change
therefore gives zero off $D_s$. On $D_s$ the phase vanishes and
the relative integral gives the displayed twist and shift.

Apply $R\pi_{o,*}$ to the localization triangle for $R\Psi K$
with open part $j_o$ and closed part $i_o$. On the affine chart
smooth pullback gives
\begin{equation*}
 j_o^*R\Psi K=
 \cL_{\psi(uf_o)}\otimes(\pi j)_o^*R\Psi_Y B.
\end{equation*}
By properness of $\pi$, the projection formula and \eqref{eq:affine},
the pushforward of $j_{o,!}j_o^*R\Psi K$ is the first term of
\eqref{eq:triangle}. For the middle term proper comparison for
$\pi$ and $k$, with \eqref{eq:affine} on the generic fibre, gives
\begin{align*}
 R\pi_{o,*}R\Psi K
 &\simeq R\Psi_Y R\pi_{\eta,*} K\\
 &\simeq R\Psi_Y(k_{\eta,*}k_\eta^*B)(-1)[-2]\\
 &\simeq k_{o,*}R\Psi_D(k_\eta^*B)(-1)[-2].
\end{align*}
Since $\pi i$ is the identity, the last term is as asserted.
All the comparisons respect inertia.
\end{proof}

In particular, the stalk at infinity vanishes where $f_o\ne0$.
For $f=t$ or $-t$ the generic zero locus is empty and the special
zero locus is the whole base. In this case the last term of
\eqref{eq:triangle} is $R\Psi_Y B\,(-1)[-1]$.
The two restrictions in the first line of \eqref{eq:triangle}
must therefore be kept distinct.

\subsection{Proof of Proposition~\ref{prop:inertia}}

Extend the finite coefficient sheaf $\cL_{\psi(\Phi)}$ from
$V_\eta$ by zero to $X_\eta$ and call the result $K$. We suppress
the Tate twist, which is trivial on inertia. We first show that
$P_t$ acts trivially on the cohomology of every nearby stalk over
a closed point of $X_o$.

This property is preserved under subquotients and extensions.
The group $P_t$ is pro-$p$ and any continuous action on a finite
$\Lambda$-module factors through a finite $p$-group. If the
action is trivial on both ends of a short exact sequence then
$(g-1)^2=0$ in the middle for every $g\in P_t$. Thus $g^\ell$ acts
trivially there. Since the image of $g$ has order a power of $p$,
the action of $g$ is trivial. In particular we may use the long
exact sequence of an equivariant triangle.

Fix a geometric point $\xi$ over a closed point. We view each pair
$z_{i-1},z_i$ as the ends of an edge of a path. Mark each vertex
with value $\infty$ at $\xi$. The internal charts $h_i$ are
regular at every mark by \eqref{eq:sep}. Of the two endpoint
terms $-tz_0$ and $tz_{r-1}$ keep only those at marked vertices,
retaining their extensions by zero there.

We explain the changes allowed in making this reduction. The
sheaf $K$ is the tensor product of the factors from the endpoints
and the edges, extended by zero from their respective domains.
This may be checked on stalks. A summand of the phase regular
near $\xi$ gives a lisse factor there. We may remove it while
keeping the open conditions defining the extension by zero.
An open condition satisfied at $\xi$ can be dropped after shrinking
the neighbourhood. All the changes of variables below are defined
over $S$ near $\xi$, so the comparisons are equivariant for inertia.

Edges with no marked end involve only variables away from the
marks and are independent of $t$. Consider an edge $i$ with a
marked end. There are three possibilities.

\smallskip
\noindent\emph{The value of $u_i$ is finite.}
The terms $\pm u_i h_i(z_j)$ belonging to marked ends are regular.
Remove them. Keep the factor from $b_i/u_i$ on $\G$, extended by
zero also at $u_i=0$. Any remaining term depends only on $u_i$
and an unmarked vertex.

\smallskip
\noindent\emph{The value of $u_i$ is infinite and one end is a pole
of $h_i$.}
This end is unmarked. Write $f_i=w+H$ with $w$ the signed chart
coordinate having the pole and $H$ regular in the marked variable.
Then $v=1/w$ vanishes at the point and $1+Hv$ is a unit. Replace
$u_i$ by $u_i'=(1+Hv)u_i$. This is a change of projective
coordinate fixing infinity. The term $b_i/u_i$ is regular and the
remaining phase is $u_i'w$. The extensions by zero at $v=0$ and
$u_i'=\infty$ are kept. This factor now involves no marked vertex.

\smallskip
\noindent\emph{The value of $u_i$ is infinite and both ends are
finite in the chart $h_i$.}
Remove $b_i/u_i$ and use the phase $u_i f_i$ on the affine
$u_i$-line, extended by zero at infinity. Here $f_i$ is regular
over the base given by the two finite chart conditions.

\smallskip
In the last two cases the comparison is made on $u_i\ne0$ near
infinity. Filling in the point $u_i=0$ in the new affine model
does not change this neighbourhood. These operations for the
different edges are compatible, since each fixes the $z_j$ and
changes at most its own $u_i$. When applying Lemma~\ref{lem:triangle}
we may use any model on the full projective line in $u_i$ which
agrees near $\xi$, by the stalk formula for nearby cycles.

We now deal with the edges in the third case. The other factors
are independent of each of these $u_i$. Thus we may use
Lemma~\ref{lem:triangle} with the other variables as base, retaining
the two finite chart conditions there. If any $f_i(\xi)\ne0$ the
stalk vanishes. Otherwise the two ends of each such edge have the
same marked value, since $h_i$ is a projective automorphism.

At this point the two terms in the first line of \eqref{eq:triangle}
have a simple description. The first deletes the edge without
identifying its vertices. The second contracts the edge, identifying
the two vertices. On the two finite charts
$f_i$ is the difference of two affine coordinates, so its zero
scheme is the diagonal. Pullback to that diagonal
commutes with extension by zero from an open set. In both terms
the variable $u_i$ has disappeared. All remaining edges still
have independent integration variables, and contraction identifies
only a consecutive group of vertices with the same marked value.
Deletion and contraction preserve a disjoint union of paths,
so a remaining edge never has its ends identified in this process.
Each retained chart condition defines an open neighbourhood
of the point, also after restriction to a diagonal. By the
stalk formula we may discard these conditions when extending
a coordinate back to the whole projective line. We can thus
repeat the argument separately in each term of the triangle.

After these operations the only factors depending on $t$ are the
retained endpoint phases. If only one endpoint phase remains on
a given vertex, its chart gives a free projective coordinate
with special value infinity. All other factors are
independent of that vertex. Apply
Lemma~\ref{lem:triangle} in that coordinate with $f=t$ or $-t$.
This removes the factor with twist and shift $(-1)[-1]$. If both
retained endpoints are on the same vertex, their phases cancel on the
common affine chart, with the extension by zero at infinity
still in force.

For example, let $r=2$ and
$z_0=z_1=u_1=\infty$ at $\xi$. Up to a lisse factor, the phase is
\begin{equation*}
 -t z_0+u_1\big(h_1(z_0)-h_1(z_1)\big)+t z_1.
\end{equation*}
Deleting the edge leaves two independent endpoint integrals.
Contracting it makes their phases cancel, with a zero stalk at the
common pole. Thus it is the first term of \eqref{eq:triangle}
that contributes in this example.

All remaining factors in the general argument are defined over
$\ov E$ independently of $t$. Their nearby stalks are the ordinary
special stalks with trivial inertia, by universal local acyclicity
over a field, as in Illusie~\cite[Example~1.7(a)]{IllTS}.
This applies also to the remaining extensions by zero. Using
\eqref{eq:triangle} in reverse order, with the extension property at each step,
proves the assertion for $\xi$.

\smallskip
\noindent\emph{Passage to the compact integral.}
For $g\in P_t$ the image of $g-1$ on each constructible sheaf
$R^j\Psi_X K$ has zero stalk at all closed points, and hence
vanishes. Every nonempty constructible subset of $X_o$
contains a closed point. Since $X$ is proper, we have the
equivariant spectral sequence
\begin{equation*}
 H^i(X_o,R^j\Psi_X K)\ \Longrightarrow\
 H_c^{i+j}(V_{\bar\eta},\cV_1),
\end{equation*}
where $\cV_1$ denotes the finite coefficient sheaf on $V$.
The action on the left is trivial. The finite filtration on the
right gives trivial wild action there as well.

For the sheaves $\cV_n$ defined by the original character
over $\cO/\ell^n$ we have exact sequences
\begin{equation*}
 0\longrightarrow\cV_1\xrightarrow{\ell^n}\cV_{n+1}
                 \longrightarrow\cV_n\longrightarrow0.
\end{equation*}
The compact cohomology groups over these finite rings are finite.
The long exact sequence expresses each group at level $n+1$ as
an extension of subquotients of groups at levels $1$ and $n$.
The preceding argument now applies with $g^{\ell^{n+1}}$ in place
of $g^\ell$. By induction $P_t$ acts trivially at every level.
The inverse systems satisfy the Mittag--Leffler condition by
finiteness. Taking the inverse limit of compact cohomology,
inverting $\ell$ and extending scalars gives the assertion with
$\Qell$-coefficients. Here we use restriction of scalars and the
definition in the Stacks Project~\cite[Tag 03UT]{StacksCoh}.
Compact base change in \eqref{eq:family} proves Proposition~\ref{prop:inertia}.
\hfill$\square$

\section{Proof of Proposition~\ref{prop:trace}}\label{sec:close}

It remains to use Lemma~\ref{lem:point} and
Proposition~\ref{prop:inertia} to estimate \eqref{eq:open}.
The bound of Lemma~\ref{lem:point} is for a fixed $t$.
We first use it to restrict the weights which can contribute
to the trace as $t$ varies. We shall then bound the total
multiplicity of the eigenvalues in the complete sum.

We shall use twice the following observation. If $\alpha$ ranges
over finitely many distinct nonzero complex numbers and
\begin{equation}\label{eq:powers}
 \left|\sum_\alpha m_\alpha\alpha^n\right|\le C B^n\qquad(n\ge1),
\end{equation}
then $m_\alpha=0$ for $|\alpha|>B$. The generating function
$\sum_\alpha m_\alpha\alpha z/(1-\alpha z)$ is holomorphic for
$|z|<1/B$, and the possible poles are distinct.

\subsection{Varying the extension degree}

Put $E_n=\F_{Q^n}$, $\psi_n=\psi\circ\Tr_{E_n/E}$, and use a
subscript $n$ for the sums over $E_n$. We first keep $E$ and all
the frequencies fixed. Choose a dense open $V_0\subset\G_E$ where
the ordinary cohomology sheaves of $\cG$ in \eqref{eq:family} are
lisse. They are mixed with integral weights by compact direct image.
Write $G_{i,w}$ for the piece of weight $w$ in the weight filtration
of $\cH^i(\cG)|_{V_0}$, using Deligne~\cite[3.3.1 and 3.4.9]{Del}.

Take a closed point of $V_0$ of degree $d$ and choose a point
$v\in V_0(E_d)$ above it. Group the eigenvalues of its Frobenius
on all these pieces with multiplicities signed by $(-1)^i$. By
compact base change and Lemma~\ref{lem:point} their power sums satisfy
\begin{equation*}
 \sum_\alpha m_\alpha\alpha^n=g_{dn}(v)\ll_{E,\mathbf a,\mathbf b,v} Q^{-dn/2}
 \qquad(n\ge1).
\end{equation*}
The eigenvalues on $G_{i,w}$ have absolute value $Q^{dw/2}$.
By \eqref{eq:powers} the net multiplicity of every eigenvalue of
weight greater than $-1$ is zero. Thus, for every $v\in V_0(E_n)$,
\begin{equation}\label{eq:virtual}
 g_n(v)=\sum_{i,\,w\le-1}(-1)^i t_{G_{i,w},n}(v).
\end{equation}
A point over a closed point of degree $d\mid n$ uses the
$(n/d)$-th power of its Frobenius. The identity concerns the signed
traces, and individual sheaves of higher weight may occur.

On $V_0$ the right hand side of \eqref{eq:virtual} is now bounded by
a fixed sum of ranks times $Q^{-n/2}$. For the finitely many omitted
geometric points of $\G$ we use Lemma~\ref{lem:point} over their
respective fields of definition. Summation in \eqref{eq:open} gives
\begin{equation}\label{eq:sqrtpowers}
 |T^\flat_n|\ll_{E,\mathbf a,\mathbf b}Q^{n/2}\qquad(n\ge1).
\end{equation}

Suppose next that the partial sums have a value which occurs
just once. Rotate the product in \eqref{eq:flat} to ensure
\eqref{eq:sep}, and form $\cG$ in this order.
For $w\le-1$ let $B_{i,w}=G_{i,w}\otimes\cL_{\psi(b_r/t)}$ on $V_0$.
By Proposition~\ref{prop:inertia}, $P_t$ acts trivially on the
generic representations of all the $G_{i,w}$. Since $b_r\ne0$,
it acts on $B_{i,w}$ by a nontrivial scalar character of break one.
In particular the geometric coinvariants vanish, and duality gives
$H_c^2(V_{0,\ov E},B_{i,w})=0$. Also $H_c^0=0$ since the curve
is connected and nonproper. The weights in $H_c^1$ are at most
$w+1\le0$ by Deligne~\cite[3.3.4]{Del}. The dimensions of these
spaces are fixed as $n$ varies. Applying the trace formula to
\eqref{eq:virtual} and using Lemma~\ref{lem:point} at the finitely
many omitted geometric points of $\G$, we obtain
\begin{equation}\label{eq:allpowers}
 T^\flat_n=\sum_{t\in E_n^\times}\psi_n(b_r/t)g_n(t)
                \ll_{E,\mathbf a,\mathbf b}1\qquad(n\ge1).
\end{equation}

\subsection{Uniformity in the field and the frequencies}

We bound the sum of the Betti numbers in terms of $r$ by
representing the trace as a single cubic sum. We return to
the product in \eqref{eq:flat}. Each $R_{a_i}C_{b_i}$ has
zero column at infinity. Thus every index in the cyclic trace is
finite. Use indices $z_1,\ldots,z_r$ with $z_{r+1}=z_1$ and form
the cubic polynomial in $6r$ variables
\begin{equation*}
 P=\sum_{i=1}^r\big\{b_i v_i+u_i(w_i-z_{i+1})
        +\lambda_i((1-a_i z_i)w_i-z_i)+\mu_i(u_iv_i-1)\big\}.
\end{equation*}
Summation in $\lambda_i,\mu_i$ imposes $w_i=z_i/(1-a_i z_i)$ and
$v_i=1/u_i$. There are no solutions when $1-a_i z_i=0$ or $u_i=0$.
These are precisely the exclusions in the kernel, so
\begin{equation*}
 T^\flat_n=Q^{-3rn}\sum_{\mathbf x\in E_n^{6r}}\psi_n(P(\mathbf x)).
\end{equation*}
The two equations per index account for $Q^{-2rn}$ and the kernels
for $Q^{-rn}$.

By the trace formula this is a signed sum of $n$-th powers of the
Frobenius eigenvalues on
$H_c^i(\mathbb A^{6r}_{\ov E},\cL_{\psi(P)})(3r)$.
Katz~\cite[Theorem~10]{KatzBetti} bounds the sum of the dimensions
by $3\cdot4^{6r}$, since the degree is at most three. This estimate
requires no smoothness assumption on $P$. Applying \eqref{eq:powers}
to \eqref{eq:allpowers}, with $B=1$ and to \eqref{eq:sqrtpowers}
with $B=\sqrt Q$ bounds the absolute values of all eigenvalues
of nonzero net multiplicity by the corresponding $B$. At $n=1$
we obtain $|T^\flat|\le3\cdot4^{6r}B$ independently of the
frequencies and field. In view of \eqref{eq:flat} this proves
Proposition~\ref{prop:trace}.\hfill$\square$

\section{Stationary points at prime powers}\label{sec:square}

For sums of products of Kloosterman sums modulo $p^2$ at fixed
fractional linear transformations of one variable see Fouvry and
Ganguly~\cite{FG}. Mili\'cevi\'c, Robinson and Shupe~\cite{MRS}
treat additive shifts at high prime powers. In \eqref{eq:word}
the arguments run through a cycle of ratios. For the use of
stationary phase on a trace with four frequencies see
Pouly~\cite[Lemma~9.1 and \S14]{Pouly}.

For an odd prime the formula of Sali\'e~\cite{Sa} expresses
the Kloosterman sum modulo $p^e$, $e\ge2$, in terms of square roots.
See also Mili\'cevi\'c and Zhang~\cite[Lemma~2]{MZ} and
Mili\'cevi\'c, Robinson and Shupe~\cite[Lemma~2.2]{MRS}.
We first work with the defining sum. This gives the same
stationary equations at every prime, including $2$. We use
square roots only in counting solutions over a field.

\subsection{Two coordinates for the stationary equations}

Let $Q=p^e$, $e\ge2$ and $p\nmid c$. By \eqref{eq:factor}, in
a unit column $n$ the kernel is
$Q^{-1}\sum_{u\in\cU_Q} e_Q(mu+c/(nu))$. In the $i$th pair
of \eqref{eq:word} use $u_i$ and $x_{i+1}$ for the two summation
variables in $K$ and $K^*$. Indices are cyclic. Summing in the
row index gives $u_i=x_i-\lambda_i$, whence
\begin{align}
 T_Q(\boldsymbol\lambda,\boldsymbol\mu)
 &=Q^{-k}\sum_{\mathbf x,\mathbf n} e_Q(f(\mathbf x,\mathbf n)),\notag\\
 f(\mathbf x,\mathbf n)
 &=\sum_{i=1}^k\left(\mu_i n_i+\frac{c}{n_i}
            \left(\frac1{x_i-\lambda_i}-\frac1{x_{i+1}}\right)\right).
 \label{eq:phase}
\end{align}
Here $x_i,x_i-\lambda_i,n_i$ are all units.

Put $a_i=-\lambda_i$, $b_i=-c\mu_i$ and consider the map
\begin{equation}\label{eq:map}
 (x,y)\longmapsto (X/t,yt^2),\qquad
 X=x+a,\qquad t=1+\frac{b}{X^3y^2}.
\end{equation}
At each step $x,y,X,t$ must be units. Write $\Psi$ for the
composition with $(a_i,b_i)$ in order and $J(z)$ for its
derivative at $z=(x,y)$. The map with $b=0$ is a translation
and those with $a=0$ form an additive group wherever the
compositions are defined. Both have Jacobian determinant one.

The stationary points of \eqref{eq:phase} modulo $p^l$ are
in bijection with the fixed points $z$ of $\Psi$ modulo $p^l$
on this domain. In fact, the derivatives in $x_i,n_i$ give
\begin{equation*}
 y_i=\frac c{n_{i-1}x_i^2}=\frac c{n_i(x_i+a_i)^2},
 \qquad
 \frac1{x_{i+1}}=\frac1{x_i+a_i}-\frac{\mu_i n_i^2}{c}.
\end{equation*}
The first equality determines $n_i$ and the second then gives
\eqref{eq:map} for $(x_i,y_i)\mapsto(x_{i+1},y_{i+1})$.
These calculations also hold over the dual numbers
$\F_p[\epsilon]/(\epsilon^2)$. Consequently the nullity of
the Hessian of $f$ at a stationary point modulo $p$ is
$\dim\ker(J(z)-1)$, at most two.

We give the stationary phase argument of
D\k{a}browski and Fisher~\cite[Theorem~1.8(a)]{DabF} in our
setting, keeping track of the lifts for odd exponents.
Let $N_l$ count these fixed
points modulo $p^l$. For $m\ge1$,
\begin{equation}\label{eq:lifts}
 |T_{p^{2m}}|\le N_m,\qquad
 |T_{p^{2m+1}}|\le (N_m N_{m+1})^{1/2}.
\end{equation}
The same bounds hold for the part of the trace in any given
set of initial classes $z\bmod p^l$, $1\le l\le m$, with both
counts restricted to these classes. Here the initial pair in
the trace is $(x_1,c/(n_k x_1^2))$.

To prove \eqref{eq:lifts}, sum over the last $m$ digits of each
of the $2k$ variables. Orthogonality requires stationarity
modulo $p^m$. For $e=2m$ this proves the assertion. For $e=2m+1$
fix a representative $P$ of a stationary point modulo $p^m$.
The digit at position $m$ contributes, up to a phase,
\begin{equation*}
 p^{-k}\sum_{v\in\F_p^{2k}}
     e_p\big(p^{-m}\nabla f(P)\cdot v+Q_P(v)\big),
\end{equation*}
where $Q_P$ is the quadratic term in the Taylor expansion of
$f$ at $P$. Its polar form is the Hessian. Squaring and summing
over differences gives an absolute bound $p^{h/2}$ where $h$
is the nullity. The quadratic form vanishes on this kernel for
odd $p$. For $p=2$ all units reduce to one. Writing $v=(u,w)$
for the increments in $(\mathbf x,\mathbf n)$, expansion of
\eqref{eq:phase} gives $Q_P(v)=\sum_i w_i(u_i+u_{i+1})$
since the pure squares cancel. The kernel of its polar form
consists of constant sequences $u_i$ and $w_i$, so again
$Q_P$ vanishes there. Translation by elements of the kernel
therefore gives zero unless the linear term vanishes there too.
This is exactly the condition for a lift to a stationary point
modulo $p^{m+1}$, and there are then $p^h$ lifts. Cauchy's
inequality gives \eqref{eq:lifts}.

\subsection{Fixed points over the residue field}

Suppose $p>3$. Over $\ov{\F}_p$ write $y=u^2$, $v=ux$.
Then \eqref{eq:map} acts by $v\mapsto v+au$ followed by
$u\mapsto u+b/v^3$. A return to $(x,y)$ means a return to
$(u,v)$ up to simultaneous change of sign. Relabelling $u_i,v_i$
as $x_i,y_i$ in this subsection, the equations take the form
\begin{equation}\label{eq:stationary}
 y_i=y_{i-1}+a_i x_i,\qquad x_{i+1}=x_i+b_i/y_i^3,\qquad
 x_{k+1}=\epsilon x_1,\quad y_k=\epsilon y_0,\quad \epsilon=\pm1 .
\end{equation}
Extend the coordinates by $x_{i+k}=\epsilon x_i$,
$y_{i+k}=\epsilon y_i$ and the frequencies by periodicity.
This permits any cyclic rotation. If $a_i=0$ modulo $p$ then
$y_i=y_{i-1}$, so we can add the neighbouring $b$'s. If $b_i=0$
then $x_{i+1}=x_i$ and we add the neighbouring $a$'s.
The omitted coordinates are determined by the others and the
intermediate unit conditions can be dropped for an upper bound.
The count of independent equations for these removals is just
as in the prime case. If only one pair remains then its first
entry is zero. The closing equations force $\epsilon=1$ and
the second entry zero, since $y_0\ne0$. This gives $k+1-s$
equations as before, enough for the bound $p^2$.

\subsection{Counting the solutions}

Suppose that $r\ge2$ pairs remain, and use \eqref{eq:stationary}
with $r$ in place of $k$. Now all the $a_i,b_i$ are nonzero,
the sum of the $a_i$ is zero and we put $\sigma_i=\sum_{j\le i}a_j$.
The map $(x_1,y_0)\mapsto(x_{r+1},y_r)$ is rational of degree
bounded in terms of $r$. Its denominators before cancellation
are nonzero at all the points under consideration. Unless this
map is identically $\epsilon$ times the identity, a nonzero
polynomial in the two starting coordinates of bounded degree
vanishes. To count the points coming from $\F_p$, fix a square
root $\theta$ of a nonsquare in $\F_p^\times$. The initial pair
$(u,v)$ before relabelling lies in $\F_p^2$ or $\theta\F_p^2$,
since $u^2$ and $v/u$ belong to $\F_p$. This remains true under
cyclic rotation by \eqref{eq:stationary}, since $\theta^4\in\F_p$.
On either grid a nonzero polynomial of bounded degree has
$O_r(p)$ zeros by counting one coordinate at a time.

For the exceptional identity, substitute $x_1=uz$, $y_0=z$ in
the field $\F_p(u)((1/z))$. Successive substitution gives
\begin{align*}
 y_i&=(1+\sigma_i u)z+O(z^{-3}),\\
 x_{r+1}&=uz+z^{-3}\sum_{i=1}^r b_i(1+\sigma_i u)^{-3}
                   +O(z^{-7}).
\end{align*}
We must have $\epsilon=1$. Comparing the poles of the coefficient
of $z^{-3}$ and then its constant term gives the necessary conditions
\begin{equation}\label{eq:classes}
 \sum_{\sigma_i=v}b_i=0\qquad\text{for each value }v.
\end{equation}

We next show that there are only $O_r(1)$ solutions if a partial
sum occurs just once. Rotate to obtain \eqref{eq:sep}. We give
the argument also when the totals are unrestricted, for later
use. In that case we assume that, after rotation,
\begin{equation}\label{eq:twoends}
 \sigma_i\ne0,\qquad \sigma_i\ne\sigma_r\qquad (1\le i<r).
\end{equation}
This is precisely \eqref{eq:sep} when $\sigma_r=0$.
If an irreducible curve of solutions existed over
$\ov{\F}_p$, we could work in its function field. At least one
of $x_1,y_0$ would be nonconstant. We first find a place where
$x_1$ has a pole and $y_0$ is regular.

If $y_0$ is constant, take any pole of $x_1$. Otherwise choose
any zero of $y_0$ on the smooth projective model of the curve.
Since $y_r=\epsilon y_0$, the difference $x_{r+1}-x_r=b_r/y_r^3$
has a pole. If $x_r$ has a pole, run the equations backwards.
Starting with $y_{r-1}=y_r-a_r x_r$, one obtains for $i<r$
\begin{equation*}
 y_i\sim-\left(\sum_{j=i+1}^r a_j\right)x_r=(\sigma_i-\sigma_r)x_r,
 \qquad x_i\sim x_r ,
\end{equation*}
where $\sim$ denotes equality of leading terms at this place.
At each step $\sigma_i-\sigma_r\ne0$, so $b_i/y_i^3$ is regular.
If $x_r$ has no pole, $x_{r+1}=\epsilon x_1$ has one directly.
In either case $x_1$ has a pole.

Let its order be $m>0$ and let $\pi$ be a uniformizer. Going
forwards gives
\begin{equation*}
 y_i=y_0+\sigma_i x_1+O(\pi^{3m}),\qquad
 x_i=x_1+O(\pi^{3m})\qquad(1\le i\le r),
\end{equation*}
since each $y_i$ with $i<r$ has a pole of order $m$.
If $\sigma_r\ne0$, then $y_r$ has a pole, contradicting
$y_r=\epsilon y_0$. When $\sigma_r=0$ the two closing equations imply
\begin{equation*}
 (\epsilon-1)y_0=O(\pi^{3m}),\qquad
 (\epsilon-1)x_1=b_r/(\epsilon y_0)^3+O(\pi^{3m}).
\end{equation*}
For $\epsilon=1$ the second equality contradicts the regularity
of $y_0$ and $b_r\ne0$. For $\epsilon=-1$ the first gives
$\operatorname{ord}(y_0)\ge3m$ and the second gives
$m=3\operatorname{ord}(y_0)$, again impossible.
Hence the two closing equations have no curve of solutions on
the allowed open set. Clearing denominators and discarding
common components outside this open set, B\'ezout's theorem in
the two starting coordinates gives the asserted bound.

To finish the proof of Lemma~\ref{lem:rank}, let $m$ now denote
the number of distinct partial sums. When none occurs just once,
the equations already counted in the prime case have rank
$k-m\ge k/2$, enough for the bound $O_k(p)$. In the exceptional
identity case \eqref{eq:classes} gives $m$ more independent
equations if $s=1$ and $m-1$ if $s=2$, since only in the
second case is the sum of the $b_i$ prescribed. The rank is
then $k+1-s$, enough for $p^2$. All equations
are modulo $p$. The two signs cost only a bounded factor.\hfill$\square$

Here is the consequence for unrestricted parameters. We count
positions of the partial sums cyclically, with
$\sigma_{i+r}=\sigma_i+\sigma_r$.

\begin{lemma}\label{lem:freefield}
For $k\ge2$ and $p>3$ we have $N_1\ll_k1$ outside $O_k(1)$
linear subspaces of the $2k$ parameters, each of codimension
at least $k/2$.
\end{lemma}

\begin{proof}
Make the same removals, now with no totals imposed. They give
$k-r$ independent equations with $r$ pairs left, which suffices
for $r=1$. If $r\ge2$ and \eqref{eq:twoends} fails in every
rotation, draw a graph on the positions $0,\ldots,r-1$.
For every $i$ there is $i<j<i+r$ with
$\sigma_j=\sigma_i$ or $\sigma_j=\sigma_{i+r}$. Join $i$ to
$j\bmod r$. Put $\sigma_0=0$. The $r$ quantities
$\sigma_1,\ldots,\sigma_r$ are independent. Even with $\sigma_r$
fixed, each edge in a spanning forest gives an independent
equation on the others. No vertex is isolated, so there are
at least $r/2$ such equations. In every other case we have the
bound just proved under \eqref{eq:twoends}.
\end{proof}

\section{Averages of fixed points}\label{sec:powers}

We start the proof of Proposition~\ref{prop:powers}.
We shall first estimate the mean of the number of fixed points
modulo a product of primes and sufficiently high prime powers.
The intervening prime powers will then be treated one digit at a
time. In adding a digit the action on the lifts of a point is
affine with linear part given by the derivative. To use this
action we shall have to keep a saving for fixed points at which
the derivative has a repeated eigenvalue.

\subsection{The estimates to be proved}

Keep the ambient integer $q$ and the exponent $\alpha$ of
Proposition~\ref{prop:powers}. Fix a sufficiently large
$E=E(\alpha)$. Among the primes $p^e\parallel q$, choose
arbitrary subsets
\begin{equation*}
 \mathcal H\ \text{of those with }e\ge E,\qquad
 \mathcal S\ \text{of those with }3\le e<E,\ p>5.
\end{equation*}
The omitted bounded powers of $2,3,5$ cost at most a constant.
For $p\in\mathcal H$ take $r_p=\lfloor e/2\rfloor$ or
$\lceil e/2\rceil$. For $p\in\mathcal S$ let $1\le r_p\le e-1$.
Put
\begin{equation*}
 R=\prod_{p\in\mathcal H\cup\mathcal S}p^{r_p},\qquad
 X=\cU_R^2,\qquad N=|X|.
\end{equation*}
In particular $R\prod_{p\in\mathcal S}p\mid q$ and $N=R^2 q^{o(1)}$.
If $R=1$ we take a single point.

A step of our path on $X$ is either of the maps in \eqref{eq:map}
with $b=0$ or $a=0$, respectively denoted by $A_a$ and $B_b$.
We require the unit conditions in \eqref{eq:map}. The steps
are partial bijections, with inverses given by negating the
parameters. For each step choose one independent uniform
integer in an interval. At each prime its parameter is this
integer times a fixed $p$-adic unit which may depend on the step.
Write $\Psi$ for the resulting path of $k$ alternating pairs
and $J_p(z)$ for its derivative modulo $p$ at the component of
$z\in X$. We include the requirement that the whole path be
defined in any statement about $\Psi(z)$.

For a divisor $D$ of $\prod_{p\in\mathcal S}p$ let
\begin{equation*}
 Z_D=\sum_{\substack{z\in X\\ \Psi(z)=z}}
         \prod_{p\mid D}\one_{(\Tr J_p(z))^2=4}.
\end{equation*}
Thus $Z_1$ counts all fixed points. Both the closure and the
conditions on the derivatives are preserved by cyclic rotation,
the derivatives changing by conjugation. The following estimate
is the main step of the proof.

\begin{proposition}\label{prop:returns}
Let $\sigma=\alpha/(100E^2)$ and $\alpha_j=\alpha/2+10jE\sigma$
for $1\le j\le E$. If $r_p\le j$ on $\mathcal S$ and all intervals
have lengths at least $q^{\alpha_j}$, then
\begin{equation}\label{eq:return}
 \E Z_D\le q^{o(1)}D^{-c_j}
\end{equation}
for some $c_j>0$ depending only on $\alpha,j$ and for every
sufficiently large fixed $k$ depending on $\alpha,j$.
The bound is uniform in the primes, intervals and multipliers.
\end{proposition}

All the exponents $\alpha_j$ are smaller than $\alpha$. The
increase with $j$ allows us to shorten the intervals slightly
in applying the preceding case. We shall prove the case $j=1$
in Section~\ref{sec:deep}. To prepare for it we study variations
of the map \eqref{eq:map}.

\subsection{Variations of a composition}

In \eqref{eq:map} the two separate maps with parameters $a$ and
$b$ are flows with vector fields
\begin{equation*}
 (1,0),\qquad (-x^{-2}y^{-2},2x^{-3}y^{-1}).
\end{equation*}
They have Hamiltonians $y$ and $x^{-2}y^{-1}$, where the field
of $H$ is $(H_y,-H_x)$. For a composition $g$ and a variation
$\dot g$ in its parameters, the field $\dot g\circ g^{-1}$ has
divergence zero, by differentiating $\det g'=1$. We take its
Taylor polynomial of degree at most $d-1$ at the image of a
given starting point. This polynomial, also called its jet of
order $d-1$, has divergence zero. We work first over $\mathbb Q$.

\begin{lemma}\label{lem:jets}
For every $d\ge2$ there is a block of $b_d$ consecutive pairs
with the following property. At the starting point $(1,1)$
and for generic parameters, the map from parameter variations
to the jet of $\dot g\circ g^{-1}$
has image all vector polynomials of degree at most $d-1$
and divergence zero.
\end{lemma}

\begin{proof}
We construct a block which is the identity at one choice of
parameters and has the asserted variation there. Let $V$ be
either of the two fields, $g_V(t)$ its flow, and let $h$ be
a word in the two flows defined together with all necessary
inverses near the points under consideration. The word
\begin{equation*}
 h g_V(t)h^{-1}
\end{equation*}
at $t=0$ has variation $h_*V$, where $h_*V$ is the image
field by $h$. Take the span of the jets at $(1,1)$ of all these
fields for rational parameters
near zero. It contains the jets of the iterated brackets of
the two fields of length at least two. In fact take $h$ to be
a product of flows with independent parameters and differentiate
once in each parameter at zero. Differentiating the image field
gives the bracket up to sign. The differentiated jets are in
the span since every linear functional annihilating the span
vanishes on the rational functions of the parameters and hence
on their derivatives.

For Hamiltonians the bracket is given up to sign by the Poisson
bracket. Bracketing with $y$ gives all $x^{-a}y^{-1}$ for
$a\ge3$. The bracket of $x^{-a}y^{-b}$ with $x^{-2}y^{-1}$
is, up to sign,
\begin{equation*}
 (a-2b)x^{-a-3}y^{-b-2}.
\end{equation*}
We therefore have the fields of $x^{-a}y^{-b}$ for each positive
odd $b$ and all sufficiently large $a$ depending on $b$.
The Taylor polynomials of these functions through degree $d$
span all scalar polynomials of that degree or less. Take $d+1$ distinct odd exponents $b$ and $d+1$ consecutive
sufficiently large exponents $a$. In each variable the coefficients
of orders $0$ to $d$ are binomial polynomials in the exponent
of successive degrees, giving an invertible evaluation matrix.
Their products give the assertion. Every polynomial field of
divergence zero has a polynomial Hamiltonian of degree at most
one higher, by integration of its two components. This proves
the spanning assertion for fields. Concatenate finitely many
of the identity words giving a spanning set, inserting zero
parameters to alternate the two maps. A nonzero minor at this
choice remains nonzero generically.
\end{proof}

We give a quantitative consequence. For a block as in
Lemma~\ref{lem:jets}, consider the variations in its parameters.
As coordinates of a jet use all coefficients of its first component
and the coefficients of the pure powers of the first variable,
including the constant, of the second component. Over a field
of characteristic zero the divergence equation determines the
other coefficients. Fix a square minor of full row size which
is nonzero in Lemma~\ref{lem:jets}. Its entries are rational
functions with integral numerators and denominators which are
units on the allowed domain. This follows by expanding the two
flows and their inverses in power series at the successive points.

Rescaling $(x,y)$ by units $(u,v)$ in \eqref{eq:map} amounts
to rescaling $(a,b)$ by $(u,u^3v^2)$. A diagonal change of
coordinates multiplies each selected row by a unit, and the
variations of the parameters are also rescaled by units.

Take a prime $p$ and an initial pair of $p$-adic units. If the
parameters are independent and uniform modulo $p^l$, the
probability that the block is defined and the minor vanishes
modulo $p^l$ is
\begin{equation}\label{eq:jetbad}
 \ll_d p^{-\delta_d l}\qquad(l\ge1)
\end{equation}
for some $\delta_d>0$. In fact rescaling the starting point to
$(1,1)$ multiplies the coordinates
and the variations by units. We can thus clear the denominators
of the same nonzero minor and apply the polynomial
estimate below. If the minor does not
vanish modulo $p^l$, we can prescribe any divergence free jet
with integral coefficients multiplied by $p^l$ using integral
$p$-adic variations. Solve with the adjugate
of the minor over $\mathbb Q_p$. The selected coordinates agree
exactly there, so the remaining ones agree as well, also at
primes at which their recovery requires division by $p$.

For completeness, the proportion on which a fixed nonzero integral
polynomial
vanishes modulo $p^l$ is $O(p^{-\delta l})$. A fixed content
costs only a constant, so take a polynomial with a unit coefficient.
In one variable of degree at most $D\ge1$, its zeros lie in
at most $D$ classes modulo $p^{\lceil l/D\rceil}$. Otherwise
interpolation at $D+1$ points in distinct classes would give
all coefficients divisible by $p$, since each denominator
has valuation at most $D(\lceil l/D\rceil-1)<l$.
In several variables take a coefficient in the last variable
which is a polynomial with a unit coefficient. Use induction
when its valuation is at least $\lceil l/2\rceil$, and otherwise
divide out the common power of $p$ and use the one variable
bound at precision at least $l/2$. This proves \eqref{eq:jetbad}.

\subsection{Prescribing a point and the derivative}

We shall need the following estimate for complete sets of
parameters. The uniform measure on $\mathrm{SL}_2(\Z/p^t\Z)$
gives mass of order $p^{-3t}$ to each element.

\begin{lemma}\label{lem:transport}
For every sufficiently large fixed $k$, take $k$ independent
pairs uniform modulo $p^t$, $t\ge1$. For prescribed initial and
final points with unit coordinates and any prescribed derivative
modulo $p^t$, the probability that $\Psi$ gives these data is
$\ll_k p^{-5t}$. In particular the expected number of fixed
points with
\begin{equation*}
 \det(J-1)=0\bmod p^v\qquad (0\le v\le t)
\end{equation*}
is $\ll_k p^{-v}$. The same holds with $J+1$.
\end{lemma}

\begin{proof}
At a fixed point of departure consider the six entries of
$(g,g')$ for a block of $b_2$ pairs. Their derivative in the
parameters has generic rank five by Lemma~\ref{lem:jets} with
$d=2$, since composition with $g^{-1}$ is invertible on the
variations. Let $s$ be the minimum valuation of its minors of
order five, truncated at $t$. We have, for an absolute $\delta>0$,
\begin{equation}\label{eq:tail}
 \mathbb P(\text{the block is defined and }s\ge l)
       \ll p^{-\delta l}\qquad(1\le l\le t).
\end{equation}
This follows by the argument for \eqref{eq:jetbad}, rescaling
to $(1,1)$ and using any one nonzero minor over $\mathbb Q$.
The same estimate holds for inverse blocks starting at a
prescribed terminal point. In fact differentiation of $g^{-1}g=1$
gives
\begin{equation*}
 \dot{(g^{-1})}=- (g^{-1})'(\dot g\circ g^{-1}).
\end{equation*}
Write $J=g'(z)$. In the constant and linear terms at $z$ and
$g(z)$ the transformation of the variations is block triangular
with diagonal maps
\begin{equation*}
 u\longmapsto-J^{-1}u,\qquad V\longmapsto-J^{-1}VJ^{-1}.
\end{equation*}
The other block uses second derivatives of $g^{-1}$ and is
integral on the domain. Thus the transformation is invertible
over $\Z_p$, so the ideals of minors for the two directions agree.
The identity words of Lemma~\ref{lem:jets} give a nonzero minor
also for the inverse at $(1,1)$.

For given output and $0\le l\le t$,
\begin{equation}\label{eq:minor}
 \mathbb P\big((g,g')=\text{given output},\ s=l\big)
       \ll p^{-5t+15l}.
\end{equation}
The case $l=t$ is trivial. Otherwise select a minor attaining
the minimum and fix the unused parameters. For $l=0$ there are
$O(1)$ solutions modulo $p$ by B\'ezout's theorem, as they are
isolated simple solutions of five polynomial equations of bounded
degree after clearing denominators. Each has at most one lift
by solving an invertible linear system at each digit.
For $l\ge1$ separate the five parameters into classes modulo
$p^{l+1}$. Two solutions in a class coincide modulo $p^{t-l}$.
If the minimum valuation of their differences is $u>l$, Taylor
expansion followed by multiplication by the adjugate gives
$u+l\ge\min(t,2u)$. There are thus at most
$p^{5(l+1)+5l}\le p^{15l}$ solutions.

Use a large fixed number $b$ of disjoint blocks. Pick one
of least $s$. From the prescribed endpoints determine the paths
up to this block from both sides. If the least valuation is $l$,
each other block costs $O(p^{-\delta l})$ by \eqref{eq:tail},
conditioning in the order just given. Once the parameters
outside the chosen block are fixed, its value and derivative are
prescribed by the chain rule. Thus \eqref{eq:minor} gives an
upper bound
\begin{equation*}
 \ll_k p^{-5t}\sum_{l=0}^t p^{(15-\delta(b-1))l}\ll_k p^{-5t}
\end{equation*}
on taking $\delta(b-1)\ge16$.

Finally the number of $J\in\mathrm{SL}_2(\Z/p^t\Z)$ with
$\det(J-1)=0\bmod p^v$ is $O(p^{3t-v})$. For $v\ge1$ it suffices
to count modulo $p^v$, since each further digit gives $p^3$
choices. The trace must be two. For
\begin{equation*}
 J=\begin{pmatrix}1+x&y\\ z&1-x\end{pmatrix}
\end{equation*}
we need $yz=-x^2$. If the valuation of $y$ truncated at $v$
is $l$, there are at most $p^{v-l}$ choices of $y$,
$p^{v-\lceil l/2\rceil}$ of $x$ and $p^l$ of $z$. The sum is
$O(p^{2v})$. Sum the probability bound over these derivatives
and at most $p^{2t}$ starting points. Replacing $J$ by $-J$
proves the last assertion.
\end{proof}

\subsection{A condition over a prime field}

The following consequence over a field will also be used for
short intervals.

\begin{lemma}\label{lem:fieldrelation}
For all sufficiently large fixed $k$ and all sufficiently large
primes $p$, each of the following events implies the vanishing
of a nonzero polynomial of bounded degree in the $2k$ parameters
modulo $p$. The bounds may depend on $k$.
\begin{enumerate}
\item There is a fixed point with $(\Tr J)^2=4$.
\item At a prescribed initial point $(x,y)$ of unit coordinates
the path is defined and the derivative, expressed in the coordinates
$(\mathrm dx/x,\mathrm dy/y)$ at source and target, sends one prescribed
line to another. These lines may be defined over $\F_{p^2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the second case clear denominators in the equality of lines.
For each initial point the value of the map and the three
coordinates of its derivative in $\mathrm{SL}_2$ vary independently
where a minor in the proof of \eqref{eq:tail} is nonzero.
This open set is nonempty for large $p$ by rescaling, setting
any remaining parameters to zero. Thus the rational map to the
point and the derivative is dominant. At fixed target the two
changes to logarithmic coordinates are invertible, so the condition
on lines is proper. If needed take a nonzero component of the
polynomial over $\F_p$.

For the first assertion work over $\ov{\F}_p$ and include the
two starting coordinates. If some block has rank five, the
full map to the endpoint and derivative has rank five in the
parameters, by the chain rule. Adjoining the initial point to
the output gives a smooth map of rank seven there. The diagonal
in the two point coordinates has codimension two, and the trace
condition cuts out a proper closed subset of $\mathrm{SL}_2$.
The inverse image of their product thus has codimension at
least three. If three disjoint
blocks all have smaller rank, there is again codimension at
least three. In each successive block a nonzero minor must
vanish and is not identically zero for any allowed starting
point. Project away the two starting coordinates. The image
has positive codimension in the parameters, as required.

For the bound on degrees, the conditions used here are given
by boundedly many polynomial equations and inequations of bounded
degree. The same holds for the projection as a constructible
set. To eliminate one variable branch on degrees in the Euclidean
algorithm for the nonzero equations in this variable. A common
root avoiding the product of the inequations exists over the
algebraic closure if the common divisor does not divide a
sufficiently high fixed power of that product. If there is no
nonzero equation, one only has to check that the product is
nonzero as a polynomial. This gives the asserted bounds after
two eliminations. In a union of such sets of positive codimension
take one nonzero equation from each nonempty piece and multiply.
\end{proof}

For use with \eqref{eq:pivot}, the zeros of one nonzero polynomial
lie in a bounded union of sets with one pivot each. Use the first
variable on which it depends when its leading coefficient is
nonzero. On the remaining set apply induction to this coefficient.

\section{Fixed points modulo large powers of primes}\label{sec:deep}

We prove Proposition~\ref{prop:returns} for $j=1$. For
$p\in\mathcal S$ we can count the fixed points by
Lemma~\ref{lem:freefield} and impose the extra condition by
Lemma~\ref{lem:fieldrelation}. The difficulty lies with
$p\in\mathcal H$, where the intervals of parameters can be much
shorter than the modulus of the fixed point equations.

For short sums with $p$-adic phases arising from Kloosterman
sums see Mili\'cevi\'c and Zhang~\cite{MZ}. We shall apply Weyl
differencing to the coordinates of $\Psi(z)$. The number of pairs in the
composition will be large compared with the degree of the polynomials that
arise. The main issue is to obtain enough independent terms
of highest degree. We use the variations of Lemma~\ref{lem:jets}.

\subsection{A mixed derivative}

Use $2d-1$ consecutive blocks in the order
\begin{equation*}
 1,2,\ldots,d-1,\ d,\ d-1,\ldots,2,1 .
\end{equation*}
The numbers indicate $d$ disjoint groups of parameters. Repeat
this arrangement $b$ times, joining the parameters with the
same number into one group. We vary just these $b(2d-1)b_d$
pairs, at the start of the composition.

Fix a prime $p$, a starting point $z$, and a choice of parameters
where the whole path is defined over the $p$-adic units. Let
$\theta$ be a row of two $p$-adic integers with a unit entry.
Consider the multilinear form
\begin{equation}\label{eq:jetform}
 \partial_1\cdots\partial_d\big(\theta\Psi(z)\big)
\end{equation}
in one parameter direction from each group. The directions may
depend on the base point and on $\theta$, and are held fixed
in the differentiation. Call a repetition
good if each of its $2d-1$ minors is nonzero modulo $p^l$.
We claim that by linear substitutions in the separate groups
we can restrict \eqref{eq:jetform} to
\begin{equation}\label{eq:jetdiag}
 p^{dl}(d-1)!\sum_{i\ {\rm good}}u_i t_{1i}\cdots t_{di}
 \qquad(u_i\in\Z_p^\times).
\end{equation}

For each good repetition, take the point $w$ at the end of its
middle block. The derivative of the remaining composition from
$w$ to the final point has determinant one. Thus after applying
$\theta$ at least one of the two coordinate vectors, say $e_j$,
has unit image. Write $j'$ for the other coordinate. For group
$d$ in this repetition prescribe the jet
\begin{equation*}
 v\longmapsto p^l(v_{j'}-w_{j'})^{d-1}e_j
\end{equation*}
at $w$, which has divergence zero. In each of the first $d-1$
blocks choose a variation moving $w$ to first order by
$p^l e_{j'}$. This is possible by prescribing the constant term
of the jet and using invertibility of all intervening derivatives.
Use the block with the same number after the middle block to
cancel that first order displacement at the end of the repetition.
All the variations are taken separately in their respective blocks.

Differentiate first in group $d$. Its contribution is the image
field at $w$ multiplied by the derivative of the remaining maps
and by $\theta$. Since the field vanishes to order $d-1$, all
the other $d-1$ derivatives must act through the first variations
of $w$. Variations in earlier repetitions have zero first
variation there by construction, and later ones leave $w$
unchanged. The contribution of the same repetition is the
corresponding coefficient in \eqref{eq:jetdiag}. Taking linear
combinations within each group proves the claim.

\subsection{Differencing on a box}

Over a finite field the following average is the one used to
define analytic rank by Gowers and Wolf~\cite[\S3]{GW}.
For its behaviour under restriction see Lovett~\cite[Claim~3.2]{Lov}.
We need a version for products of residue rings and give the
argument.

For an integer $P\ge1$, let $\mathcal M$ be a multilinear form
on $d$ groups of variables over $\Z/P\Z$, each group a finite
free module. Put
\begin{equation*}
 b_P(\mathcal M)=\E_{\mathbf h} e_P(\mathcal M(\mathbf h))
\end{equation*}
with uniform independent variables. This is the probability
that the form in the last variable vanishes identically when
the first $d-1$ variables are fixed at random. In particular
it is nonnegative. It can only increase on making a linear
substitution in any one group, by summing first in that group.
It factors over relatively prime moduli by the Chinese remainder
theorem, since a unit multiplier does not change the probability.

Consider a real polynomial $F$ of degree at most $d$ in $n$
integer variables divided into these groups. Suppose its part
linear in each of the $d$ groups is $\mathcal M/P$ modulo one.
On any box of integer intervals of lengths at least $P$,
\begin{equation}\label{eq:box}
 \left|\E_{\mathbf x} e(F(\mathbf x))\right|^{2^d}
 \le 2^n b_P(\mathcal M).
\end{equation}
To see this, use Cauchy's inequality successively in the variables
outside each group, taking two copies of the group in question.
In the resulting alternating sum of phases, every term missing
a group disappears. The surviving phase is $\mathcal M/P$ on
the differences of the two copies. Average the last difference
first. For a linear form $\lambda$ in that group the result
is $|\E_{x_d}e_P(\lambda(x_d))|^2$, with $x_d$ denoting the last
group. The sum of these quantities
over $\lambda$ is at most $2^{n_d}$ by orthogonality, where $n_d$
is the size of the last group, since each residue of an interval
has probability at most $2/P$. On the other groups the distributions
of the differences modulo $P$ are bounded by $2^{n-n_d}$ times
uniform measure. For uniform variables the probability of obtaining
any prescribed $\lambda$ is at most the probability of obtaining
zero. In fact, fixing all but the first of the remaining groups
gives a linear map, whose nonempty fibres have equal size.
This proves \eqref{eq:box}.

Suppose now that $\mathcal M$ modulo $p^m$ has the restriction
\eqref{eq:jetdiag} with $g$ good repetitions and
$dl+\operatorname{ord}_p((d-1)!)\le m/2$. Then
\begin{equation}\label{eq:bias}
 b_{p^m}(\mathcal M)\le
       \left((d-1)p^{-m/(2(d-1))}\right)^g .
\end{equation}
After the substitutions each independent product of $d-1$
variables must be divisible by $p^{\lceil m/2\rceil}$, so one
variable in it must be divisible by $p^{\lceil m/(2(d-1))\rceil}$.
The substitutions in \eqref{eq:jetdiag} are made only in this
complete average, after applying \eqref{eq:box} to the original
intervals. They need not preserve those intervals.

\subsection{The high powers}

Write $a=\alpha/2$. For $p\in\mathcal H$ put $r=r_p$ and count
fixed points modulo $p^r$ as in Section~\ref{sec:square}.
We denote this number by $N_r(p)$. We shall prove that for some
$\epsilon>0$ depending only on $a$, if the $2k$ intervals have
lengths at least $q^a$ and $k$ is sufficiently large, then
\begin{equation}\label{eq:highmean}
 \E\left(\prod_{p\in\mathcal H} N_{r_p}(p)\right)^{1+\epsilon}
 \le q^{o(1)} .
\end{equation}
The small extra power will allow us to combine this estimate
with the one over prime fields, without any independence
assumption between primes.

Take $d=\lceil100/a\rceil$ and choose the number $b$ of
repetitions in \eqref{eq:jetdiag} sufficiently large in terms
of $d$. We take $E\ge 10^6d^2/a$ and $k$ large enough for
both this construction and Lemma~\ref{lem:transport}. For $p\in\mathcal H$ fix
$0\le v_p\le r_p$ and put
\begin{equation*}
 t_p=\lfloor ae/100\rfloor,\qquad
 w_p=\min(v_p,\lfloor ae/(400d)\rfloor)
 \qquad (p^e\parallel q).
\end{equation*}
Prescribe starting points $z_p$ modulo $p^{r_p}$.
We claim that the probability that they are all fixed points and
that the derivatives satisfy
\begin{equation}\label{eq:detdepth}
 \det(J(z_p)-1)=0\bmod p^{w_p}\qquad(p\in\mathcal H)
\end{equation}
is at most
\begin{equation}\label{eq:highprob}
 q^{o(1)}\prod_{p\in\mathcal H}p^{-2r_p-w_p}.
\end{equation}

Expand the indicator of $\Psi(z_p)=z_p$ in additive characters
of the two coordinates. Group the characters of order at most
$p^{t_p}$, whose sum including the normalization is
\begin{equation}\label{eq:smallorder}
 p^{-2(r_p-t_p)}\one_{\Psi(z_p)=z_p\bmod p^{t_p}} .
\end{equation}
Let $\mathcal P$ be the subset of primes where we take the
remaining part of the expansion. At $p\in\mathcal P$ take a
character of order $p^{n_p}$, $t_p<n_p\le r_p$, so up to a
constant of modulus one we have
\begin{equation*}
 p^{-2r_p}e_{p^{n_p}}(\theta_p\Psi(z_p)),
\end{equation*}
where the row $\theta_p$ has a unit entry.

For $p\in\mathcal P$ take
\begin{equation*}
 h_p=\left\lfloor\frac{n_p}{d+1/2}\right\rfloor,\qquad
 m_p=n_p-dh_p,\qquad l_p=\lfloor m_p/(8d)\rfloor .
\end{equation*}
Here $n_p>ae/100\ge 10^4d^2$. Since
$h_p/2\le m_p<h_p/2+d+1/2$ and
$\operatorname{ord}_p((d-1)!)\le d-1$, we have
\begin{align*}
 h_p&\ge w_p,\qquad n_p/(4d)\le m_p\le h_p,\qquad
 l_p\ge m_p/(16d),\\
 dl_p+\operatorname{ord}_p((d-1)!)&\le m_p/2 .
\end{align*}
For $p\in\mathcal H\setminus\mathcal P$ put $h_p=t_p$. Set
\begin{equation*}
 B=\prod_{p\in\mathcal H}p^{h_p},\qquad P=\prod_{p\in\mathcal P}p^{m_p}.
\end{equation*}
Then $P\le B\le q^{a/100}$. Fix all $2k$ parameters modulo
$B$, before multiplying by the prescribed units. The domain
conditions, \eqref{eq:detdepth} and \eqref{eq:smallorder} are
constant on each class.

On each allowed class write the parameters as $x_0+Bx$ with
$x$ in independent intervals of lengths $\gg q^a/B$, greater
than $P$. At $p\in\mathcal P$ expand $\theta_p\Psi(z_p)$
in these variables at the chosen representatives. All
coefficients before multiplication by powers of $B$ are integral
in $\Z_p$, as the denominators are units. Terms of degree $d+1$
or higher vanish modulo $p^{n_p}$ since $m_p\le h_p$. Fixing
the variables outside the chosen groups, we obtain a phase
$e(F(\mathbf x))$ as in \eqref{eq:box}. Its part linear in
each group has denominator $P$, with numerator reducing modulo
$p^{m_p}$ to a unit times \eqref{eq:jetform}. In fact the
mixed derivative comes with the factor $B^d$. Each monomial in
question uses a single variable from each of the $d$ disjoint
groups, so no factorial occurs in passing from its derivative to
its coefficient. The unit multipliers give invertible changes
in the separate groups.

If $g_p$ is the number of good repetitions at precision $l_p$,
\eqref{eq:box} and \eqref{eq:bias} give an absolute bound for the
average of this phase on the class of
\begin{equation*}
 \ll_k \prod_{p\in\mathcal P}
 \left((d-1)p^{-m_p/(2(d-1))}\right)^{g_p/2^d}.
\end{equation*}
The bound uses only the class since $l_p\le h_p$. If
$\mathcal P$ is empty we use simply one.

We can average this nonnegative bound, with the remaining
indicators, over uniform residues modulo $B$ at a cost at most
$2^{2k}$. The average now factors over the primes.
At $p\notin\mathcal P$ in $\mathcal H$, Lemma~\ref{lem:transport}
gives $O_k(p^{-2t_p-w_p})$ for the conditions at $z_p$,
before the numerical factor in \eqref{eq:smallorder}.
At $p\in\mathcal P$ discard \eqref{eq:detdepth} and retain the
requirement that the first $b(2d-1)b_d$ pairs be defined.
Expose their parameters successively. Given the path up to
a repetition, the probability that the repetition is defined
and fails to be good is $O_d(p^{-\delta_d l_p})$, by
\eqref{eq:jetbad} and a union bound over its blocks. Thus the
average at this prime is at most
\begin{equation*}
 \left(C_d p^{-\delta_d l_p}
       +(d-1)^{1/2^d}p^{-m_p/(2^{d+1}(d-1))}\right)^b
 \ll_{d,b} p^{-5n_p}
\end{equation*}
provided that
\begin{equation*}
 b\min\left(\frac{\delta_d}{64d^2},
             \frac1{2^{d+3}d(d-1)}\right)\ge5 .
\end{equation*}
Here we used the conditional estimate for each repetition,
including the requirement that it be defined.
There are at most $p^{2n_p}$
characters of this order. Summing over $n_p>t_p$ gives
$O_{d,b}(p^{-3t_p})$, which suffices for $p^{-w_p}$. Including
$p^{-2r_p}$ here and \eqref{eq:smallorder} at the other primes,
then summing over $\mathcal P$, proves \eqref{eq:highprob}.

To deduce \eqref{eq:highmean}, classify each fixed point by the
valuation $v_p$ of its determinant in \eqref{eq:detdepth},
truncated at $r_p$. For prescribed $v_p$ at each prime, the
expected number of tuples is at most
\begin{equation*}
 q^{o(1)}\prod_{p\in\mathcal H} p^{-\delta v_p}
\end{equation*}
by summing \eqref{eq:highprob} over starting points, since
$w_p\ge\delta v_p$ for some $\delta>0$ depending only on $a$.
On the other hand the number for a given path is at most
\begin{equation*}
 \prod_{p\in\mathcal H} C_k p^{6v_p}.
\end{equation*}
For $v_p=0$ each point is a lift of an isolated simple solution
modulo $p$. There are $O_k(1)$ such solutions by B\'ezout's
theorem and each lifts uniquely. For $v_p\ge1$ separate
the points modulo $p^{v_p+1}$. As in \eqref{eq:minor}, points
in one class coincide modulo $p^{r_p-v_p}$, giving at most
$p^{4v_p+2}$ in all. For $v_p=r_p$ the trivial bound suffices.
There are $\prod_{p\in\mathcal H}(r_p+1)=q^{o(1)}$ possible
tuples of valuations. Using the pointwise bound for a power
$\epsilon<\delta/6$ and the mean for the remaining power one
gives \eqref{eq:highmean} by H\"older's inequality.

\subsection{The starting case}

\begin{proof}[Proof of Proposition~\ref{prop:returns} for $j=1$]
For $p\in\mathcal S$ write $V_p$ for $N_1(p)$ if $p\nmid D$
and for the number with the repeated eigenvalue condition
otherwise. Take $u=(1+\epsilon)/\epsilon$ with $\epsilon$ as
in \eqref{eq:highmean}. We claim
\begin{equation*}
 \E\prod_{p\in\mathcal S}V_p^u\le q^{o(1)}D^{-a}.
\end{equation*}
Outside the subspaces of Lemma~\ref{lem:freefield} we have
a bounded contribution at each prime, with at least one pivot
by Lemma~\ref{lem:fieldrelation} if $p\mid D$. On the exceptional
subspaces we use $p^{2u}$, with at least $k/2$ pivots. This gives
majorants which are sums of $O_k(1)$ nonnegative terms.
A fixed finite set of small primes can be handled by increasing
the implied constant. Expand the product and apply
\eqref{eq:pivot} with $P_p=p^a$, since $\prod_{p\in\mathcal S}p^a
\le q^a$. Taking $ak/2\ge 2u+a$ proves the claim.
Combining with \eqref{eq:highmean} by H\"older's inequality
gives \eqref{eq:return}.
\end{proof}

\section{Directions and lifts of a point}\label{sec:labels}

Suppose that \eqref{eq:return} holds at level $j<E$. Throughout
this section we work with a space $X$ as in that assertion.
At certain primes we want to increase the precision by one.
A return modulo $p^{r_p}$ acts on the lifts by an affine
transformation of a plane over $\F_p$. We shall need information
about this transformation even after prescribing the two endpoints
of the path on $X$.

A first difficulty is that the choice of a direction or of a
lift at a point may depend arbitrarily on the point, and even
on all its components at the other primes. We use two paths with
the same endpoints. A direction carried to the same direction
by both must be fixed by the derivative of the resulting closed
path. When this derivative has distinct eigenvalues there are at
most two choices. An average over changes of scale will allow
us to use this small number of choices.

\subsection{The two actions}

Fix $D\mid\prod_{p\in\mathcal S}p$. At $z\in X$ we consider
one of two sets $Y_z$. In the first case it consists of a
direction in the tangent plane at each $p\mid D$, allowing lines
over $\F_{p^2}$. In the second it consists of the lifts of $z$
modulo $RD$. Choosing a reference lift identifies the latter
set with $\prod_{p\mid D}\F_p^2$, by adding $p^{r_p}$ times a
vector in each component. A path $g$ defined at $z$ gives
bijections $g_*$ from $Y_z$ to $Y_{gz}$. In the first case
these are induced by the derivatives. In the second they are
affine with the same linear parts, by Taylor expansion.

Use counting measure. A path acts on functions of points or
of points with an element of $Y_z$ by
\begin{equation*}
 f(z)\longmapsto f(gz),\qquad
 f(z,l)\longmapsto f(gz,g_*l)
\end{equation*}
on its domain, with value zero elsewhere. Its adjoint is the
operator for the inverse path. Averages over paths are
contractions and their nonnegative matrices have row and column
sums at most one.

\begin{lemma}\label{lem:overlap}
Let $W$ be the average over two consecutive steps of different
kinds with intervals of lengths at least $q^{\alpha_{j+1}}$.
There is a constant $\gamma>0$ depending only on $\alpha,j$
such that the following hold.
\begin{enumerate}
\item On functions of the points alone, for $U\subset X$ with
$|U|\le N/K$, $1\le K\le N$,
\begin{equation*}
 \|\one_U W\|+\|W\one_U\|\le q^{o(1)}K^{-\gamma}.
\end{equation*}
\item For either choice of $Y_z$, suppose that $f,h\ge0$ and
\begin{equation*}
 \sum_{l\in Y_z}f(z,l)\le1,\qquad
 \sum_{l\in Y_z}h(z,l)\le1\qquad(z\in X).
\end{equation*}
Then
\begin{equation}\label{eq:overlap}
 \frac1N\langle f,W h\rangle\le q^{o(1)} D^{-\gamma}.
\end{equation}
\end{enumerate}
\end{lemma}

\subsection{Two changes of coordinates}

For each of the two steps we use a larger space on which it
acts everywhere. For $A$ use
\begin{equation*}
 X_A=\Z/R\Z\times\cU_R
\end{equation*}
in the coordinates $(x,y)$ of \eqref{eq:map}. For $B$ put
\begin{equation*}
 u=1/x,\qquad v=1/(x^2y).
\end{equation*}
On $X$ the inverse is $x=1/u$, $y=u^2/v$. The map $B_b$
takes $(u,v)$ to $(u+bv^2,v)$. Use $X_B=\Z/R\Z\times\cU_R$ in these coordinates.
A step on either larger space is a translation in its first
coordinate, with the second fixed. Consecutive steps of the
same kind on that space can therefore be combined. We extend
both actions on directions and lifts using these coordinates,
with the change of coordinates on $X$ also applied to the
directions or lifts. Let $I$ act from functions on $X_B$ to
functions on $X_A$ by this identification on $X$ and by zero
outside. Each larger space has size $N q^{o(1)}$.

For units $s,t$ modulo $q$ let
\begin{equation*}
 T(x,y)=(sx,ty),\qquad T(u,v)=(s^{-1}u,s^{-2}t^{-1}v).
\end{equation*}
The two definitions agree on $X$ and include the induced
bijections on directions and lifts. Conjugation by $T$ on
points multiplies the parameters of $A,B$ by $s,s^3t^2$,
respectively. We use $S$ for the pullback by $T$ on either
larger space, so $S f=f\circ T$.

Choose $s,t$ independently and uniformly among the integers in
$[1,q^\sigma]$ coprime to $q$. There are $q^{\sigma+o(1)}$ choices
for each by inclusion and exclusion. Write $\mathcal D=\E S$.
The following estimate for a nonnegative function $F$ on either
space, with or without the additional action, will be useful.
For a fixed $L$ with $\sigma L>1$,
\begin{align}
 \|\mathcal D F\|_2^2
 &\le \|F\|_2^{2-2/L}\|\mathcal D^L F\|_2^{2/L},\notag\\
 \|\mathcal D^L F\|_2^2
 &\le q^{o(1)}\sum_O \frac1{|O|}
                        \left(\sum_{z\in O} F(z)\right)^2 ,
 \label{eq:orbit}
\end{align}
where $O$ runs over the orbits of all the changes of scale.
Here $z$ denotes an argument of $F$, including a direction
or a lift when present. The first inequality follows from
H\"older's inequality on the eigenvalues, since the operators
$S$ commute and are unitary. For the second, each product of $L$
integers has at most $q^{o(1)}$ representations by the divisor
bound. Counting the possible products in $[1,q^{\sigma L}]$
in each residue class shows that the probability of any unit
modulo $q$ is at most $q^{-1+o(1)}$. Thus $\mathcal D^L F$
is bounded by $q^{o(1)}$ times the mean on each orbit.

On either larger space let $d$ be the greatest common divisor
of the first coordinate with $R$. Without additional coordinates
the orbit has size
\begin{equation}\label{eq:orbitcard}
 \varphi(R/d)\varphi(R)\ge q^{-o(1)}N/d .
\end{equation}
In either chart the two scale factors run independently over
the units. If $(d,D)=1$, the orbit of a lift has size at least
$q^{-o(1)}ND^2/d$, since the lifts at $p\mid D$ are still units
in both coordinates. In the direction case at such primes we
use the two tangent coordinates divided by the corresponding
point coordinates. The action on these coordinates is trivial,
so that for each fixed tuple of lines the orbit size remains
\eqref{eq:orbitcard}.

\subsection{A shorter average}

It suffices first to consider a path with steps $A,B$, and
we extend the two functions by zero from $X$ to the respective
larger spaces. Write $U_0,V_0$ for the two interval averages on
these spaces, so
\begin{equation*}
 \langle f,W h\rangle=\langle F,I G\rangle,\qquad
 F=U_0^*f,\qquad G=V_0 h .
\end{equation*}
Let $U,V$ be the averages with the same multipliers but on the
shorter interval $[-\lfloor q^{\alpha_j}\rfloor,\lfloor
q^{\alpha_j}\rfloor]$. Put $C=UIV$. For every choice of $s,t$
above we have
\begin{equation}\label{eq:insert}
 |\langle F,I G\rangle-\langle S F,C S G\rangle|
       \ll q^{-\sigma}\|f\|_2\|h\|_2 .
\end{equation}
In fact $S^{-1}US$ and $S^{-1}VS$ are averages with the original
multipliers and integer shifts of size at most
$q^{\alpha_j+5\sigma}$. Adding any such shift to the longer
intervals changes the probability weights by $O(q^{-\sigma})$
in sum of absolute values. We used here the composition law on
the larger spaces and the fact that $S$ commutes with the
identification on $X$, also on the fibres.

Take $b$ sufficiently large for \eqref{eq:return} at level $j$
and put $P=(CC^*)^b$. The same letter will denote the operator
on the points alone or with either of the additional actions.
For $\|h\|_2\le1$ we have
\begin{equation}\label{eq:poweroverlap}
 |\langle S F,C S G\rangle|^{2b}
 \le \|F\|_2^{2b-2}\langle S F,P S F\rangle .
\end{equation}
This follows from Cauchy's inequality and convexity on the
eigenvalues of $CC^*$.

First consider $P$ on the points alone. We have
\begin{equation}\label{eq:basehs}
 \Tr(P^2)\le q^{o(1)} .
\end{equation}
More precisely let $g,g'$ be independent paths with the law
giving $P$, from $X_A$ to $X_A$. Then for every
$D_0\mid\prod_{p\in\mathcal S}p$,
\begin{equation}\label{eq:meet}
 \sum_{z\in X_A}
 \mathbb P\big(gz=g'z,\ (\Tr J_p(g'^{-1}g,z))^2=4
                                      \text{ for all }p\mid D_0\big)
 \le q^{o(1)}D_0^{-c_j},
\end{equation}
where $J_p(g'^{-1}g,z)$ is the derivative of the closed path
starting at $z$. The sum for $D_0=1$ is $\Tr(P^2)$.
For fixed original step parameters, rotate the closed path
to start at a prescribed passage through $X$. The rotation
is bijective since every step is invertible on its domain.
The condition on the derivative is unchanged,
since the changes of coordinates have invertible derivatives.
Between consecutive passages the two steps on a larger space
combine into one. Thus $P$ has $b$ steps of kind $B$ separated
and flanked by $b+1$ steps of kind $A$, after the interior
combinations. In the closed path the two joins give $2b$
alternating pairs. The parameter of each combined step is the
sum or difference of two independent integers times the same unit. Its distribution
is bounded by a constant times the uniform distribution on an
interval of length at least $q^{\alpha_j}$. The resulting
parameters are independent, including the one obtained by
combining the two end steps at $z$. The intermediate point in
the larger space is uniquely determined. This proves
\eqref{eq:meet} by \eqref{eq:return}.

\subsection{Small sets of points}

\begin{proof}[Proof of Lemma~\ref{lem:overlap}(1)]
Take $f,h$ of norm one with $f$ supported on $U$. We may take
them nonnegative. Then $\|F\|_2\le1$, $\|F\|_1\le\sqrt{N/K}$.
We claim that
\begin{equation}\label{eq:smallsupport}
 \|\mathcal D F\|_2^2\le q^{o(1)}K^{-c}
\end{equation}
for some $c>0$. Hereafter such constants may decrease from line
to line and depend only on $\alpha,j$.

On the part $d\le K^{1/2}$ use \eqref{eq:orbit} and
\eqref{eq:orbitcard}. The sum over orbits there is at most
$q^{o(1)}K^{1/2}\|F\|_1^2/N\le q^{o(1)}K^{-1/2}$.
For the other part start at any point of $X$ and apply the
first random step. The probability of $d>K^{1/2}$ is at most
\begin{equation*}
 \sum_{\substack{l\mid R\\ l>K^{1/2}}}
 (1/l+q^{-\alpha_{j+1}})\le q^{o(1)}K^{-c}
\end{equation*}
by the Chinese remainder theorem, since the step size is a unit
and $K\le q^2$. Thus the restricted matrix has column sums at
most one and row sums at most this bound. Cauchy's inequality
bounds the squared norm of this part of $F$ by the same quantity,
which proves \eqref{eq:smallsupport}.

Let $S'$ be independent of $S$ with the same law. The squared
Hilbert--Schmidt norm of the mean of the rank one operators
$(S F)(S F)^*$ is
\begin{equation*}
 \E_{S,S'}|\langle S F,S'F\rangle|^2
 \le \E_{S,S'}\langle S F,S'F\rangle
 =\|\mathcal D F\|_2^2 .
\end{equation*}
By \eqref{eq:basehs} and Cauchy's inequality,
$\E_S\langle S F,P S F\rangle\le q^{o(1)}K^{-c}$
with a possibly smaller $c$. Now \eqref{eq:insert} and
\eqref{eq:poweroverlap} give the required bound. The same proof
works starting on $X_B$ since the translation there has step
multiplied by the unit $v^2$. Applying it also to $W^*$ gives
both estimates.
\end{proof}

\subsection{Prescribed directions and lifts}

\begin{proof}[Proof of Lemma~\ref{lem:overlap}(2)]
By taking the adjoint we may start with $A$. We have
$\|f\|_2,\|h\|_2\le\sqrt N$, and the sum of $F$ over each
fibre is at most one. Applying \eqref{eq:insert} and
\eqref{eq:poweroverlap} to $f/\sqrt N,h/\sqrt N$, it suffices
to show that
\begin{equation}\label{eq:SF}
 \frac1N\E_S\langle S F,P S F\rangle
          \le q^{o(1)}D^{-c}.
\end{equation}
We can split $F$ into $q^{o(1)}$ parts at a cost $q^{o(1)}$,
by Cauchy's inequality for the positive operator $P$.

Let $\xi=\alpha_j/20$. The part with $d>D^\xi$ has squared
norm at most $q^{o(1)}N D^{-\xi}$ by counting the possible first
coordinates, so it suffices to fix $d\le D^\xi$. Put
$D'=D/(D,d)\ge D^{1-\xi}$. Sum $F$ over the omitted components
at primes dividing $(D,d)$ and use only the remaining directions
or lifts. This gives an upper bound for \eqref{eq:SF}, since
we have only omitted matching conditions on the two ends of
a path. We write $F$ for the resulting function, supported on
one value of $d$. The two coordinates at its points are units
at every prime dividing $D'$.

For directions, call a tuple of lines in the divided tangent
coordinates frequent if its total mass in $F$ is greater than
$ND^{-2\xi}$. There are at most $q^{o(1)}D^{2\xi}$ such tuples.
The changes of scale leave their coordinates unchanged. We
first use in \eqref{eq:SF} just this part of $F$ at both ends.
For each starting point where this part is supported and each
two given tuples, the probability that a path for $P$ carries
one to the other, ending on the support, is at most
\begin{equation*}
 q^{o(1)}(D')^{-\alpha_j}.
\end{equation*}
In fact on combining the consecutive interior steps as before,
there is a long path of alternating steps beginning and ending
with $A$. At the primes of $D'$ the endpoints also lie in $X$
in their respective components. Lemma~\ref{lem:fieldrelation}(2)
therefore gives one pivot per prime. The proof of that lemma
applies with the additional $A$ at the end, since it can be
set to the identity in proving dominance. Apply \eqref{eq:pivot}
with $P_p=p^{\alpha_j}$. This proves \eqref{eq:SF} for the
frequent tuples, since $4\xi<(1-\xi)\alpha_j$.
In applying Lemma~\ref{lem:fieldrelation} to $\mathcal S$,
we may omit a fixed finite set of primes at bounded cost since
$e<E$. For $\mathcal H$ we used \eqref{eq:jetbad} at every
prime, including those dividing the content of the minor.

For the remaining directions, or for all the lifts, put
$\overline F=\mathcal D F$. We have
\begin{equation}\label{eq:light}
 \|\overline F\|_2^2\le q^{o(1)}N D^{-\xi/L}.
\end{equation}
For directions, the mean on each orbit is bounded by
$q^{o(1)}dD^{-2\xi}$ by \eqref{eq:orbitcard} and the definition
of frequency above. For lifts, the orbit bound with $D'$ in
place of $D$ gives at most $q^{o(1)}d/(D')^2$. Now use
\eqref{eq:orbit} with $\|F\|_1\le N$ and $\|F\|_2^2\le N$.

Write $\rho=\xi/(4L)$. Discard starting points $z$ at which
$\max_l\overline F(z,l)>D^{-\rho}$. By \eqref{eq:light} there
are $O(q^{o(1)}N D^{-2\rho})$ of them and each contributes at
most one before division by $N$. On the remaining points, write
\begin{equation*}
 K(z,l,z',l')=\mathbb P(gz=z',\ g_*l=l')
\end{equation*}
for the kernel of $P$. Apply Cauchy's inequality to the sum
over $S,z,l,z',l'$ with weight $(S F)(z,l)(S F)(z',l')$
and with expectation over $S$. The total weight is at most $N^2$.
Thus the square of the remaining contribution to \eqref{eq:SF}
is at most
\begin{align*}
 &\E_S\sum_{z,l,z',l'}(S F)(z,l)(S F)(z',l')K(z,l,z',l')^2\\
 &\qquad\le
 \sum_z\E_{g,g'}\left[
        \one_{gz=g'z}\sum_{\substack{l\\ g_*l=g'_*l}}\overline F(z,l)\right],
\end{align*}
where the sums retain the restriction on $z$. In the last
step we expanded the square using two independent paths and
bounded the factor at the common endpoint by one.

On a meeting of these paths let $D_0$ be the product of the
primes of $D'$ at which the derivative of $g'^{-1}g$ has a
repeated eigenvalue. For $D_0>D^{\rho/4}$ the inner sum is at
most one, so \eqref{eq:meet} and summation over the divisors
give $O(q^{o(1)}D^{-c_j\rho/4})$. Otherwise the number of
possible $l$ is at most $q^{o(1)}D_0^2$. Away from $D_0$ there
are at most two fixed lines, and an affine transformation whose
linear part has no eigenvalue one fixes just one point.
At the primes of $D_0$ we use $p^2+1$ for either count.
Since $\overline F(z,l)\le D^{-\rho}$, \eqref{eq:meet} with
no trace conditions gives $O(q^{o(1)}D^{-\rho/2})$ for this
part. This proves \eqref{eq:SF} and the lemma.
\end{proof}

\section{A product of affine groups}\label{sec:affine}

For an odd prime $p$ put
\begin{equation*}
 L_p=\mathrm{SL}_2(\F_p),\qquad
 G_p=\F_p^2\rtimes L_p .
\end{equation*}
For squarefree $D$ with prime factors greater than five write
$L_D=\prod_{p\mid D}L_p$ and $G_D=\prod_{p\mid D}G_p$.
The two actions in Section~\ref{sec:labels} are the actions of
$G_D$ on $\prod_{p\mid D}\PP(\F_{p^2})$ through $L_D$ and
on $\prod_{p\mid D}\F_p^2$. The latter uses the affine action
including translations.

We need cancellation in representations of $G_D$. We use the
method of Bourgain and Gamburd~\cite[Proposition~2]{BG}
and the product theorem of Varj\'u~\cite[Proposition~14]{Var},
which for these linear groups uses the growth theorem of
Helfgott~\cite[Key Proposition]{Hel}. For the passage from the
linear group to the affine group we follow the strategy of
Salehi Golsefidy and Varj\'u~\cite{SV} and Lindenstrauss and
Varj\'u~\cite[Proposition~8 and Lemmas~9--10]{LV}. We need a
power saving for a single average and allow dependence between
the primes. We obtain translations at many primes at once
by lifting the central element $-1$ on the linear side.

\begin{lemma}\label{lem:groups}
For each $c>0$ there are $\epsilon,\delta>0$ with the following
property. Let $\mu$ be a probability measure on $G_D$. For
each $d\mid D$ and either of the two actions at the primes
of $d$, suppose that for all $l,l'$ in the corresponding set
\begin{equation}\label{eq:avoid}
 \mu\{g\mid gl=l'\}\le D^\epsilon d^{-c}.
\end{equation}
For each irreducible unitary representation $\rho$ of $G_D$
nontrivial on every $G_p$ we have
\begin{equation*}
 \left\|\sum_g\mu(g)\rho(g)\right\|\ll_c D^{-\delta}.
\end{equation*}
\end{lemma}

\begin{proof}
We first reduce the assertion to one on sets of small tripling.
Then we use the directions in \eqref{eq:avoid} to show that
such a set has a large projection to $L_D$, and finally use the
second action to account for the translation subgroup.

A nontrivial representation of $L_p$ has dimension at least
$(p-1)/2$. In fact the upper triangular unipotent subgroup acts
nontrivially since its conjugates generate $L_p$. A nontrivial
character of this subgroup has $(p-1)/2$ conjugates by the
diagonal subgroup. The bound also holds for $G_p$, since the
normal closure of $L_p$ contains every translation, by taking
commutators with $-1$. Thus
\begin{equation*}
 \dim\rho\ge\prod_{p\mid D}\left(\frac{p-1}{2}\right)=D^{1-o(1)}
\end{equation*}
by the tensor product description of the representations.

Suppose the lemma fails. We may take $D\to\infty$ with
$\epsilon=o(1)$ in \eqref{eq:avoid} and the operator norm in
the conclusion at least $D^{-o(1)}$. Throughout this proof all
$o(1)$ refer to this sequence of $D$. Write
$\widetilde\mu(g)=\mu(g^{-1})$ and consider the convolution powers
\begin{equation*}
 \nu_i=(\widetilde\mu*\mu)^{*2^i}\qquad (i\ge0).
\end{equation*}
They satisfy the same bounds \eqref{eq:avoid}, by conditioning
on all but one factor. Their transforms at $\rho$ have norm
$D^{-o(1)}$ for $0\le i\le b$, where $b$ tends to infinity
sufficiently slowly. By Plancherel on $G_D$,
\begin{equation}\label{eq:l2group}
 \|\nu_i\|_2^2\ge D^{1-o(1)}/|G_D| .
\end{equation}
These norms decrease and are at most one, so for some $i<b$
we have $\|\nu_i*\nu_i\|_2\ge D^{-o(1)}\|\nu_i\|_2$.

Apply Varj\'u~\cite[Lemma~15]{Var} to the two measures $\nu_i$.
It gives a symmetric set $A\subset G_D$ with
\begin{equation*}
 |A|\le D^{o(1)}\|\nu_i\|_2^{-2},\qquad
 |A^3|\le D^{o(1)}|A|,\qquad
 (\widetilde\nu_i*\nu_i)(g)\ge D^{-o(1)}/|A|\quad(g\in A).
\end{equation*}
In particular $|A|\le D^{4+o(1)}$ by \eqref{eq:l2group}, and
\begin{equation}\label{eq:setavoid}
 \frac{|\{g\in A\mid gl=l'\}|}{|A|}\le D^{o(1)}d^{-c}
\end{equation}
in both actions. For any fixed $m$ we have $|A^m|\le D^{o(1)}|A|$.
For $m\ge4$ this follows by induction using
$|A^m||A|\le |A^{m-1}||A^3|$. To see the inequality, choose
one expression $u v$ for each product with $u\in A^{m-2},v\in A^2$,
and map $(uv,a)$ to $(ua^{-1},av)$.

\subsection*{Projection to the linear groups}

Write $\pi$ for the projection to $L_D$, $B=\pi(A)$, and
let $B_0$ be the elements of $B$ whose fibres have size at least
$|A|/(2|B|)$. If $M$ is the maximum fibre size, then
$M |B^m|\le |A^{m+1}|$, by multiplying this fibre by one
representative of each element of $B^m$. Hence
\begin{equation*}
 |B_0|\ge |A|/(2M)\ge D^{-o(1)}|B|,\qquad
 |B_0^3|\le D^{o(1)}|B_0|.
\end{equation*}
The set $B_0$ is symmetric. By the lower bound for the sizes
of its fibres it satisfies \eqref{eq:setavoid} for directions
with the same exponent $c$ and possibly a different $o(1)$.

We recall the consequence of Dickson's classification~\cite{Dic}
as stated by Guralnick and Zieve~\cite[Theorem~A.1]{GZ}. Each proper subgroup of $L_p$ has a subgroup of index
at most $120$ fixing a line over $\F_{p^2}$. It is also
either solvable or of order at most $120$. For completeness,
if the order is divisible by $p$, the subgroup contains a full
unipotent subgroup. Unless it fixes the corresponding line it
contains a second such subgroup with a different fixed line,
and these generate $L_p$. If the order is prime to $p$, consider its projective
image of order $n$ prime to $p$. We may take $n>1$. Each
nonidentity element fixes exactly two geometric points, defined
over $\F_{p^2}$. The stabilizer of a point is cyclic since it
embeds in the multiplicative group. If $e_i>1$ are the stabilizer
orders, one per orbit with nontrivial stabilizer, counting fixed
points gives
\begin{equation*}
 \sum_i(1-1/e_i)=2-2/n .
\end{equation*}
There are two or three terms. With two, both orders are $n$.
With three, in increasing order they are $(2,2,n/2)$ or
$(2,3,e_3)$ with $e_3\le5$ and $n\le60$. This proves both
assertions, since the kernel of the projective action has order
at most two.

Let $H$ be a proper subgroup of $L_D$ and let $d$ be the product
of the primes where its projection is proper. Then
\begin{equation*}
 [L_D:H]\le d^3 .
\end{equation*}
In fact $H$ contains all the other factors. To see this, take
one full projection $L_p$ and consider the kernel in $H$ of
the projection to all remaining factors. Its image in $L_p$
is normal. If it is proper, the projection of $H$ to the
remaining factors has $\mathrm{PSL}_2(\F_p)$ as a quotient
since $L_p$ is perfect and simple modulo its centre. This is impossible. Filter this
projection by kernels of successive coordinate projections.
A simple quotient must be a quotient of one of the successive
factors, each a subgroup of some $L_{p'}$, $p'\ne p$.
A proper one is excluded by the preceding description since
$p>5$, and a full one by the different orders of the simple
quotients.

It follows that $H$ is covered by $D^{o(1)}$ sets each prescribing
the images of one tuple of directions at $d$, since
$\prod_{p\mid d}120=D^{o(1)}$. Therefore, for any coset,
\begin{equation*}
 |B_0\cap gH|/|B_0|\le D^{o(1)}[L_D:H]^{-c/3}.
\end{equation*}
We deduce $|B_0|=D^{3-o(1)}$. Otherwise on a subsequence take
$\eta>0$ smaller than $c/3$ such that $|B_0|<|L_D|^{1-\eta}$.
Varj\'u~\cite[Proposition~14 and \S4]{Var} applies to $L_D$.
We check its hypotheses. Conditions (A1)--(A3) follow from the
distinct orders, simplicity modulo the centre, perfectness
and the dimension bound above. For (A4) one uses
Helfgott~\cite[Key Proposition]{Hel} as in
Varj\'u~\cite[\S4]{Var}. For (A5) use, in order, the centre,
the class of all maximal tori and the class of stabilizers of
rational lines. A subgroup fixing a nonrational line over
$\F_{p^2}$ fixes the conjugate line and lies in a nonsplit
torus. The description of the proper subgroups above therefore
gives (A5)(iii) with index at most $120$. Two distinct tori
intersect in the centre and the stabilizers of two distinct
rational lines intersect in a split torus, giving (A5)(iv).

The coset hypothesis allows the factor $|L_D|^\delta$ with
$\delta=\delta(\eta)>0$, which absorbs $D^{o(1)}$. It gives
$|B_0^3|\gg_\eta |B_0|^{1+\delta}$, contradicting the small
tripling bound since the coset estimate with $H=\{1\}$ gives
$|B_0|\ge D^{c-o(1)}$.

\subsection*{Translations}

We use the selection argument of Bourgain, Gamburd and
Sarnak~\cite[Lemma~5.2]{BGS} as in
Varj\'u~\cite[pp.~290--291 and~296]{Var}
to pass from large cardinality to surjectivity. Order the primes
of $D$. By passing to a subset of $B_0$ we may require that
each occurring prefix has between $b_p$ and $2b_p$ extensions
at the next prime $p$, with $b_p$ depending only on $p$.
Proceed from the last prime backwards. At each stage
retain a dyadic range of numbers of extensions accounting for
at least $1/O(\log p)$ of the remaining full tuples. This
preserves the restrictions at later primes. As
$\prod_{p\mid D}O(\log p)=D^{o(1)}$, we have
$\prod_{p\mid D}b_p\ge D^{3-o(1)}$.

Let $D_1$ be the product of the primes with
$b_p>|L_p|p^{-1/4}$. Thus $D_1\ge D^{1-o(1)}$. We may remove
a bounded set of small primes. By the product bound of
Gowers~\cite{Gow} in the form of Nikolov and
Pyber~\cite[Corollary~1]{NP}, three subsets of $L_p$ of sizes
at least $b_p$ have product $L_p$ at every such prime. In fact
the product of the sizes is greater than $|L_p|^3/((p-1)/2)$.
Consequently $B_0^3$ projects onto $L_{D_1}$. To represent any
tuple as a product of three, extend the three prefixes one
prime at a time, choosing arbitrary allowed extensions at the
omitted primes.

Choose $h\in A^3$ whose linear part at $D_1$ is $-1$. It has a
unique fixed point $l_p$ in each affine plane there. By
\eqref{eq:setavoid} we can choose $g\in A$ such that
$g l_p\ne l_p$ at a set of primes with product
$D_2\ge D^{1-o(1)}$. In fact for any fixed $\eta>0$ the proportion
fixing the specified points at primes of product at least
$D^\eta$ is at most $D^{-c\eta+o(1)}$, by the divisor bound.
At $D_2$ the commutator $g h g^{-1}h^{-1}$ is translation by
$2(g l_p-l_p)$ in each component. Conjugating by $A^3$ gives
all tuples of nonzero translations there since $L_p$ acts
transitively on nonzero vectors. Multiplying by $A^3$ once
more gives
\begin{equation*}
 |A^{17}|\ge |L_{D_2}|\prod_{p\mid D_2}(p^2-1)=D^{5-o(1)}.
\end{equation*}
This contradicts $|A^{17}|\le D^{4+o(1)}$ and proves the lemma.
\end{proof}

\section{Passage to the next digit}\label{sec:combine}

We apply Section~\ref{sec:affine} to complete the induction in
Proposition~\ref{prop:returns}.
Fix $j<E$ and use spaces $X$ at level $j$. The intervals in
what follows have lengths at least $q^{\alpha_{j+1}}$.

\subsection{Prescribing the endpoints}

Choose a reference lift at each point of $X$ for every
$p\in\mathcal S$. For a path $g$ and initial point $z$, let
$M_D(g,z)\in G_D$ be the affine transformation from $z$ to
$gz$ at the primes dividing $D$. Its linear parts are the
derivatives modulo the corresponding primes. The transformations
compose in the order of the path. For an irreducible unitary
representation $\rho$ of $G_D$ consider the operator
\begin{equation*}
 W_\rho f(z)=\E_g\left[\rho\big(M_D(g,z)^{-1}\big) f(gz)\right]
\end{equation*}
on vector valued functions on $X$, with undefined paths
contributing zero. Concatenating independent paths gives the
product of their operators. Pointwise norms are bounded by the
action of the scalar average on pointwise norms.

\begin{lemma}\label{lem:large}
For $D\ge q^\sigma$ and $\rho$ nontrivial on each factor there
are $b$ and $\delta>0$ depending only on $\alpha,j$ such that
for a path of $b$ alternating pairs
\begin{equation*}
 \|W_\rho\|\le q^{-\delta}
\end{equation*}
for all sufficiently large $q$.
\end{lemma}

\begin{proof}
We first obtain \eqref{eq:avoid} for paths with given endpoints,
apart from pairs of endpoints of small total probability.
Use an initial and a final segment each consisting of a large
fixed number of pairs, separated by one pair. Let $P_1,P_2$
be the scalar matrices of the initial and final segments.
We have
\begin{equation}\label{eq:segments}
 \sum_{x,y}P_1(x,y)^2+\sum_{x,y}P_2(x,y)^2\le q^{o(1)} .
\end{equation}
Each sum is the trace of the matrix times its adjoint.
For a segment of $s$ pairs combine at the two joins, dropping
the unit condition at each intermediate point for an upper
bound. This gives $2s-1$ alternating pairs. Each combined
parameter is the difference of two independent integers from
the same interval, times a common unit. Its law is bounded by
twice a uniform interval law. With the original parameters
fixed, the omitted points at the joins are determined by
their neighbours, so this operation loses no multiplicity.
Now apply \eqref{eq:return} with $D=1$.

Let $P(x,y)$ be the probability of going from $x$ to $y$ in
the three segments together. For $d\mid D$ and one of the two
actions at $d$ put
\begin{equation*}
 L_d(x,y)=\max_{l\in Y_x,\,l'\in Y_y}
      \mathbb P(gx=y,\ g_*l=l').
\end{equation*}
The elements attaining the maximum may depend on both $x$ and
$y$. We claim that, for some $c>0$ independent of $d$,
\begin{equation}\label{eq:pairmeasure}
 \frac1N\sum_{x,y} L_d(x,y)\le q^{o(1)}d^{-c}.
\end{equation}
Fix $x,y$ and maximizing elements. Transport the first element
from $x$ by the initial segment and the second one from $y$
backwards by the final segment. These give nonnegative functions
on the points with an element of $Y$, with total masses in
the fibre at $z$ given by $P_1(x,z)$ and $P_2(z,y)$ respectively.
Their pairing through the middle pair equals $L_d(x,y)$.

Set $T=d^{\gamma/4}/N$, where $\gamma$ is from
Lemma~\ref{lem:overlap}. Discard the fibres in either function
with mass greater than $T$. After division by $T$ the remaining
functions satisfy the hypotheses of \eqref{eq:overlap}.
For a discarded fibre of mass $u$ we use $u\le u^2/T$.
Summing over the opposite endpoint costs at most one, by the
row and column bounds on the base. Thus
\begin{equation*}
 \frac1N\sum_{x,y}L_d(x,y)
 \le q^{o(1)} N^2 T^2 d^{-\gamma}
      +\frac1{NT}\sum_{x,y}\big(P_1(x,y)^2+P_2(x,y)^2\big).
\end{equation*}
This bound is independent of the chosen elements. Now
\eqref{eq:segments} proves
\eqref{eq:pairmeasure} with $c=\gamma/4$.

Take $\epsilon$ as in Lemma~\ref{lem:groups} for this $c$.
Call $(x,y)$ exceptional if for some $d\mid D$ and either action
\begin{equation*}
 L_d(x,y)>P(x,y)D^\epsilon d^{-c}.
\end{equation*}
By \eqref{eq:pairmeasure} the sum of $P(x,y)$ over these pairs is at
most $N q^{o(1)}D^{-\epsilon}$. Elsewhere the conditional law
of $M_D(g,x)$ given $gx=y$, if $P(x,y)>0$, satisfies
\eqref{eq:avoid}. Lemma~\ref{lem:groups} bounds the norm of
the matrix entry of $W_\rho$ there by
$O(D^{-\delta_0} P(x,y))$ for some $\delta_0>0$. The operator
formed by these entries has norm $O(D^{-\delta_0})$ since the
row and column sums of $P$ are at most one.

It remains to handle the exceptional pairs, where only the
bound $P(x,y)$ for the entry is used. Add one independent pair
of steps before and one after the entire path. In the scalar
matrix supported on the exceptional pairs, the rows of sum
greater than $D^{-\epsilon/2}$ form a set of size at most
$N q^{o(1)}D^{-\epsilon/2}$, and so do the corresponding columns.
By Lemma~\ref{lem:overlap}(1), multiplication on the left and
on the right by the new scalar matrices gives a power saving
for the parts on these rows and columns, respectively. The
remaining scalar matrix has norm at most $D^{-\epsilon/2}$.
Pointwise domination gives the same bounds for the product of
the operators on vectors. In applying the lemma we may take
$K=D^{\epsilon/3}$ for large $q$, since $D\ge q^\sigma$.
If $K>N$ there are no such rows or columns. This proves the lemma.
\end{proof}

\subsection{The fixed points after lifting}

\begin{proof}[Proof of Proposition~\ref{prop:returns} for $j+1$]
Fix the exponents at level $j+1$. Decrease each exponent $j+1$
on $\mathcal S$ by one to obtain the space $X$ at level $j$.
Write $\mathcal T$ for the set of changed primes. For $p\in
\mathcal T$ define on $G_p$ the class function
\begin{equation*}
 \theta_p(g)=\#\{v\in\F_p^2\mid gv=v\}-1 .
\end{equation*}
Its mean over the translations is zero for every fixed linear
part. A fixed point of the path on $X$ has
$\prod_{p\in\mathcal T}(1+\theta_p(g_p))$ fixed lifts, where
$g_p=M_p(\Psi,z)$ at this point. The derivatives modulo $p$
are unchanged on lifting. Thus the quantity to estimate is
a sum over $d\mid\prod_{p\in\mathcal T}p$ of
\begin{equation}\label{eq:lifted}
 \E \sum_{\substack{z\in X\\\Psi(z)=z}}
       \prod_{p\mid d}\theta_p(g_p)
       \prod_{p\mid D}\one_{(\Tr J_p(z))^2=4}.
\end{equation}

Suppose first that $d\ge q^\sigma$. Write $m=[d,D]$. The
product in \eqref{eq:lifted} is a class function on $G_m$ of
modulus at most $q^2$. Expand it in irreducible characters,
using the characters evaluated at the inverse. Each coefficient
is at most $q^2$ by character orthogonality. Every representation
occurring is nontrivial on each $G_p$ with $p\mid d$, by the
zero mean over translations even in the presence of the
derivative condition. Omit any factors on which it is trivial.
For an individual character the expression is then the trace
of an operator as in Lemma~\ref{lem:large} above, since the product
of the primes left is at least $d$. For sufficiently large $k$
its norm is at most $q^{-30}$ by using disjoint segments of
$b$ pairs. All additional steps have norm at most one.
There are at most $|G_m|\le q^5$ characters, and the operators
have dimension at most $N|G_m|\le q^7$. Thus the total for this
$d$ is $O(q^{-16})$.

For a closed path a change of reference lift at $p$ conjugates
$g_p$ by a translation. Hence $\theta_p(g_p)$ depends only on the
path at $p$, even if the reference lift depends on all of $z$.
For $d<q^\sigma$, fix all the integers used in the steps modulo
$d^{j+1}$. At the other primes the remaining independent integers
lie in intervals of lengths at least $q^{\alpha_j}$, since
$\alpha_{j+1}-\alpha_j=10E\sigma$. The unit multipliers now
include $d^{j+1}$. More explicitly, a parameter before multiplication
is $x_0+d^{j+1}x$, which after factoring out $d^{j+1}$ gives a
translate of the interval of $x$ by $x_0/d^{j+1}$ modulo the
remaining prime powers. This translate may be taken to be one
integer by the Chinese remainder theorem. Hence \eqref{eq:return}
at level $j$ bounds the conditional mean for the other primes by
\begin{equation*}
 q^{o(1)}(D/(D,d))^{-c_j}.
\end{equation*}

It remains to average the factors at $d$. Bound $|\theta_p|$
by one plus the number of fixed lifts. We can use the uniform
measure modulo $d^{j+1}$ at cost at most $2^{2k}$, so that the
primes now separate. The quantities to average at $p$ are
bounded by the sum of the two fixed point counts modulo $p^j$
and $p^{j+1}$, with the trace restriction when $p\mid D$.
Lemma~\ref{lem:transport} bounds this mean by $O_k(1/p)$
when $p\mid D$ and $O_k(1)$ otherwise. The repeated
eigenvalue condition is the union of the two determinant
conditions modulo $p$. The resulting estimate for
\eqref{eq:lifted} is $q^{o(1)}D^{-\min(c_j,1)}$. Summing over
$d$ proves the induction step.
\end{proof}

\subsection{Completion of the estimate for higher powers}

\begin{proof}[Proof of Proposition~\ref{prop:powers}]
For each $p$ use the two counts of \eqref{eq:lifts} at
$r_p=\lfloor e/2\rfloor$ and $r_p=\lceil e/2\rceil$, which are
equal when $e$ is even. By Cauchy's inequality
it suffices to bound the mean of the product of the fixed point
counts for each of the two choices by $q^{o(1)}$. This is a
trace on $X$ as in Proposition~\ref{prop:returns}, taking all
relevant primes. At bounded powers of $2,3,5$ omitted in the
definition of $X$ we use the trivial bound.

There can be a fixed final segment in the path. Take $k_0$
large and even and divide the first $k_0$ pairs into two equal
segments. Their averaged scalar matrices have Hilbert--Schmidt
norms at most $q^{o(1)}$ by the argument for \eqref{eq:segments},
using Proposition~\ref{prop:returns} at $j=E$ and $D=1$. The
remaining matrix has operator norm at most one. Cauchy's
inequality for the trace gives the required bound.
\end{proof}

\section{A projection for the nonvanishing problem}\label{sec:main}

We prove Theorem~\ref{thm:main}. Fix the parity $\nu$.
Write $L=\log q$, $v_n=(\log n)/L$,
$L_\chi=L(1/2,\chi)$ and $c_u(d)=\mu(d)(u-v_d)_+$, so that
\begin{equation*}
 W_u=L_\chi\sum_{d\le q^u}\frac{c_u(d)\chi(d)}{\sqrt d}.
\end{equation*}
Throughout the proof we take
\begin{equation}\label{eq:lengths}
 \frac12<s<\frac{51}{101},\qquad
 0<t<1-s,\qquad S=s+t,\qquad b=\frac{125}{202} .
\end{equation}
The last exponent will specify the length of an auxiliary polynomial.
All these parameters are fixed as $q$ tends to infinity.

\begin{lemma}\label{lem:moments}
For $0\le u,v\le s$ we have
\begin{align*}
 \av W_u&=u+o(1),\\
 \av W_u\ov{W_v}&=uv+\min(u,v)+o(1),\\
 \av W_uW_v&=uv+o(1)\qquad(v\le t).
\end{align*}
\end{lemma}

We prove the first and third estimates in Section~\ref{sec:averages}
and the second in Section~\ref{sec:arithmetic}, subject to a
twisted moment formula proved in Section~\ref{sec:second}.
The condition $v\le t$ leaves out the square of the longer
piece. We shall use only its absolute square.

Put
\begin{equation*}
 U=W_s-W_t,\qquad Y=U+\omega\Re W_t,\qquad
 A=s-t+\omega t,
\end{equation*}
where $\omega>0$ will be chosen below. Here $\omega=2$ gives
the original sum. By Lemma~\ref{lem:moments},
\begin{equation*}
 \av |U|^2=(s-t)^2+s-t+o(1),\qquad
 \av[U\Re W_t]=(s-t)t+o(1),\qquad
 \av[(\Re W_t)^2]=t^2+t/2+o(1).
\end{equation*}
It follows that
\begin{equation}\label{eq:cost}
 \av\Re Y=A+o(1),\qquad
 \av |Y|^2=A^2+s-t+\omega^2 t/2+o(1).
\end{equation}

The imaginary part $\Im Y=\Im U$ is independent of $\omega$.
The coefficients obtained by multiplying the
Dirichlet series for $L$ by the two polynomials suggest taking
\begin{equation*}
 A_u(n)=\sum_{d\mid n}c_u(d),\qquad \Delta(n)=A_s(n)-A_t(n).
\end{equation*}
For $1<n\le q^t$ we have $\Delta(n)=(s-t)\sum_{d\mid n}\mu(d)=0$,
whereas $\Delta(p)=s-t$ for primes $p>q^s$. Put
\begin{equation}\label{eq:Z}
 Z(\chi)=\sum_{1<n\le q^b}\frac{\Delta(n)\chi(n)}{\sqrt n}.
\end{equation}
We omit the real term at $n=1$. The next lemma shows that $\Im Z$
accounts for a positive part of the mean square of $\Im Y$.

\begin{lemma}\label{lem:projection}
Under \eqref{eq:lengths} we have
\begin{equation*}
 \av[\Im Y\Im Z]=D+o(1),\qquad
 \av[(\Im Z)^2]=D+o(1),\qquad
 D=\frac{s-t}{2}\left(b-\frac S2\right).
\end{equation*}
\end{lemma}

Adding the square of $\Im Y-\Im Z$ to $(\Re Y)^2$, we obtain
from \eqref{eq:cost} and Lemma~\ref{lem:projection}
\begin{align*}
 \av[(\Re Y)^2]
 &\le\av\big[|Y|^2-2\Im Y\Im Z+(\Im Z)^2\big]\\
 &=A^2+\tfrac12(s-t)(2-b+S/2)+\tfrac12\omega^2 t+o(1).
\end{align*}
The ratio of the two variance terms to $A^2$ is minimized at
\begin{equation*}
 \omega=2-b+S/2 ,
\end{equation*}
as follows by Cauchy's inequality. With this choice
we have $\av[(\Re Y)^2]\le A^2+\omega A/2+o(1)$. Since
$\Re Y=0$ whenever $L_\chi=0$, Cauchy's inequality gives
\begin{equation*}
 \liminf_{q\to\infty}\kappa_\nu(q)
 \ge\frac{2A}{2A+\omega},\qquad
 \frac{2A}{\omega}=S+\frac{(s-t)(b-S/2)}{2-b+S/2}.
\end{equation*}
First let $t$ tend to $1-s$ from below. The second term in the
last expression remains positive. Then let $s$ tend to $51/101$
from below. Since $\omega\to190/101$ and $A\to9601/10201$,
the lower bound tends to $9601/19196>0.5001$.
This proves Theorem~\ref{thm:main}.

\section{Averages involving the root number}\label{sec:averages}

We need three forms of orthogonality. They correspond to the
powers $0,1,2$ of the root number in the functional equation.

\subsection{Primitive characters of a given parity}

Put $\sigma=(-1)^\nu$ and write $\varphi^*(q)=\sum_{d\mid q}
\mu(q/d)\varphi(d)$. For $q>1$ we have
\begin{equation*}
 2|\cX_\nu(q)|=\varphi^*(q)+\sigma\sum_{d\mid(q,2)}\mu(q/d)\varphi(d).
\end{equation*}
In particular $2|\cX_\nu(q)|=\varphi^*(q)+O(1)=q^{1+o(1)}$
for admissible $q$, by the product formula with factors
$p-2$ at $p\parallel q$ and $p^{j-2}(p-1)^2$ at $p^j\parallel q$,
$j\ge2$. For $dh=q$ write
\begin{equation*}
 g(d)=\frac{\mu(h)\varphi(d)}{2|\cX_\nu(q)|},
 \qquad |g(d)|\le q^{o(1)}/h .
\end{equation*}
For units $v,w$ modulo $q$ put $z=w/v$. By M\"obius inversion
on conductors and the parity projection,
\begin{equation}\label{eq:orth}
 \av\chi(v)\ov{\chi(w)}
 =\sum_{dh=q}g(d)\big(\one_{d\mid v-w}+\sigma\one_{d\mid v+w}\big).
\end{equation}
Taking $v=w=1$ before normalization gives the formula for
$|\cX_\nu(q)|$.

For $U,V\ge1$ and $\delta=\pm1$ we shall use
\begin{equation}\label{eq:prog}
 \sum_{\substack{m\le U,\ n\le V\\ d\mid m-\delta n,\ m\ne\delta n}}
       \frac1{\sqrt{mn}}\ll\frac{\sqrt{UV}}{d}.
\end{equation}
For $m\ge n$ put $m-\delta n=jd$. Then $1\le j\le 2U/d$
and $m\ge jd/2$. Summing first over $j$ proves the bound for
this part. Interchanging the variables covers $m<n$.
Consequently, on summing \eqref{eq:orth} with such weights,
the terms other than $v=w$ in the first congruence cost at most
$q^{-1+o(1)}\sqrt{UV}$. The coefficient of $v=w$ in that
congruence is $\sum_{d\mid q}g(d)=1+O(q^{-1+o(1)})$.

We give the comparison with GRH for the families
$\cX_\nu(q)$. For fixed $0<\alpha<2$ take
\begin{equation*}
 f(x)=\left(\frac{\sin\pi\alpha x}{\pi\alpha x}\right)^2,\qquad
 \wh f(y)=\int_{\R}f(x)e(-xy)\dint x
         =\frac1\alpha\left(1-\frac{|y|}{\alpha}\right)_+ .
\end{equation*}
Assuming GRH, write the nontrivial zeros as $1/2+\ii\gamma_\chi$,
repeated with multiplicity. Since $f(0)=1$ and $f$ is nonnegative,
the explicit formula gives
\begin{align*}
 1-\kappa_\nu(q)
 &\le \av\sum_{\gamma_\chi} f\left(\frac{L\gamma_\chi}{2\pi}\right)\\
 &=\frac1\alpha-\frac1L\sum_{1<n\le q^\alpha}
       \frac{\Lambda(n)}{\sqrt n}\wh f(v_n)
           \av\big(\chi(n)+\ov{\chi(n)}\big)+O_\alpha(1/L),
\end{align*}
where $\Lambda$ is the von Mangoldt function.
We have used the formula for an individual primitive character as
in Hughes and Rudnick~\cite[\S2]{HR}. The gamma factor contributes
$O_\alpha(1/L)$ since $f(x)\ll_\alpha(1+x^2)^{-1}$.
By \eqref{eq:orth} and \eqref{eq:prog} with $V=1$, the sum
including $1/L$ is $O_\alpha(q^{\alpha/2-1+o(1)})$.
Letting $\alpha$ tend to two after $q$ tends to infinity gives
the conditional lower bound $1/2$.

\subsection{The root number and the two Dirichlet series}

For $\chi\in\cX_\nu(q)$ the root number is
\begin{equation*}
 \varepsilon(\chi)=\frac{\ii^{-\nu}}{\sqrt q}
                   \sum_{x\bmod q}\chi(x)e_q(x).
\end{equation*}
We shall use this formula once for a first moment and twice
when both factors in a second moment have the same character.

For $dh=q$ with $(d,h)=1$ write $\ov h$ for the inverse of $h$
modulo $d$. In the next two formulas
the star restricts the sum to $(d,h)=1$. We have
\begin{align}
 \av\varepsilon(\chi)\chi(v)\ov{\chi(w)}
 &=\frac{\ii^{-\nu}}{\sqrt q}
   \sum_{dh=q}^{*}g(d)\mu(h)
       \big(e_d(\ov h z)+\sigma e_d(-\ov h z)\big),\label{eq:root}\\
 \av\varepsilon(\chi)^2\chi(v)\ov{\chi(w)}
 &=\frac{\sigma}{q}
   \sum_{dh=q}^{*}g(d)
       \big(S_d(\ov h^2 z)+\sigma S_d(-\ov h^2 z)\big).
       \label{eq:root2}
\end{align}
To see this, sum $e_q(x)$ over the unit lifts of a unit $u$ modulo $d$.
If a prime $p$ divides $(d,h)$, translation by $q/p$ preserves the
lifts and multiplies the summands by $e_p(1)$. Otherwise the
Chinese remainder theorem gives $\mu(h)e_d(\ov h u)$.
Insert the Gauss sum into \eqref{eq:orth} once or twice.
With two variables their product modulo $d$ is $z$ or $-z$.
Changing the first variable to $\ov h$ times itself yields
\eqref{eq:root2}, since $\mu(h)^2=1$ whenever $g(d)\ne0$.

For $j=1,2$ let $d_j(n)$ be the coefficients of $\zeta(w)^j$
in $\Re w>1$. Put
\begin{equation*}
 \gamma_\nu=\frac14+\frac{\nu}2,\qquad
 H(z)=\frac{\Gamma(\gamma_\nu+z/2)}{\Gamma(\gamma_\nu)},\qquad
 V_j(x)=\zint_{(2)} e^{z^2}H(z)^j x^{-z}\frac{\dint z}{z},
\end{equation*}
where the integral runs upwards on $\Re z=2$. For $X>0$ and
$X'=(q/\pi)^j/X$ the functional equation gives
\begin{equation}\label{eq:afe}
 L_\chi^j=\sum_{n\ge1}\frac{d_j(n)\chi(n)}{\sqrt n}V_j(n/X)
 +\varepsilon(\chi)^j\sum_{n\ge1}\frac{d_j(n)\ov{\chi(n)}}{\sqrt n}
                 V_j(n/X').
\end{equation}
Replace $x^{-z}$ in the integral by $L(1/2+z,\chi)^j X^z$
and move the line to $\Re z=-2$. The completed function is entire,
so we cross only the pole at zero. On the new line the functional
equation and $z\mapsto-z$ give the second sum.

Moving the line in $V_j$ to $-1/4$ or to any $J>0$
gives, for fixed $i\ge0$,
\begin{equation*}
 V_j(x)=1+O(x^{1/4})\quad(0<x\le1),\qquad
 x^i V_j^{(i)}(x)\ll_{i,J}(1+x)^{-J}.
\end{equation*}
These bounds follow from Stirling's formula.
For $X,X'$ of fixed power size we may truncate the sums at
$Xq^\eps,X'q^\eps$ with an error smaller than any fixed negative
power of $q$. In applying orthogonality we always omit indices
not coprime to $q$.

\subsection{The product of the two mollified values}

For $0\le u\le s$, $0\le v\le t$ write $P_uP_v=\sum_{n\le q^S} a_n\chi(n)/\sqrt n$, with
$a_1=uv$ and $|a_n|\le d_2(n)$. In \eqref{eq:afe} take $j=2$,
$X=q^{1+\lambda}$ and $\eps>0$ so small that
\begin{equation*}
 \eps<\lambda<1-S-\eps .
\end{equation*}
Such a choice is possible by \eqref{eq:lengths}. In the first sum
group the two indices by their product. Its size is at most
$q^{1+\lambda+S+\eps}$, and a fixed divisor function costs
$q^{o(1)}$. By \eqref{eq:orth} and \eqref{eq:prog} this part of
$\av W_uW_v$ equals
\begin{equation*}
 \left(\sum_{d\mid q}g(d)\right) uv V_2(1/X)
       +O\left(q^{(1+\lambda+S+\eps)/2-1+o(1)}\right)=uv+o(1).
\end{equation*}

In the second sum \eqref{eq:root2} gives the ratio $m/n$ with
$m\le q^{1-\lambda+\eps+o(1)}$ and $n\le q^S$. Both lengths are at
most $q^{1-\delta}$ for some fixed $\delta>0$. The two
sequences have entries $d_2(m)V_2(m/X')/\sqrt m$
and $a_n/\sqrt n$ on the units, and their
Euclidean norms are $q^{o(1)}$.
For each $dh=q$ with $(d,h)=1$ we have to estimate a bilinear
form with entries $S_d(\pm\ov h^2 m/n)/d$, multiplied by
$g(d)\sigma d/q\ll q^{o(1)}h^{-2}$.

On all residues modulo $d$ this matrix has norm at most one by
\eqref{eq:factor}. On adding coefficients in the same residue class,
each norm increases by a factor at most $(1+q/d)^{1/2}$, by Cauchy's
inequality. Thus the total for $h\ge q^{\delta/2}$ is
$O(q^{-\delta/2+o(1)})$. For $h<q^{\delta/2}$ both lengths are at
most $q^{1-\delta}\le d^{1-\delta/2}$. Theorem~\ref{thm:ratio}
therefore saves a fixed power of $q$. This proves $\av W_u W_v=uv+o(1)$.

\subsection{Correlations with a character polynomial}

Let $T(\chi)=\sum_{l\le q^b} r_l\chi(l)/\sqrt l$, where the $r_l$
are real and $|r_l|\le 2d_2(l)$. We shall prove that, for $0\le u\le s$,
\begin{equation}\label{eq:mixed}
 \av W_u\ov T=\sum_{\substack{l\le q^b\\ (l,q)=1}}\frac{r_l A_u(l)}{l}+o(1),
 \qquad \av W_u T=u r_1+o(1).
\end{equation}

Choose $X=q^\xi$ with $\xi=177/202$. The two errors in the
calculation below require $\xi+s+b<2$ and
$1-\xi+b+3s/2<3/2$. Our choice of $\xi,b$ makes both
equalities hold at $s=51/101$. For $s$ as in \eqref{eq:lengths}
take $0<\eps<(51/101-s)/2$.

Use \eqref{eq:afe} with $j=1$. Write $a$ for the index in
$P_u$. In the first sum the two equalities are $na=l$ and
$nal=1$. In both cases $V_1(n/X)=1+O(q^{(b-\xi)/4})$.
Since $\sum_{l\le q^b}d_2(l)^2/l=q^{o(1)}$,
we obtain the main terms in \eqref{eq:mixed}. For the other terms
group the indices by $na$ or $nal$. By \eqref{eq:orth} and
\eqref{eq:prog} the error is
$\ll q^{(\xi+\eps+s+b)/2-1+o(1)}=o(1)$.

In the second sum we follow the use of H\"older's inequality
by Khan, Mili\'cevi\'c and Ngo~\cite[\S2]{KMN}. Here the fourth
moment involves reciprocal phases. By \eqref{eq:root},
on a block $a\asymp H$, $n\asymp N$, $l\asymp B$, we have to bound
\begin{equation*}
 \frac{d}{q\sqrt{qHNB}}
 \sum_{n,l}\beta_n\gamma_l F(n f(l)),\qquad
 F(x)=\sum_{a\asymp H}\alpha_a e_d(cx/a),
 \qquad f(l)=l\ \text{or}\ l^{-1},
\end{equation*}
up to $q^{o(1)}$, where $d\mid q$, $c$ is a unit modulo $d$
and the coefficients have modulus at most one after extracting
$q^{o(1)}$.
For $d\le q^{4/5}$ the trivial bound suffices since
$HNB\le q^{s+1-\xi+\eps+b}$ and $s+1-\xi+\eps+b<13/10$.
Otherwise $NB<d/4$ for large $q$. If $r(x)$ counts pairs with
$n f(l)\equiv x\pmod d$, then
\begin{equation*}
 \sum_x r(x)^2\ll NBq^{o(1)},\qquad
 \norm{r}_{4/3}\le\norm{r}_1^{1/2}\norm{r}_2^{1/2}
                 \ll (NB)^{3/4}q^{o(1)} .
\end{equation*}
The two congruences reduce to $n_1 l_1=n_2 l_2$ and
$n_1 l_2=n_2 l_1$ in the integers, so both estimates for
the number of coincidences follow from the divisor bound.

For the fourth moment we use the reciprocal count of
Heath-Brown~\cite[pp.~367--368]{HB78}\cite[(6.5)--(6.13)]{HB86}.
See also Kerr, Shparlinski, Wu and Xi~\cite[\S5]{KSWX}.
The number of quadruples $a_i\asymp H$ of units with
$a_1^{-1}+a_2^{-1}\equiv a_3^{-1}+a_4^{-1}\pmod d$ is
\begin{equation*}
 \ll q^{o(1)}H^2(1+H^{3/2}/\sqrt d).
\end{equation*}
This estimate holds for composite $d$ as well. For instance,
for a given sum $z$ choose $1\le v\le\sqrt{dH}$ and
$w\equiv zv\pmod d$ with $|w|\ll\sqrt{d/H}$ by Dirichlet
approximation. When $w\ne0$,
\begin{equation*}
 (wa_1-v)(wa_2-v)=v^2+wj d,\qquad
 jd=w a_1a_2-v(a_1+a_2),\qquad |j|\ll H^{3/2}/\sqrt d .
\end{equation*}
Both factors are nonzero since $wa_1-v\equiv va_1/a_2\pmod d$,
$wa_2-v\equiv va_2/a_1\pmod d$ and $v<d$.
Thus each $j$ gives at most $q^{o(1)}$ pairs. If $w=0$,
then $g=(z,d)\ge d/v$ and $g\mid a_1+a_2$. Counting the positive
multiples of $g$ up to $4H$ gives $O(H^2/g)$
pairs \emph{summed over all $z$ with this $g$}. For one $z$ each
$a_1$ determines $a_2$ since $2H<d$. The sum of the squares of
the multiplicities in this case is therefore
$\ll \sum_{g\mid d,\,g\ge\sqrt{d/H}} H^3/g\ll q^{o(1)}H^{7/2}/\sqrt d$.
This proves the required count, since the contribution for $w\ne0$
is at most the maximal multiplicity times $O(H^2)$.

By orthogonality $\norm F_4^4\ll q^{o(1)}d H^2(1+H^{3/2}/\sqrt d)$.
H\"older's inequality bounds the block by
\begin{equation*}
 \frac{q^{o(1)}d\norm r_{4/3}\norm F_4}{q\sqrt{qHNB}}
 \ll q^{o(1)}\left(\frac{NB}{q}\left(1+\frac{H^{3/2}}{\sqrt q}\right)
           \right)^{1/4}.
\end{equation*}
This saves a fixed power since $NB\le q^{1-\xi+b+\eps}$ and
$1-\xi+b+\eps+3s/2<3/2$. Summing over the blocks and $d$
proves \eqref{eq:mixed}. Taking $T=1$ gives the first assertion
of Lemma~\ref{lem:moments}.

\section{The divisor sums and the absolute second moment}\label{sec:arithmetic}

We shall use the same sum of squares twice. It gives the mean
square of $Z$. Its dependence on the upper limit also enables
us to evaluate the absolute second moment without shifts.

\subsection{Removing the prime divisors of the conductor}

For $0\le v\le u\le s$ and $u\le a\le3$ we claim that
\begin{equation}\label{eq:H}
 \sum_{\substack{1<n\le q^a\\(n,q)=1}}
       \frac{(A_u(n)-A_v(n))^2}{n}
 =(u-v)\left(a-\frac{u+v}{2}\right)+O(E_q),
 \qquad E_q=\frac{(1+\log L)}{L}.
\end{equation}
We first omit the condition $(n,q)=1$. For $v<u$ the weights
are those of Barban and Vehov~\cite{BV} and, independently,
Motohashi~\cite{Mot}. We use the mean square asymptotic of
Graham~\cite{Graham} in the form given by
V.~Kumar Murty~\cite[pp.~157--158]{MurtyG}.
With $z_1=q^v$ and $z_2=q^u$, the divisor sum of those weights is
$(A_u(n)-A_v(n))/(u-v)$. Multiplying by $(u-v)^2$ after taking
the mean square gives
\begin{equation*}
 \sum_{n\le x}(A_u(n)-A_v(n))^2
 =\frac{x}{L}(u-v)+O(x/L^2)\qquad (x\ge q^u).
\end{equation*}
In particular the error is uniform as $v$ approaches $u$.
For $x>q^v$ put $w=\min(u,\log x/L)$. On $1<n\le x$
we have $A_u(n)=A_w(n)$, since for $w<u$ their difference is
$(u-w)\sum_{d\mid n}\mu(d)$. Apply the formula with $w$ in place
of $u$ and remove its term at one, which is
$(w-v)^2\le(\log x)^2/L^2\ll x/L^2$. Below $q^v$ the terms
with $n>1$ vanish. Partial summation gives the unrestricted sum as
\begin{equation*}
 \int_v^a\big(\min(u,y)-v\big)\dint y+O(1/L)
 =(u-v)\left(a-\frac{u+v}{2}\right)+O(1/L).
\end{equation*}
This also holds for $u=v$.

For a prime $p\mid q$ write $n=p^jm$ with $j\ge1$ and $p\nmid m$.
Splitting the divisors according as they contain $p$ gives
\begin{equation*}
 A_u(p^jm)=A_u(m)-A_{(u-v_p)_+}(m).
\end{equation*}
After squaring we may enlarge the range of $m$ to all $m\le q^a$.
The preceding formula for the unrestricted sum applies with the two
parameters $u,(u-v_p)_+$. The term at $m=1$ is at most $s v_p$.
Summing over $j$ gives
\begin{equation*}
 \sum_{\substack{n\le q^a\\ p\mid n}}\frac{A_u(n)^2}{n}
 \ll \frac{1+\log p}{L(p-1)} .
\end{equation*}
Chebyshev's estimate gives $\sum_{p\le L}(\log p)/p\ll\log L$,
and for the remaining prime factors we use
$\sum_{p\mid q}\log p\le L$. Applying the resulting bound
to both squares proves \eqref{eq:H}.

\begin{proof}[Proof of Lemma~\ref{lem:projection}]
Take $T=Z$ from \eqref{eq:Z} in \eqref{eq:mixed} and subtract the formulas for
$u=s,t$. Since $r_1=0$, \eqref{eq:H} gives
\begin{equation*}
 \av (W_s-W_t)\ov Z
    =\sum_{\substack{1<l\le q^b\\(l,q)=1}}\frac{\Delta(l)^2}{l}
       +o(1)=2D+o(1),\qquad
 \av (W_s-W_t)Z=o(1).
\end{equation*}
The same diagonal occurs in $\av |Z|^2$, while $\av Z^2$ has
no term with product one. By \eqref{eq:orth} and \eqref{eq:prog}
the other terms in both averages cost $O(q^{b-1+o(1)})$.
The result follows from $2\Im U\Im V=\Re(U\ov V-UV)$ and
$\Im Y=\Im(W_s-W_t)$.
\end{proof}

\subsection{The absolute square}

For a polynomial of length at most $q^{1/2-\eps}$ the required
moment goes back to Iwaniec and Sarnak~\cite{IS}. Duke, Friedlander
and Iwaniec~\cite{DFId} obtained an upper bound for slightly
longer polynomials. Bui, Pratt, Robles and
Zaharescu~\cite[Theorem~1.1]{BPRZ} obtained an asymptotic
formula with shifts for prime conductors for $s<51/101$.
They state the formula for even characters and indicate the
extension to odd characters. For prime conductors and M\"obius
weights with polynomial cutoffs, Lin~\cite[Theorem~1]{Lin} states
an asymptotic formula at the centre for $s<15/29$. We need the
moment at the centre for general admissible conductors and
arbitrary bounded coefficients. Write
\begin{equation*}
 \rho_q=\frac{\varphi(q)}q,\quad
 \lambda_q=\sum_{p\mid q}\frac{\log p}{p-1},\quad
 C_\nu=2\gamma-\log\pi+\frac{\Gamma'}{\Gamma}(\gamma_\nu),
\end{equation*}
where $\gamma$ is Euler's constant. We denote the least common
multiple of $a,b$ by $[a,b]$.

\begin{proposition}\label{thm:absolute}
Let $0<s<51/101$. For complex sequences $x_a,y_b$ supported
on $[1,q^s]$ and bounded in modulus by one we have
\begin{align*}
 &\av |L_\chi|^2
 \left(\sum_a\frac{x_a\chi(a)}{\sqrt a}\right)
 \ov{\left(\sum_b\frac{y_b\chi(b)}{\sqrt b}\right)}\\
 &\qquad=\rho_q\sum_{\substack{a,b\\(ab,q)=1}}
 \frac{x_a\ov{y_b}}{[a,b]}
 \left(\log\frac{q(a,b)^2}{ab}+C_\nu+2\lambda_q\right)
 +O_s(q^{-c_s})
\end{align*}
for some $c_s>0$.
\end{proposition}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:moments}]
We apply Proposition~\ref{thm:absolute} with $x_a=c_u(a)$
and $y_b=c_v(b)$. Put $m=\min(u,v)$ and
\begin{equation*}
 T_{u,v}(F)=\rho_q L\sum_{(ab,q)=1}
           \frac{c_u(a)c_v(b)}{[a,b]}F(a,b).
\end{equation*}
Write $T=T_{u,v}$ for the moment. We first recover $T(1)$
and $T(v_{[a,b]})$ by varying an upper limit. By polarization
of \eqref{eq:H} and restoration of $n=1$, for $j=2,3$ we have
\begin{equation*}
 \sum_{\substack{n\le q^j\\(n,q)=1}}\frac{A_u(n)A_v(n)}n
      =uv+jm-\frac{m^2}2+O(E_q).
\end{equation*}
Expand both divisor sums and write $n=[a,b]l$. Inclusion
and exclusion gives, for $y\ge1$,
\begin{equation*}
 \sum_{\substack{l\le y\\(l,q)=1}}\frac1l
 =\rho_q(\log y+\gamma+\lambda_q)+O(d_2(q)/y).
\end{equation*}
This follows by using
$\sum_{l\le z}1/l=\log z+\gamma+O(1/z)$ even for $0<z<1$.
With $y=q^j/[a,b]$ the total error is $O(q^{2s-j+o(1)})$.
Thus
\begin{equation*}
 \left(j+\frac{\gamma+\lambda_q}{L}\right)T(1)-T(v_{[a,b]})
       =uv+jm-\frac{m^2}2+O(E_q).
\end{equation*}
Subtracting and using $\lambda_q\ll 1+\log L$ gives
\begin{equation*}
 T(1)=m+O(E_q),\qquad T(v_{[a,b]})=\frac{m^2}2-uv+O(E_q)
\end{equation*}
uniformly for $0\le u,v\le s$. Since
$v_a c_u(a)=u c_u(a)-2\int_0^u c_w(a)\dint w$, we obtain
\begin{align*}
 T(v_a+v_b)&=(u+v)m-2\int_0^u\min(w,v)\dint w
                          -2\int_0^v\min(u,w)\dint w+O(E_q)\\
            &=m^2-uv+O(E_q).
\end{align*}
Proposition~\ref{thm:absolute} now gives
\begin{equation*}
 \av W_u\ov{W_v}=T(1+v_a+v_b-2v_{[a,b]})+O_s(E_q)
                 =m+uv+O_s(E_q).
\end{equation*}
\end{proof}

\section{The twisted second moment}\label{sec:second}

We prove Proposition~\ref{thm:absolute}. We follow the division
into two ranges of Bui, Pratt, Robles and
Zaharescu~\cite[\S\S3--4]{BPRZ}. For a composite modulus the
congruences have different moduli and both summation variables
are restricted to units. We first subtract an integral in just
one variable. Its total contribution is zero by primitivity.
We shall then pair each nonzero shift with an integral over a
unit interval. This gives a convergent expression for the second
main term in both parity classes.

\subsection{Subtraction of the zero frequency}

By extending the coefficients by zero we can take $1/2<s<51/101$.
By the functional equation,
\begin{equation*}
 (q/\pi)^zH(z)^2 L(1/2+z,\chi)L(1/2+z,\ov\chi)
\end{equation*}
is entire and even. Integrate against $e^{z^2}/z$ on $\Re z=2$
and move to $\Re z=-2$. Taking the residue at zero gives
\begin{equation*}
 |L_\chi|^2=2\sum_{m,n\ge1}
 \frac{\chi(m)\ov{\chi(n)}}{\sqrt{mn}}V(\pi mn/q),
 \qquad V=V_2 .
\end{equation*}
We restrict all polynomial indices to $(ab,q)=1$. By
\eqref{eq:orth} the resulting expression is
\begin{equation}\label{eq:absolute}
 2\sum_{dr=q}g(d)\sum_{a,b}\frac{x_a\ov{y_b}}{\sqrt{ab}}
 \sum_{\substack{m,n\ge1\\ (mn,q)=1}}
 \frac{V(\pi mn/q)}{\sqrt{mn}}
 \big(\one_{d\mid am-bn}+\sigma\one_{d\mid am+bn}\big).
\end{equation}
Keep the equality $am=bn$ from the first congruence apart.

Take $A\le a<2A$, $B\le b<2B$ dyadically. Insert
$\sum_M\phi(m/M)=1$ on $(0,\infty)$, with $M\in2^\Z$ and
$\phi\in C_c^\infty((1/2,2))$ nonnegative, and do the same for $n$.
Put
\begin{align*}
 P&=ABMN,\qquad Z=\max(AM,BN),\\
 X_a&=x_a\sqrt{A/a},\qquad Y_b=\ov{y_b}\sqrt{B/b},\\
 W(u,v)&=\frac{\phi(u)\phi(v)}{\sqrt{uv}}V(\pi MNuv/q).
\end{align*}
All derivatives of fixed order of $W$, extended by zero, are
$O_J(T_J)$ with $T_J=(1+MN/q)^{-J}$ for any fixed $J>0$.
Interchanging
$(a,m)$ with $(b,n)$ and transposing $W$ if necessary, we may
take $M\le N$.

For $dr=q$ let $r_0=\prod_{p\mid q,\,p\nmid d}p$. In either
congruence, if $(m,q)=1$ then $(n,d)=1$. We impose the remaining
condition by writing $n=fn_0$, $f\mid r_0$, with weight $\mu(f)$.
For each $m$ and each sign subtract the integral
\begin{equation}\label{eq:single}
 \frac{N}{df}\int_\R W(m/M,v)\dint v .
\end{equation}
The zero frequency here is for the full congruence, including
the equality for the first sign. This subtraction leaves the
answer unchanged, since
\begin{equation*}
 \sum_{dr=q}\frac{g(d)}{d}\sum_{f\mid r_0}\frac{\mu(f)}f
 =\frac{\rho_q}{2|\cX_\nu(q)|}\sum_{r\mid q}\mu(r)=0.
\end{equation*}
Let $\cS$ be the contribution of this block after subtraction,
with $am=bn$ removed from the first congruence. We include
$g(d)X_aY_b/\sqrt P$ and sum over $d,a,b$, omitting
the factor two in \eqref{eq:absolute}. When the two sides are
interchanged we also interchange the two coefficient sequences.

\subsection{The continuous approximation}

Expand $(m,q)=1$ by writing $m=he m'$, $h\mid d$, $e\mid r_0$,
with weight $\mu(h)\mu(e)$. The congruence implies $h\mid n_0$,
so put $n=hf n'$. With
\begin{equation*}
 c=(e,f),\qquad D=d/h,\qquad a_1=ae/c,\qquad b_1=bf/c
\end{equation*}
the congruence becomes $a_1m'\equiv\pm b_1n'\pmod D$ since $(c,D)=1$.
This also applies when $(h,D)>1$. Use the lengths
\begin{align*}
 A_1&=Ae/c,\quad B_1=Bf/c,\quad M_1=M/(he),\quad N_1=N/(hf),\\
 P_1&=A_1B_1M_1N_1=P/(hc)^2,\qquad
 Z_1=\max(A_1M_1,B_1N_1)=Z/(hc).
\end{align*}
In \eqref{eq:single} we have $N/(df)=N_1/D$.
The coefficient of a block normalized by $1/\sqrt{P_1}$ is now
$g(d)\mu(h)\mu(e)\mu(f)/(hc)$, of size $\ll q^{o(1)}/(rhc)$.
The new coefficient sequences are supported on subsets of the
two intervals and are bounded in modulus by one.

Write $\ell=(a_1,b_1)=(a,b)$, $\alpha=a_1/\ell$, $\beta=b_1/\ell$.
Since $(\ell,D)=1$, the nonzero shifts are given by
$\alpha m'-\beta n'=\pm Dj$ and $\alpha m'+\beta n'=Dj$, $j\ge1$.
For $v\ge0$ put
\begin{align*}
 F(v)=\frac1\beta\int_{\R}\bigg[&
 W\left(\frac{x}{M_1},\frac{\alpha x-Dv}{\beta N_1}\right)
 +W\left(\frac{x}{M_1},\frac{\alpha x+Dv}{\beta N_1}\right)\\
 &+\sigma W\left(\frac{x}{M_1},\frac{Dv-\alpha x}{\beta N_1}\right)\bigg]\dint x.
\end{align*}
The quantity $F(j)$ is the sum of the zero Poisson frequencies
along the three lines. Integration over $v$ gives
\begin{equation}\label{eq:int}
 \int_0^\infty F(v)\dint v
  =\frac{(1+\sigma)M_1N_1}{D}\iint_{\R^2}W(u,v)\dint u\dint v.
\end{equation}
Thus the integral corresponds to replacing the sum over $m'$ in
\eqref{eq:single} by an integral as well. Put
\begin{align*}
 \cD F&=\sum_{j\ge1}\left(F(j)-\int_{j-1}^jF(v)\dint v\right),\\
 \cC&=\sum_{dr=q}g(d)
  \sum_{\substack{h\mid d\\ e,f\mid r_0}}
  \frac{\mu(h)\mu(e)\mu(f)}{hc\sqrt{P_1}}\sum_{a,b}X_aY_b\,\cD F .
\end{align*}
The dependence of $F$ on the indices is understood.
Both $F$ and \eqref{eq:int} are unchanged on exchanging the two
sides, with $W(u,v)$ replaced by $W(v,u)$, by change of variable
on each line. We shall prove that for some $c_s>0$,
\begin{equation}\label{eq:cont}
 \sum_{A,B,M,N}(\cS-\cC)\ll_s q^{-c_s}.
\end{equation}

\subsection{Bounds for the differences and the short blocks}

For fixed $d,h,e,f$ the part of $\cC$ with these indices, even
on taking absolute values inside the sums over $a,b,j$ after
forming the differences, is
\begin{equation}\label{eq:var}
 \ll_J T_J q^{o(1)}
  \min\left(\frac{\sqrt P}{qhc},
             \frac1{rhc}\sqrt{\frac{\min(AM,BN)}{Z}}\right).
\end{equation}
To see this, suppose $A_1M_1\le B_1N_1$ and set $R=B_1N_1/D$.
Then $F$ is supported on $v\ll R/\ell$ and
\begin{equation*}
 F(v)\ll T_J\ell M_1/B_1,\qquad
 F'(v)\ll T_J(\ell M_1/B_1)\ell/R .
\end{equation*}
The integral of $|F'|$ bounds the sum of the absolute differences
by $O(T_J\ell M_1/B_1)$. Estimating the sum and integral separately
gives this bound multiplied by $R/\ell$, also when $R/\ell$ is small.
There are $O(A_1B_1/\ell^2)$ pairs for each $\ell$. This proves
\eqref{eq:var} since $\sqrt{P_1}/(rhcD)=\sqrt P/(qhc^2)\le\sqrt P/(qhc)$.
In the opposite ordering we integrate first on the other coordinate.

For $M,N\ge1$ and fixed $MN$ the second bound in \eqref{eq:var} decays geometrically
over dyadic ratios $M/N$ away from $AM=BN$. Taking the geometric
mean with the first bound shows absolute convergence of the
grouped differences at infinity. If $M,N<1$, use the first bound with
a double geometric series to obtain $O(q^{s-1+o(1)})$.
For $M<1\le N$ sum the lesser
of $\sqrt P/q$ and $\sqrt{AM/(BN)}$ over $N$, splitting at $BN=q$.
This gives $O(q^{o(1)}\sqrt{AM/q})$. The case $N<1\le M$ follows by
exchanging the two sides. Thus the blocks with $\min(M,N)<1$
save a power. In this range $\cS=0$ after summing over $d$.

Take $\tau=(51-101s)/400$. Its size is dictated by the
trilinear estimate below.
For $M,N\ge1$ the part with $MN>q^{1+\tau}$ is negligible by
\eqref{eq:var} and $|\cS|\ll_J T_J q^{o(1)}\sqrt P$, taking $J$
large. If $MN\le q^{1+\tau}$ and $P<q^{2-\tau}$, write
$am\mp bn=jd$ with $j\ne0$. There are $O(Z/d)$ choices
for $j$. Fixing the shorter product determines the other,
with $q^{o(1)}$ factorizations of each. Multiplication by
$|g(d)|/\sqrt P$ gives $O(q^{o(1)}\sqrt P/q)$.
This also bounds \eqref{eq:single} with the weights included.
Hence $|\cS|+|\cC|\ll q^{-\tau/2+o(1)}$. We are left with
$O((\log q)^4)$ blocks satisfying
\begin{equation}\label{eq:hard}
 P\ge q^{2-\tau},\qquad MN\le q^{1+\tau},\qquad A,B\le q^s .
\end{equation}

\subsection{Poisson summation in the longer variable}

We first give a bound which also allows us to discard the smaller
moduli $d$. Work before expanding $(m,q)=1$, so that $\cS$ still
has the subtraction \eqref{eq:single}. Fix $d,f$ and add back
the equality in the first congruence. Its contribution is
$\ll q^{o(1)}/r$. In fact $m=bl/(a,b)$, $n=al/(a,b)$, and
$\sum_{a,b\le q^s}1/[a,b]\ll (1+\log q)^3$ by grouping the
pairs by their greatest common divisor.

In the sum with the equality included we may reduce to
$W(u,v)=W_1(u)W_2(v)$ with smooth factors supported on $(1/4,4)$. Multiply the Fourier inversion
formula for $W$ by cutoffs equal to one on $[1/2,2]$ in each
variable. The polynomial growth of the finitely many derivatives
of the factors used below is absorbed by the rapid decay of $\wh W$,
at a total cost $q^{o(1)}$.
Apply Poisson summation to $n_0\equiv\pm am\ov{fb}\pmod d$.
The zero frequency cancels \eqref{eq:single}. For each sign,
omitting the factor $\sigma$ for the second congruence, we obtain
\begin{equation}\label{eq:sparse}
 \frac{g(d)\mu(f)N}{df\sqrt P}\sum_{\substack{a,b,m\\(abm,q)=1}}X_aY_b W_1(m/M)
 \sum_{0<|j|\le H}\wh W_2(jN/(df))\,e_d(\pm ajm\ov{fb}),
 \qquad H=q^\eps df/N,
\end{equation}
up to a negligible error. Here and below the fixed $\eps>0$
can be taken arbitrarily small, with the order of integration by
parts chosen afterwards. We may assume $H\ge1$.

Group $aj$ into coefficients $c_k$ with $|k|\le2AH$ and
$\sum_k|c_k|^2\ll AH q^{o(1)}$ by the divisor bound. On reducing
modulo $d$, the squared norm increases by at most a factor
$O(1+AH/d)$. For the coefficients of $m\ov{fb}\bmod d$ the
squared norm is $\ll q^{o(1)}BM(1+BM/d)$, by counting the
pairs of products $m_1 b_2\equiv m_2 b_1\pmod d$.
Cauchy's inequality and additive orthogonality thus bound
\eqref{eq:sparse} by
\begin{align}
 &\frac{q^{o(1)}N}{qf\sqrt P}
   \sqrt{d AH(1+AH/d) BM(1+BM/d)}\notag\\
 &\hspace{25mm}\ll q^{o(1)}\frac d{q\sqrt f}
     \sqrt{(1+BM/d)(1+Af/N)}.\label{eq:small}
\end{align}
In the second line the loss from $H=q^\eps df/N$ is at most
$q^\eps$. We have absorbed it into $q^{o(1)}$ since we may take
$\eps$ arbitrarily small in estimating the full sum before
truncation.

\subsection{The spacing estimate}

Suppose first that $N>q^{s+5\tau}$. By \eqref{eq:hard} we have
\begin{align}
 M&\le q^{1-s-4\tau},\qquad B\ge q^{1-s-2\tau},\qquad AM,BM\le q^{1-4\tau},
          \notag\\
 BN&\ge q^{1+3\tau},\qquad A/N\le q^{-5\tau},\qquad M/B\le q^{-2\tau}.
        \label{eq:unbalanced}
\end{align}
There is no equality $am=bn$ on the support, and \eqref{eq:var}
suffices for $\cC$. When $r>q^\tau$, the square of the last
bound in \eqref{eq:small} is $\ll q^{o(1)}(r^{-2}+BM/(rq))$.
Otherwise $f\le r\le q^\tau$, $BM/d\le q^{-3\tau}$
and $Af/N\le q^{-4\tau}$. We adapt the spacing argument of
Bui, Pratt, Robles and Zaharescu~\cite[Proposition~3.2]{BPRZ},
retaining $f$ in the distance between residues.

Write $b=l b_0$, $m=l m_0$, $(b_0,m_0)=1$. For each $l$ the residue
$m_0/(fb_0)\bmod d$ determines the reduced pair, since $BM=o(d)$.
Let $\mathcal U_l$ be the resulting set of $O(BM/l^2)$ residues.
Put $X=q^{\tau/4}$. The number of elements of $\mathcal U_l$ at
circular distance at most $X$ from another element is
\begin{equation}\label{eq:close}
 \ll q^{o(1)}
       \left(\frac{M^2}{l^2}+\frac{X^2 f^2 B^2 M^2}{l^4 d}\right).
\end{equation}
In fact two reduced pairs with difference of residues $j$,
$0<|j|\le X$, satisfy
\begin{equation*}
 (jf b_1-m_1)(jf b_2+m_2)\equiv -m_1m_2\pmod d.
\end{equation*}
For fixed $m_1,m_2$ the product is a unit modulo $d$ and has size
$O(X^2f^2B^2/l^2)$ since $M\le B$. There are
$O(1+X^2f^2B^2/(l^2d))$ possible products, each with $q^{o(1)}$
factorizations. Adding $m_1$ to the first factor gives the nonzero
multiple $jf b_1$ of $j$. We have at most $q^{o(1)}$ choices of
$j$, after which the denominators are determined.

For residues $\mathcal U$ spaced by at least $Y$ modulo $d$,
\begin{equation*}
 \sum_{v\in\mathcal U}\left|\sum_k c_k e_d(kv)\right|^2
 \ll (AH+(d/Y)\log q)\sum_k|c_k|^2.
\end{equation*}
The Gram matrix of the vectors $(e_d(kv))_{|k|\le2AH}$ has
diagonal $O(AH)$ and entries $O(d/j)$ at circular distance $j>0$.
On either side of a fixed residue the distances are at least
$Y,2Y,\ldots$, which gives the bound for the absolute row sums.

Apply Cauchy's inequality for each $l$ in \eqref{eq:sparse}.
For the residues in \eqref{eq:close} take $Y=1$ and for the rest
take $Y=X$. Since $AH\le d$ for small $\eps$, summing over $l$
bounds the two contributions, up to $q^{o(1)}$, by
\begin{align*}
 \frac{N}{q f\sqrt P}
 \left(M+\frac{Xf BM}{\sqrt d}\right)\sqrt{dAH}
 &\ll\frac{q^{\eps/2}d}{q\sqrt f}
               \left(\sqrt{M/B}+Xf\sqrt{BM/d}\right),\\
 \frac{N}{q f\sqrt P}\sqrt{BM}\sqrt{(d/X+AH)AH}
 &\ll\frac{q^\eps d}{q\sqrt f}
               \left(X^{-1/2}+\sqrt{Af/N}\right).
\end{align*}
In particular $Xf\sqrt{BM/d}\le q^{-\tau/4}$. The other terms
save a fixed power by \eqref{eq:unbalanced} for small enough $\eps$.

\subsection{The trilinear estimate}

We now have $M\le N\le q^{s+5\tau}$. Set $Z_*=q^{2s+5\tau}$ and $R=Z_*/Z\ge1$.
Since $N\ge Z/q^s$ and $MN\le q^{1+\tau}$, we have
$A/N\le R$ and $BM/q\le q^{s+\tau}/N\le R$.
Squaring \eqref{eq:small} gives a bound $\ll q^{o(1)}R^2/r$.
The equality and the continuous term are both $\ll q^{o(1)}/r$.
It remains to consider
\begin{equation}\label{eq:divisor}
 r\le q^\tau R^2\le q^{4s-2+12\tau},
\end{equation}
where we used $Z\ge\sqrt P$. The dependence on $Z$ in the first
inequality will be needed when we apply the trilinear estimate.

Return to the expanded sums with indices $h,e,f$.
For $h>q^{1/10}$ count nonzero shifts as in the short blocks,
now with lengths $A_1,B_1,M_1,N_1$ and modulus $D$.
Including the outside coefficient, this gives
\begin{equation*}
 \ll q^{o(1)}\frac{\sqrt{P_1}}{rhcD}
 \le q^{o(1)}\frac{\sqrt P}{qh},
\end{equation*}
also for the subtraction \eqref{eq:single} since the number of
$m'$ is $O(M_1)$. This and \eqref{eq:var} suffice since
$\sqrt P/q\le q^{s-1/2+\tau/2}$. We may suppose $h\le q^{1/10}$.
By \eqref{eq:hard} both $M,N\ge q^{2-3s-6\tau}$. Hence
\eqref{eq:divisor} and $e,f\le r$ give
$M_1,N_1\ge q^{39/10-7s-18\tau}\ge q^{1/3}$ if $\tau$ is small.
Replacing the sum over $m'$ in \eqref{eq:single} by its integral
now costs $\ll q^{o(1)}\sqrt P/(q M_1)$ after normalization, by the
first derivative bound for $W$. This gives the integral in \eqref{eq:int}.

Suppose $A_1M_1\le B_1N_1$. Otherwise exchange the two sides.
For $\alpha m'\mp\beta n'=Dj$, $j\ne0$, apply Poisson summation to
$m'\equiv Dj\ov\alpha\bmod\beta$. With $m'=\beta x$ we get
\begin{equation}\label{eq:poisson}
 \sum_{k\in\Z} e\left(\frac{Djk\ov\alpha}{\beta}\right)
 \int_\R W\left(\frac{\beta x}{M_1},
              \frac{\pm(\alpha x-Dj/\beta)}{N_1}\right)e(-kx)\dint x .
\end{equation}
For $\beta=1$ the first exponential is one. The terms $k=0$
give $\sum_{j\ge1}F(j)$ on adding the difference lines and the
sum line with respective weights $1$ and $\sigma$.
This accounts for all of $\cC$ in the present range.

The remaining terms involve Kloosterman fractions. Following
Duke, Friedlander and Iwaniec~\cite{DFI} in the bilinear case,
Bettin and Chandee~\cite[Theorem~1]{BC} proved a trilinear estimate
which we use in the following form. For coefficients of size $q^{o(1)}$
on dyadic intervals of lengths $L_1,L_2,L_3$ of polynomial size
in $q$, and $\theta$ a nonzero integer, we have
\begin{align}
 &\sum_{(l_1,l_2)=1}\sum_{l_3} u_{l_1}v_{l_2}w_{l_3}
             e\left(\frac{\theta l_3\ov{l_1}}{l_2}\right)\notag\\
 &\qquad\ll q^{o(1)}T^{1/2}
 \left(1+\frac{|\theta|L_3}{L_1L_2}\right)^{1/2}
 \left(T^{7/20}E^{1/4}+T^{3/8}(L_3 E)^{1/8}\right),\label{eq:BC}
\end{align}
where $T=L_1L_2L_3$ and $E=L_1+L_2$.
Here we need to allow $|\theta|$ of the order of $q$ even when
$L_1,L_2$ are close to $q^{1/2}$.

Put $J_1=Z_1/D$, $K_1=B_1/M_1$ and $U=J_1K_1=Z_1^2/(D M_1N_1)$.
In \eqref{eq:poisson} we have $0<|j|\ll J_1/\ell$ and
$x\asymp\ell/K_1$. The derivatives in $xK_1/\ell$ are $O(q^{o(1)})$
since $A_1M_1\le B_1N_1$. Integration by parts gives a bound
$O_J(q^{o(1)}(\ell/K_1)(1+|k|\ell/K_1)^{-J})$ for the integral.
Thus we may take $0<|k|\le q^\eps K_1/\ell$ with negligible error.

For fixed $\ell,x$ the weight $W$ in the integral is a smooth
function of $\ell\alpha/A_1,\ell\beta/B_1,\ell j/J_1$ with derivatives
of every fixed order bounded by $q^{o(1)}$. The second variable is bounded away
from zero. Insert smooth cutoffs on these ranges and separate
the three variables by Fourier inversion with total absolute mass
$q^{o(1)}$. We take the above ranges for $j,k$ independently
of $\alpha,\beta$ and leave $e(-kx)$ in the $k$ coefficient.
We may therefore group $jk$ by sign and absolute value with
coefficients $O(q^{o(1)})$ by the divisor bound. Splitting the
product dyadically gives \eqref{eq:BC} with
\begin{equation*}
 L_1\asymp A_1/\ell,\qquad L_2\asymp B_1/\ell,\qquad
 L_3\ll q^\eps U/\ell^2,\qquad \theta=\pm D .
\end{equation*}
Empty ranges are omitted. The condition $(\alpha,\beta)=1$
is precisely the coprimality in \eqref{eq:BC}.

Multiplying $T^{1/2}$ by the length of integration and dividing
by $\sqrt{P_1}$ gives $O(q^{\eps/2}/(\ell\sqrt D))$.
Also $DU/(A_1B_1)=Z_1^2/P_1\ge1$. Using $\ell\ge1$ in the last
factor of \eqref{eq:BC} and summing $1/\ell$, we get the following
bound, with the arbitrarily small losses from $q^\eps$ included
in $q^{o(1)}$ as in \eqref{eq:small},
\begin{equation}\label{eq:transfer}
 \frac{q^{o(1)}}{rhc}\frac{Z_1}{\sqrt{DP_1}}
 \left((A_1B_1U)^{7/20}(A_1+B_1)^{1/4}
       +(A_1B_1U)^{3/8}\big(U(A_1+B_1)\big)^{1/8}\right).
\end{equation}

We compare \eqref{eq:transfer} with the expression for
$r=h=e=f=1$. Write $w=ef/c^2\le r$, since $[e,f]\mid r_0$.
Then
\begin{equation*}
 A_1B_1=ABw,\qquad A_1+B_1\le (A+B)r,\qquad
 U=hrw\,\frac{Z^2}{qMN},\qquad
 \frac{Z_1}{rhc\sqrt{DP_1}}=\frac{Z}{c\sqrt{rh}\sqrt{qP}} .
\end{equation*}
The two ratios to the corresponding expressions with no divisors
are bounded respectively by
\begin{equation*}
 \frac{(rh)^{-3/20}w^{7/10}r^{1/4}}c\le r^{4/5},\qquad
 \frac{w^{7/8}r^{1/8}}c\le r .
\end{equation*}
The powers of $Z$ in those expressions are $17/10$ and $2$.
Thus \eqref{eq:divisor} absorbs the two losses on replacing $Z$
by $Z_*$ at a cost at most $q^\tau$, since $8/5<17/10$.
With $U_*=Z_*^2/(qMN)\le q^{6s-3+11\tau}$ by \eqref{eq:hard},
\eqref{eq:transfer} is at most
\begin{align*}
 &q^{\tau+o(1)}\frac{Z_*}{\sqrt{qP}}
 \left((ABU_*)^{7/20}(A+B)^{1/4}
       +(ABU_*)^{3/8}\big(U_*(A+B)\big)^{1/8}\right)\\
 &\qquad\ll q^{o(1)}
 \left(q^{(101s-51+207\tau)/20}+q^{-3+47s/8+12\tau}\right).
\end{align*}
For $\tau=(51-101s)/400$ the first exponent is $-193\tau/20$.
The second is increasing in $s$ and is at most $-27/808$.
The weakest bound in the spacing estimate is $q^{-\tau/8+o(1)}$
on taking the truncation exponent arbitrarily small. In
\eqref{eq:hard} there are $O((1+\log q)^4)$ blocks and
$q^{o(1)}$ choices of divisors. Thus \eqref{eq:cont} holds,
for instance with $c_s=\tau/32$.

\subsection{Evaluation of the two main terms}

We can restore the original order of the two variables in $\cC$
by the symmetry of $F$, interchanging $e,f$ in the divisor sum
when necessary. Fix $a,b$, put $\ell=(a,b)$ and write
\begin{equation*}
 C_0=\frac{ab}{q\ell^2},\qquad
 C=C_0(h[e,f])^2,\qquad L_0=\frac{D}{\alpha\beta},\qquad
 C'=\frac1{C L_0^2}=C_0(r/c)^2.
\end{equation*}
The diagonal and the integral terms will first involve different
scales, $C$ and $C'$. We show that their weighted sums agree on
every function of the scale.

For $v>0$ define
\begin{align*}
 K(x,y)&=\frac{V(\pi Cxy)}{\sqrt{xy}},\\
 J_\sigma(v)&=2\int_0^\infty K(x,x+L_0 v)\dint x
             +\sigma\int_0^{L_0 v}K(x,L_0 v-x)\dint x .
\end{align*}
By \eqref{eq:cont}, the moment \eqref{eq:absolute} equals
\begin{equation}\label{eq:both}
 2\sum_{a,b}\frac{x_a\ov{y_b}}{[a,b]}
 \sum_{dr=q}g(d)
 \sum_{\substack{h\mid d\\ e,f\mid r_0}}
 \frac{\mu(h)\mu(e)\mu(f)}{h[e,f]}
 \left(\sum_{l\ge1}\frac{V(\pi C l^2)}l+\cD J_\sigma\right)
 +O_s(q^{-c_s}).
\end{equation}
For the equality, apply the unit restrictions by the same expansion
as for the other terms. Then $m'=\beta l$, $n'=\alpha l$.
For the continuous terms make the change $m'=\beta x$, $n'=\alpha y$.
In both cases
\begin{equation*}
 \frac{h^2ef\alpha\beta}{q}=C,\qquad
 \sqrt{ab\cdot h^2ef\alpha\beta}=[a,b]h[e,f].
\end{equation*}

The exchange of sums in \eqref{eq:both} is made with the differences
in $\cD$ kept together. By \eqref{eq:var} they are absolutely summable
over $j$ and the blocks. Within each difference we can add the
partitions inside the integrals. For a bounded $v$-interval the
domain lies in a strip $|x-y|\ll 1$ or a bounded triangle for fixed
$L_0,j$. Near the axes use $K(x,y)\ll (xy)^{-1/2}$,
and at the infinite end of the strip use the rapid decay of
$V$. The singularities at $v=j>0$ are also integrable.

Set $\lambda=1/4$ and $w=1/2-z$. Write
$\mathrm B$ for the beta function. Mellin inversion and scaling
both coordinates by $L_0 v$ give
\begin{align*}
 J_\sigma(v)&=\zint_{(\lambda)}
 e^{z^2}H(z)^2\pi^{-z}(C')^z v^{-2z}
                    \cB_\sigma(z)\frac{\dint z}z,\\
 \cB_\sigma(z)&=2\mathrm B(w,2z)+\sigma\mathrm B(w,w).
\end{align*}
The two beta integrals run from zero to infinity and from zero
to one, respectively. Both converge absolutely on this line.
For $0<\Re z<1/2$,
\begin{equation*}
 \sum_{j\ge1}\left(j^{-2z}-\int_{j-1}^j v^{-2z}\dint v\right)
       =\zeta(2z)
\end{equation*}
by integral subtraction. The first integral converges, and for
$j\ge2$ the difference is $O(|z|(j-1)^{-1-2\Re z})$.
Thus in the formula for $\cD J_\sigma$ we may replace $v^{-2z}$
by $\zeta(2z)$.

The identity incorporating both parities is
\begin{equation}\label{eq:gamma}
 \cB_\sigma(z)\zeta(2z)
   =\pi^{2z}\frac{H(-z)^2}{H(z)^2}\zeta(1-2z).
\end{equation}
By reflection in the denominators of the beta functions,
\begin{equation*}
 \cB_\sigma(z)
  =\frac{2}{\pi}\Gamma(w)^2\Gamma(2z)\cos(\pi z)
                 (1+\sigma\sin(\pi z)).
\end{equation*}
The functional equation of $\zeta$ therefore gives for the
left side of \eqref{eq:gamma}
\begin{equation*}
 \frac{(2\pi)^{2z}}{\pi}\Gamma(w)^2
    (1+\sigma\sin(\pi z))\zeta(1-2z).
\end{equation*}
Use $1+\sigma\sin(\pi z)=2\sin^2(\pi(\gamma_\nu+z/2))$.
Duplication in $\Gamma(w)$ gives the factors
$\Gamma(\gamma_j-z/2)$ for $j=0,1$. Reflection pairs the
factor for $j=1-\nu$ with the sine and gives \eqref{eq:gamma}.

For $y>0$ put
\begin{equation*}
 G(z,y)=e^{z^2}H(z)^2(\pi y)^{-z}\zeta(1+2z)/z.
\end{equation*}
By Mellin inversion and \eqref{eq:gamma} followed by $z\mapsto-z$,
\begin{equation*}
 \sum_{l\ge1}\frac{V(\pi C l^2)}l=\zint_{(\lambda)}G(z,C)\dint z,
 \qquad \cD J_\sigma=-\zint_{(-\lambda)}G(z,C')\dint z .
\end{equation*}

We claim that for either $u=h[e,f]$ or $u=r/c$, and every
function $B$ on the divisors of $q$,
\begin{equation}\label{eq:measure}
 \sum_{dr=q}\mu(r)\varphi(d)
 \sum_{\substack{h\mid d\\e,f\mid r_0}}
 \frac{\mu(h)\mu(e)\mu(f)}{h[e,f]} B(u)
   =\varphi^*(q)\sum_{u\mid q}\frac{\mu(u)}u B(u).
\end{equation}
It suffices to compare the coefficients at each prime power.
For $p\parallel q$ the choice $p\mid d$ gives weights
$p-1,-(p-1)/p$ according as $p\nmid h$ or $p\mid h$.
For $p\mid r$ the four choices for $e,f$ according as $p$ divides
neither, just $e$, just $f$, or both give $-1,1/p,1/p,-1/p$.
For either expression for $u$, the weights at $1,p$ therefore add to
$p-2,-(p-2)/p$. If $p^j\parallel q$ with $j\ge2$, then $p\mid d$
and $p\nmid ef$ for every nonzero term. The two choices for $h$
give the factor $1-1/p$ on summing, and the choices for $r$ have
weights $\varphi(p^j),-\varphi(p^{j-1})$. Since
$\varphi(p^{j-1})=\varphi(p^j)/p$, either choice of $u$ gives
$\varphi^*(p^j),-\varphi^*(p^j)/p$. This proves \eqref{eq:measure}.

We may now use $C_0u^2$ on both lines of integration after summing.
Write $y=ab/(a,b)^2$. After taking out
$\varphi^*(q)/(2|\cX_\nu(q)|)$ from the divisor sum, the sum of $G(z,C_0u^2)$
with weights $\mu(u)/u$ is
\begin{equation*}
 \frac{e^{z^2}}{z}H(z)^2
      \left(\frac q{\pi y}\right)^z
      \zeta(1+2z)\prod_{p\mid q}(1-p^{-1-2z}).
\end{equation*}
In moving the line from $\lambda$ to $-\lambda$ we cross only
the double pole at zero. Twice its residue is
\begin{equation*}
 \rho_q\big(\log(q/y)+C_\nu+2\lambda_q\big).
\end{equation*}
The factor $\varphi^*(q)/(2|\cX_\nu(q)|)=1+O(q^{-1+o(1)})$
may be replaced by one since
$\sum_{a,b\le q^s}1/[a,b]\ll(1+\log q)^3$, by grouping
according to $(a,b)$. This proves Proposition~\ref{thm:absolute}.

\section*{AI methodology}

Generative AI was used to develop and check proofs, search the literature, verify references
and draft and revise the text.

\renewcommand{\bibfont}{\small}


\begin{thebibliography}{99}

\bibitem{BaMu}
R. Balasubramanian and V. Kumar Murty,
\href{https://doi.org/10.24033/asens.1660}{\emph{Zeros of Dirichlet
$L$-functions}},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{25} (1992), 567--615.

\bibitem{BV}
M. B. Barban and P. P. Vekhov,
\href{https://www.mathnet.ru/eng/mmo205}{\emph{An extremal problem}},
Trudy Moskov. Mat. Obshch. \textbf{18} (1968), 83--90 (Russian).

\bibitem{BC}
S. Bettin and V. Chandee,
\href{https://doi.org/10.1016/j.aim.2018.01.026}{\emph{Trilinear forms with
Kloosterman fractions}},
Adv. Math. \textbf{328} (2018), 1234--1262.

\bibitem{Bian}
Y. Bian (YoAkaruTurtle),
\href{https://doi.org/10.5281/zenodo.25240394}{\emph{An explicit power
saving for bilinear forms in Kloosterman sums modulo a prime}},
English manuscript in the Zenodo release, version 1.0.0, 2026.

\bibitem{BB}
B. J. Birch and E. Bombieri,
\href{https://doi.org/10.2307/1971176}{\emph{Appendix: On some exponential
sums}},
Ann. of Math. (2) \textbf{121} (1985), 345--350.

\bibitem{BlM}
V. Blomer and D. Mili\'cevi\'c,
\href{https://doi.org/10.1007/s00039-015-0318-7}{\emph{The second moment of
twisted modular $L$-functions}},
Geom. Funct. Anal. \textbf{25} (2015), 453--516.

\bibitem{BP}
V. Blomer and A. Pascadi, \emph{Bilinear forms with Kloosterman sums via
quadratic characters},
\href{https://arxiv.org/abs/2607.24311}{arXiv:2607.24311} (2026).

\bibitem{BG}
J. Bourgain and A. Gamburd,
\href{https://doi.org/10.4007/annals.2008.167.625}{\emph{Uniform expansion
bounds for Cayley graphs of $\mathrm{SL}_2(\F_p)$}},
Ann. of Math. (2) \textbf{167} (2008), 625--642.

\bibitem{BGS}
J. Bourgain, A. Gamburd and P. Sarnak,
\href{https://doi.org/10.1007/s00222-009-0225-3}{\emph{Affine linear
sieve, expanders, and sum-product}},
Invent. Math. \textbf{179} (2010), 559--644.

\bibitem{Bryl}
J.-L. Brylinski,
\href{https://www.numdam.org/item/AST_1986__140-141__3_0/}{\emph{Transformations
canoniques, dualit\'e projective, th\'eorie de Lefschetz, transformations
de Fourier et sommes trigonom\'etriques}},
Ast\'erisque \textbf{140--141} (1986), 3--134.

\bibitem{Bui}
H. M. Bui,
\href{https://doi.org/10.1142/s1793042112501060}{\emph{Non-vanishing of
Dirichlet $L$-functions at the central point}},
Int. J. Number Theory \textbf{8} (2012), 1855--1881.

\bibitem{BMM}
H. M. Bui and M. B. Milinovich,
\href{https://doi.org/10.1142/s1793042111004125}{\emph{Central values of
derivatives of Dirichlet $L$-functions}},
Int. J. Number Theory \textbf{7} (2011), 371--388.

\bibitem{BPRZ}
H. M. Bui, K. Pratt, N. Robles and A. Zaharescu,
\href{https://doi.org/10.1016/j.aim.2020.107175}{\emph{Breaking the
$\frac12$-barrier for the twisted second moment of Dirichlet
$L$-functions}},
Adv. Math. \textbf{370} (2020), 107175.

\bibitem{Carn}
E. Carneiro, A. Chirre and M. B. Milinovich,
\href{https://doi.org/10.1016/j.aim.2022.108748}{\emph{Hilbert spaces and
low-lying zeros of $L$-functions}},
Adv. Math. \textbf{410} (2022), 108748.

\bibitem{CM}
M. \v Cech and K. Matom\"aki, \emph{On optimality of mollifiers},
\href{https://arxiv.org/abs/2501.12526v3}{arXiv:2501.12526v3} (2025).

\bibitem{Chowla}
S. Chowla, \emph{The Riemann hypothesis and Hilbert's tenth problem},
Mathematics and Its Applications, vol.~4, Gordon and Breach, New York,
1965.

\bibitem{DabF}
R. D\k{a}browski and B. Fisher,
\href{https://doi.org/10.4064/aa-80-1-1-48}{\emph{A stationary phase
formula for exponential sums over $\Z/p^m\Z$ and applications to
$\mathrm{GL}(3)$-Kloosterman sums}},
Acta Arith. \textbf{80} (1997), 1--48.

\bibitem{Del}
P. Deligne, \href{https://doi.org/10.1007/bf02684780}{\emph{La conjecture
de Weil. II}},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{52} (1980), 137--252.

\bibitem{Dic}
L. E. Dickson,
\href{https://archive.org/details/lineargroupswith00dickrich}{\emph{Linear
Groups with an Exposition of the Galois Field Theory}},
Teubner, Leipzig, 1901.

\bibitem{DPR}
S. Drappeau, K. Pratt and M. Radziwi\l\l,
\href{https://doi.org/10.2140/ant.2023.17.805}{\emph{One-level density
estimates for Dirichlet $L$-functions with extended support}},
Algebra Number Theory \textbf{17} (2023), 805--830.

\bibitem{DFI}
W. Duke, J. Friedlander and H. Iwaniec,
\href{https://doi.org/10.1007/s002220050135}{\emph{Bilinear forms with
Kloosterman fractions}},
Invent. Math. \textbf{128} (1997), 23--43.

\bibitem{DFId}
W. Duke, J. Friedlander and H. Iwaniec,
\href{https://doi.org/10.1017/CBO9780511526091.009}{\emph{Representations
by the determinant and mean values of $L$-functions}},
in \emph{Sieve Methods, Exponential Sums, and their Applications in Number
Theory}, London Math. Soc. Lecture Note Ser., vol.~237, Cambridge Univ.
Press, Cambridge, 1997, 109--116.

\bibitem{DPC}
B. Durkan and A. Pearce-Crump, \emph{Central non-vanishing of Dirichlet
$L$-functions},
\href{https://arxiv.org/abs/2609.06167v3}{arXiv:2609.06167v3} (2026).

\bibitem{FG}
\'E. Fouvry and S. Ganguly,
\href{https://doi.org/10.4064/aa191215-16-1}{\emph{Sums of products of
Kloosterman sums modulo $p^2$}},
Acta Arith. \textbf{196} (2020), 203--217.

\bibitem{FGKM}
\'E. Fouvry, S. Ganguly, E. Kowalski and Ph. Michel,
\href{https://doi.org/10.4171/cmh/342}{\emph{Gaussian distribution for the
divisor function and Hecke eigenvalues in arithmetic progressions}},
Comment. Math. Helv. \textbf{89} (2014), 979--1014.

\bibitem{FKMd}
\'E. Fouvry, E. Kowalski and Ph. Michel,
\href{https://doi.org/10.1112/S0025579314000096}{\emph{On the exponent of
distribution of the ternary divisor function}},
Mathematika \textbf{61} (2015), 121--144.

\bibitem{FKMS}
\'E. Fouvry, E. Kowalski, Ph. Michel and W. Sawin, \emph{Bilinear forms
with trace functions},
\href{https://arxiv.org/abs/2511.09459v4}{arXiv:2511.09459v4} (2026).

\bibitem{FI}
J. B. Friedlander and H. Iwaniec,
\href{https://doi.org/10.2307/1971175}{\emph{Incomplete Kloosterman sums
and a divisor problem}},
Ann. of Math. (2) \textbf{121} (1985), 319--344.

\bibitem{Gow}
W. T. Gowers,
\href{https://doi.org/10.1017/S0963548307008826}{\emph{Quasirandom
groups}},
Combin. Probab. Comput. \textbf{17} (2008), 363--387.

\bibitem{GW}
W. T. Gowers and J. Wolf,
\href{https://doi.org/10.1007/s00039-010-0106-3}{\emph{Linear forms and
higher-degree uniformity for functions on $\F_p^n$}},
Geom. Funct. Anal. \textbf{21} (2011), 36--69.

\bibitem{Graham}
S. Graham, \href{https://doi.org/10.1016/0022-314x(78)90010-0}{\emph{An
asymptotic estimate related to Selberg's sieve}},
J. Number Theory \textbf{10} (1978), 83--94.

\bibitem{GZ}
R. M. Guralnick and M. E. Zieve,
\href{https://doi.org/10.4007/annals.2010.172.1315}{\emph{Polynomials with
$\mathrm{PSL}(2)$ monodromy}},
Ann. of Math. (2) \textbf{172} (2010), 1315--1359.

\bibitem{HK}
G. Harcos and Gy. K\'arolyi,
\href{https://users.renyi.hu/~gharcos/selberg_identity.pdf}{\emph{Selberg's
identity for Kloosterman sums}},
authors' note, accessed 21 December 2026.

\bibitem{HB78}
D. R. Heath-Brown,
\href{https://doi.org/10.1017/s0305004100054657}{\emph{Almost-primes in
arithmetic progressions and short intervals}},
Math. Proc. Cambridge Philos. Soc. \textbf{83} (1978), 357--375.

\bibitem{HB86}
D. R. Heath-Brown, \href{https://doi.org/10.4064/aa-47-1-29-56}{\emph{The
divisor function $d_3(n)$ in arithmetic progressions}},
Acta Arith. \textbf{47} (1986), 29--56.

\bibitem{Hel}
H. A. Helfgott,
\href{https://doi.org/10.4007/annals.2008.167.601}{\emph{Growth and
generation in $\mathrm{SL}_2(\Z/p\Z)$}},
Ann. of Math. (2) \textbf{167} (2008), 601--623.

\bibitem{HR}
C. P. Hughes and Z. Rudnick,
\href{https://doi.org/10.1093/qmath/hag021}{\emph{Linear statistics of
low-lying zeros of $L$-functions}},
Q. J. Math. \textbf{54} (2003), 309--333.

\bibitem{IllTS}
L. Illusie, \href{https://doi.org/10.1007/s00229-016-0852-0}{\emph{Around
the Thom--Sebastiani theorem, with an appendix by Weizhe Zheng}},
Manuscripta Math. \textbf{152} (2017), 61--125.

\bibitem{Ill}
L. Illusie, \href{https://doi.org/10.5802/afst.1667}{\emph{Grothendieck and
vanishing cycles}},
Ann. Fac. Sci. Toulouse Math. (6) \textbf{30} (2021), 83--115.

\bibitem{IS}
H. Iwaniec and P. Sarnak,
\href{https://doi.org/10.1515/9783110285581.941}{\emph{Dirichlet
$L$-functions at the central point}},
in \emph{Number Theory in Progress}, vol.~2, de Gruyter, Berlin, 1999,
941--952.

\bibitem{KatzG}
N. M. Katz, \href{https://doi.org/10.1515/9781400882120}{\emph{Gauss sums,
Kloosterman sums, and monodromy groups}},
Ann. of Math. Stud., vol.~116, Princeton University Press, Princeton, NJ,
1988.

\bibitem{KatzFT}
N. M. Katz,
\href{https://www.numdam.org/book-part/SB_1987-1988__30__105_0/}{\emph{Travaux
de Laumon}},
S\'eminaire Bourbaki, Exp.~691, Ast\'erisque \textbf{161--162} (1988),
105--132.

\bibitem{KatzBetti}
N. M. Katz, \href{https://doi.org/10.1006/ffta.2000.0303}{\emph{Sums of
Betti numbers in arbitrary characteristic}},
Finite Fields Appl. \textbf{7} (2001), 29--44.

\bibitem{KSWX}
B. Kerr, I. E. Shparlinski, X. Wu and P. Xi,
\href{https://doi.org/10.1112/jlms.12753}{\emph{Bounds on bilinear forms
with Kloosterman sums}},
J. Lond. Math. Soc. (2) \textbf{108} (2023), 578--621.

\bibitem{KMN}
R. Khan, D. Mili\'cevi\'c and H. T. Ngo,
\href{https://doi.org/10.1007/s00209-021-02821-8}{\emph{Nonvanishing of
Dirichlet $L$-functions, II}},
Math. Z. \textbf{300} (2022), 1603--1613.

\bibitem{KN}
R. Khan and H. T. Ngo,
\href{https://doi.org/10.2140/ant.2016.10.2081}{\emph{Nonvanishing of
Dirichlet $L$-functions}},
Algebra Number Theory \textbf{10} (2016), 2081--2091.

\bibitem{Klo}
H. D. Kloosterman, \href{https://doi.org/10.1007/bf02564120}{\emph{On the
representation of numbers in the form $ax^2+by^2+cz^2+dt^2$}},
Acta Math. \textbf{49} (1926), 407--464.

\bibitem{KMS2017}
E. Kowalski, Ph. Michel and W. Sawin,
\href{https://doi.org/10.4007/annals.2017.186.2.2}{\emph{Bilinear forms
with Kloosterman sums and applications}},
Ann. of Math. (2) \textbf{186} (2017), 413--500.

\bibitem{KMS}
E. Kowalski, Ph. Michel and W. Sawin,
\href{https://doi.org/10.2422/2036-2145.201805_002}{\emph{Stratification
and averaging for exponential sums: bilinear forms with generalized
Kloosterman sums}},
Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{21} (2020), 1453--1530.
Corrected version, \href{https://arxiv.org/abs/1802.09849v5}{arXiv:1802.09849v5}.

\bibitem{Lau}
G. Laumon, \href{https://doi.org/10.1007/bf02698937}{\emph{Transformation
de Fourier, constantes d'\'equations fonctionnelles et conjecture de
Weil}},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{65} (1987), 131--210.

\bibitem{L}
S.-K. Leung,
\href{https://doi.org/10.1007/s11139-025-01032-7}{\emph{Non-vanishing of
Dirichlet $L$-functions with smooth conductors}},
Ramanujan J. \textbf{66} (2025), Paper No.~69.

\bibitem{Lin}
K. Lin,
\href{https://doi.org/10.5281/zenodo.24677002}{\emph{Hard-Cutoff
M\"obius Twists of the Dirichlet Second Moment at and Near the
Central Point}}, preprint, 2026.

\bibitem{LV}
E. Lindenstrauss and P. P. Varj\'u,
\href{https://doi.org/10.5802/afst.1518}{\emph{Spectral gap in the group of
affine transformations over prime fields}},
Ann. Fac. Sci. Toulouse Math. (6) \textbf{25} (2016), 969--993.

\bibitem{Lov}
S. Lovett, \href{https://doi.org/10.19086/da.8654}{\emph{The analytic rank
of tensors and its applications}},
Discrete Anal. 2019, Paper No.~7, 10 pp.

\bibitem{MV}
Ph. Michel and J. VanderKam,
\href{https://doi.org/10.1006/jnth.1999.2460}{\emph{Non-vanishing of high
derivatives of Dirichlet $L$-functions at the central point}},
J. Number Theory \textbf{81} (2000), 130--148.

\bibitem{MQW}
D. Mili\'cevi\'c, X. Qin and X. Wu, \emph{Bilinear forms with Kloosterman
sums and moments of twisted $L$-functions},
\href{https://arxiv.org/abs/2511.07550}{arXiv:2511.07550} (2025).

\bibitem{MRS}
D. Mili\'cevi\'c, C. Robinson and C. Shupe,
\href{https://doi.org/10.1007/s10476-026-00197-7}{\emph{Sums of products of
Kloosterman sums to prime power moduli}},
Anal. Math. \textbf{52} (2026), 1135--1173.

\bibitem{MZ}
D. Mili\'cevi\'c and S. Zhang,
\href{https://doi.org/10.1090/btran/98}{\emph{Distribution of Kloosterman
paths to high prime power moduli}},
Trans. Amer. Math. Soc. Ser. B \textbf{10} (2023), 636--669.

\bibitem{Mot}
Y. Motohashi,
\href{https://www.kurims.kyoto-u.ac.jp/~kyodo/kokyuroku/contents/pdf/0222-02.pdf}{\emph{On
a problem in the theory of sieve methods}},
S\=urikaisekikenky\=usho K\=oky\=uroku \textbf{222} (1974), 9--50
(Japanese).

\bibitem{Murty}
M. Ram Murty, \href{https://doi.org/10.1515/9783110848632-034}{\emph{On
simple zeros of certain $L$-series}},
in \emph{Number Theory} (Banff, AB, 1988), de Gruyter, Berlin, 1990,
427--439.

\bibitem{MurtyG}
V. Kumar Murty, \href{https://doi.org/10.46298/hrj.2019.5118}{\emph{The
Barban--Vehov theorem in arithmetic progressions}},
Hardy--Ramanujan J. \textbf{41} (2018), 157--171.

\bibitem{NP}
N. Nikolov and L. Pyber,
\href{https://doi.org/10.4171/JEMS/275}{\emph{Product decompositions of
quasirandom groups and a Jordan type theorem}},
J. Eur. Math. Soc. (JEMS) \textbf{13} (2011), 1063--1077.

\bibitem{Omar}
S. Omar,
\href{https://doi.org/10.1007/978-3-540-79456-1_30}{\emph{Non-vanishing of
Dirichlet $L$-functions at the central point}},
in \emph{Algorithmic Number Theory} (Banff, 2008), Lecture Notes in Comput.
Sci., vol.~5011, Springer, Berlin, 2008, 443--453.

\bibitem{Pal}
R. E. A. C. Paley, \href{https://doi.org/10.1112/plms/s2-32.1.273}{\emph{On
the $k$-analogues of some theorems in the theory of the Riemann
$\zeta$-function}},
Proc. Lond. Math. Soc. (2) \textbf{32} (1931), 273--311.

\bibitem{Pouly}
B. Pouly, \emph{Kloosterman sums at ratios over long intervals},
Hexagon, \href{https://hexagonmath.org/2612.05086v1}{2612.05086v1} and
\href{https://hexagonmath.org/2612.05086v2}{2612.05086v2}, 2026.

\bibitem{PoulyThree}
B. Pouly, \emph{Kloosterman sums at ratios and three variables
in arithmetic progressions},
Hexagon, \href{https://hexagonmath.org/2612.05525v1}{2612.05525v1}, 2026.

\bibitem{Pr}
K. Pratt, \href{https://doi.org/10.2140/ant.2019.13.227}{\emph{Average
nonvanishing of Dirichlet $L$-functions at the central point}},
Algebra Number Theory \textbf{13} (2019), 227--249.
See the author's notice in \href{https://arxiv.org/abs/1804.01445v2}{arXiv:1804.01445v2}.

\bibitem{QW}
X. Qin and X. Wu, \emph{Non-vanishing of Dirichlet $L$-functions at the
central point},
\href{https://arxiv.org/abs/2504.11916v2}{arXiv:2504.11916v2} (2025).

\bibitem{SV}
A. Salehi Golsefidy and P. P. Varj\'u,
\href{https://doi.org/10.1007/s00039-012-0190-7}{\emph{Expansion in perfect
groups}},
Geom. Funct. Anal. \textbf{22} (2012), 1832--1891.

\bibitem{Sa}
H. Sali\'e, \href{https://doi.org/10.1007/bf01180579}{\emph{\"Uber die
Kloostermanschen Summen $S(u,v;q)$}},
Math. Z. \textbf{34} (1932), 91--109.

\bibitem{Sica}
F. Sica, \emph{The order of vanishing of $L$-functions at the center of the
critical strip},
Ph.D. thesis, McGill University, Montreal, 1998.

\bibitem{S95}
K. Soundararajan,
\href{https://doi.org/10.1112/s0025579300011438}{\emph{Mean-values of the
Riemann zeta-function}},
Mathematika \textbf{42} (1995), 158--174.

\bibitem{StacksCoh}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/03UT}{Tag 03UT}.

\bibitem{Var}
P. P. Varj\'u, \href{https://doi.org/10.4171/JEMS/302}{\emph{Expansion in
$\mathrm{SL}_d(\mathcal O_K/I)$, $I$ square-free}},
J. Eur. Math. Soc. (JEMS) \textbf{14} (2012), 273--305.

\bibitem{V}
A. Weil, \href{https://doi.org/10.1073/pnas.34.5.204}{\emph{On some
exponential sums}},
Proc. Natl. Acad. Sci. USA \textbf{34} (1948), 204--207.

\bibitem{SelXi}
P. Xi, \emph{An elementary proof of the Selberg identity for Kloosterman
sums},
\href{https://arxiv.org/abs/2306.16929}{arXiv:2306.16929} (2023).

\bibitem{Xi}
P. Xi, \href{https://doi.org/10.1007/s11425-022-2184-9}{\emph{Bilinear
forms with trace functions over arbitrary sets and applications to
Sato--Tate}},
Sci. China Math. \textbf{66} (2023), 2819--2834.

\bibitem{Zpos}
T. Zhao, \href{https://doi.org/10.1016/j.jnt.2026.06.013}{\emph{The
positivity technique and low-lying zeros of Dirichlet $L$-functions}},
J. Number Theory \textbf{292} (2027), 219--250.
Also available as \href{https://arxiv.org/abs/2503.15832v2}{arXiv:2503.15832v2}.

\end{thebibliography}
\end{document}